\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm F}
\newcommand{\E}{\mathbb E}
\newcommand{\diff}{\mathrm d}

\newcommand{\T}{^{\mathrm T}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\sm}{\setminus}

\title[Arc reversal in tournaments]{Arc reversal and the number\\ of directed cycles in tournaments}
\author{Nazeeh Abdul-Hadi}
\date{December 12, 2026}
\begin{document}
\raggedbottom

\begin{abstract}
\'Ad\'am asks whether reversing one arc can strictly reduce
the number of simple directed cycles in a nontransitive tournament,
counting all lengths up to rotation. We prove this through order
twelve. Along any sequence of strong counterexamples of increasing
order $n$, the feedback arc number must exceed $n/20$ and be
$o(n^2)$, and the feedback vertex number must be $\Omega(\sqrt n)$.
At large orders, uniform positive density in both directions
across all cuts allows a single reversal decreasing every upper
tail of cycle lengths. In large regular tournaments every arc
also gives descent at each length $\ell\ge\log_{\pi/2}n+8$,
with sharp leading constant. We extend a Hamiltonian cycle
estimate of Divoux and Wang and count completions of partially
specified cycles. The general question remains open.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\begingroup
\small
\tableofcontents
\endgroup

\section{The cut condition}

Write $C(T)$ for the number of simple directed cycles of length at least
three in a finite tournament $T$. A cycle has no distinguished first
vertex. Put $\Delta_e=C(T^e)-C(T)$, where $T^e$ reverses just the arc $e$.
Does $C(T)>0$ imply $\min_e\Delta_e<0$? This is the tournament
restriction of \'Ad\'am's question \cite{Adam,Garden,Reid,Thomassen}.
The counterexamples of Thomassen \cite{Thomassen} have missing pairs.
The case of arc-connectivity three has a public formal proof
\cite{ReidFormal}. The remaining case in that reduction has
arc-connectivity at least four.
The difficulty in tournaments is that even the three arcs of a directed
triangle can all have strictly positive changes \cite{Repo}.

Let $H$ be an induced subtournament of $T$, with $h=|H|$. Say that
$H$ satisfies the cut condition with parameter $\delta>0$ if
\begin{equation}\label{eq:cut}
 e_H(X,H\sm X)\ \ge\ \delta |X|(h-|X|)\qquad(X\subseteq H).
\end{equation}
Here and below we identify a tournament with its vertex set when
specifying a subset. An excursion is a directed simple path with two
distinct endpoints in $H$ and a nonempty interior outside $H$.
Let $r_T(H)$ be the maximum size of a family of excursions with
pairwise disjoint interiors, pairwise distinct initial vertices and
pairwise distinct final vertices. A final vertex may be an initial
vertex of another member.

\begin{theorem}\label{th:main}
For every $\delta>0$ there exist $c>0$ and $h_0$ such that if
$h\ge h_0$, \eqref{eq:cut} holds and $r_T(H)\le c\sqrt h$, then
some arc of $H$ has $\Delta_e<0$ in $T$.
\end{theorem}

Taking $H=T$ gives the assertion for dense cuts. More generally the
theorem allows $c\sqrt h$ arbitrary added vertices. It also allows an
unbounded exterior if all excursions must meet the same set of at most
$c\sqrt h$ exterior vertices. For example, after deleting such a set,
$H$ might be a strong component. A bound on the matching number in
either direction across the boundary of $H$ also bounds $r_T(H)$.
No uniformity of the external adjacencies is required.

Our main asymptotic result, Theorem~\ref{th:oneside}, applies also
to tournaments with arbitrarily sparse cuts. For every fixed $a>0$
and sufficiently large $n$, if every ordering has at least $an^2$
backward arcs, some reversal decreases the total. In particular,
a linear lower bound on just the minimum indegree or just the
minimum outdegree suffices. The proof in Sections~\ref{sec:shore}
and~\ref{sec:oneside} compares completions of partially specified
cycles and uses the directed regularity lemma.

The complementary bounds in Theorem~\ref{th:feedback} are finite.
For example, for any fixed number of vertices added arbitrarily
to a forward chain, strong connectivity suffices for descent
above an explicit order. Theorem~\ref{th:pivots} gives a
different criterion when deleting a set of vertices leaves a
one-way cut. Theorem~\ref{th:spread} uses only the bipartite
graph of backward arcs across a cut. If its largest degree is
$d$ and it has at least $324d^2>0$ edges, some one of those
edges works. Even after setting aside $r$ arbitrary vertices,
a remaining cut with $q\ge5120(d+r)^2$ and $q>0$
backward arcs and maximum backward degree $d$ gives descent
in the original tournament, by Theorem~\ref{th:robust}.
In Sections~\ref{sec:finite} and~\ref{sec:basins},
exact integer comparisons prove the conjecture through order twelve
and treat two families in which the reversals within a designated
triangle need not help. Theorem~\ref{th:almost} constructs
prime tournaments where an arc with asymptotically maximal
logarithmic quotient can increase the total.

\begin{corollary}\label{cor:prime}
Along any sequence of counterexamples of order tending to
infinity, the minimum directed cut density tends to zero. This holds in
particular for prime tournaments. For every fixed $\delta>0$, every
sufficiently large induced $H$ satisfying \eqref{eq:cut} in a counterexample
has more than $c\sqrt h$ excursions as above.
\end{corollary}

Indeed a prime tournament has no proper vertex set of size at least two
whose members have identical relations to each outside vertex. This
restriction plays no role in Theorem~\ref{th:main}. The cut condition
can be tested from the score sequence alone. If the outdegrees in $H$
are $d_1\le\cdots\le d_h$, the least numerator in \eqref{eq:cut}
at size $j$ is $\sum_{i\le j}d_i-\binom j2$, by counting internal arcs.

For a tournament of order $n$, let $S_{ij}=1$ on arcs $i\to j$,
$S_{ji}=-1$ on their reverses and $S_{ii}=0$. Write $K=S/n$.
For $3\le L\le n$ let $C_{\ge L}$ and $\Delta_{e,\ge L}$ denote the
corresponding counts and changes restricted to lengths at least $L$.

\begin{theorem}\label{th:regular}
For regular tournaments, uniformly in $L$ as $n\to\infty$,
\[
 \frac{-\sum_e\Delta_{e,\ge L}}{C_{\ge L}(T)}
 =4\sum_{j=1}^n\frac{\sigma_j^2}{1-\sigma_j^4}+o(1)
 \ \ge\ 4-o(1),
\]
where the $\sigma_j$ are the singular values of $K$, with multiplicity.
\end{theorem}

In particular this includes the total and the Hamiltonian count.
Theorem~\ref{th:common} below strengthens existence to a selection
rule independent of the length threshold. For a regular tournament every cut has density $1/2$ in both directions.
For nonregular tournaments we use nonconstant weights on
the arcs. In Sections~\ref{sec:length} and~\ref{sec:modules}
we return to regular tournaments. Separating a trace term from
the derivative for each length gives a sharp logarithmic scale
for individual lengths. Marking breaks between paths cancels
that term and allows arbitrary exteriors of a module.

\subsection*{Strategy}
For an arc $i\to j$ the paths from $j$ to $i$ count destroyed cycles.
The paths from $i$ to $j$, apart from the direct arc, count created ones.
Equivalently, give the two ordered entries of the pair the weights
$1+zw_{ij}/2$ and $-zw_{ij}/2$, respectively. In the polynomial that
sums products of the weights around simple cycles the derivative at zero is
\begin{equation}\label{eq:der}
 -\tfrac12\sum_{i\to j} w_{ij}\Delta_{ij}.
\end{equation}
Indeed a cycle uses at most one entry of any pair, exactly once.
Only the marked arc is differentiated, so rotations cause no factor.
We seek a positive derivative with all weights nonnegative.

We build on the determinant and permanent method of Divoux and Wang
\cite[\S\S3--6]{DW}, including their use of the Gaussian expansion
for permanents and contraction of exceptional paths. Their real
asymptotic for Hamiltonian cycles does not by itself give a derivative
estimate. We establish a uniform complex estimate, sum over unused
vertices, and differentiate after extracting the diagonal scaling
factor. The derivative of that factor detects imbalance. In the
remaining case a circulation suppresses its contribution, and a
determinant supplies a strictly positive term.

\section{A uniform complex estimate}\label{sec:complex}

Let $J_n=\one\one\T/n$ and abbreviate it to $J$ when the order is clear.
Call a complex matrix balanced if each row and column sums to one.
We use $\T$ for the ordinary transpose, without conjugation.
The norm $\norm{\cdot}_{\op}$ is the Euclidean operator norm,
$\norm{\cdot}_{\F}$ the Frobenius norm, and $\norm{\cdot}_{\max}$
the maximum entry modulus. For an $n$ by $n$ matrix $D$, put
\[
 \cyc D=\sum_{\pi\ \text{an }n\text{-cycle}}\prod_i D_{i,\pi(i)},
 \qquad p_n=\frac{n!}{n^n},\qquad f_n=\frac{p_n}{n}.
\]
All asymptotic estimates below are uniform for fixed bounds in their
hypotheses. For fixed $A<\infty$ and $0<\rho<1$ consider
\begin{equation}\label{eq:bounds}
 D=J+B\ \text{balanced},\qquad
 \norm{B}_{\max}\le A/n,\qquad \norm{B}_{\op}\le\rho.
\end{equation}
Define the analytic functions
\[
 P(B)=\det(I-B\T B)^{-1/2},\qquad Z(B)=\det(I-B)P(B),
\]
using the logarithm series at zero. Their moduli are bounded above and
away from zero. Indeed $\abs{\tr B}\le A$ and
$\abs{\tr B^k}\le\norm{B}_{\F}^2\rho^{k-2}$ for $k\ge2$.
The analogous bound for $(B\T B)^k$ is $A^2\rho^{2k-2}$.

\begin{proposition}\label{prop:complex}
Under \eqref{eq:bounds},
\[
 \per D=p_n\{P(B)+o(1)\},\qquad
 \cyc D=f_n\{Z(B)+o(1)\}.
\]
For a principal submatrix obtained by deleting a fixed number of
indices, the same right sides, with the original $n,B$, apply.
If $k$ indices are deleted and $n-k\ge1$, the corresponding absolute
values are at most $p_n C^{k+1}$ and $f_n C^{k+1}$ respectively, for
$C=C(A,\rho)$.
\end{proposition}

We give the details of the extension of \cite[Propositions 3.1 and
5.1]{DW} to complex matrices. The permanent approximation originates
with McCullagh \cite{McC}. In particular all the determinant expansions
below use transpose, while the bounds use singular values.

\subsection{Permanents}
Let $R(u)=\sum_k u^k\sum_{|I|=|J'|=k}\per B[I,J']$, with empty
permanent one. Choose a singular value decomposition $B=U\Sigma V^*$
using positive singular values only, and let $z$ have independent
standard complex Gaussian entries, of mean square modulus one. Put
\[
 X=U\Sigma^{1/2}z,\quad Y=\overline V\Sigma^{1/2}\bar z,
 \quad q=z^*\Sigma z .
\]
Both vectors have zero coordinate sum and squared norm $q$.
The only nonzero pairings in their ordinary moments are
$\E X_iY_j=B_{ij}$. Expanding the products by the Gaussian moment
formula gives
\[
 R(u)=\E\prod_i(1+\sqrt u X_i)(1+\sqrt u Y_i).
\]
The arithmetic--geometric mean inequality on each vector separately
therefore gives
\begin{equation}\label{eq:amgm}
 |R(u)|\le\E(1+|u|q/n)^n,\qquad
 \E e^{bq}=\prod_j(1-b\sigma_j(B))^{-1}\le e^{C_b\sqrt n}
\end{equation}
for $0\le b<1/\rho$, using $\sum_j\sigma_j(B)\le A\sqrt n$.

We claim, uniformly for $|u|\le b$ with $1<b<1/\rho$, that
\begin{equation}\label{eq:rook}
 F(u):=R(u)\det(I-u^2 B\T B)^{1/2}=1+o(1).
\end{equation}
Here are details of the coefficient argument to make the complex
uniformity explicit. For a symmetric matrix $G$ write $\mathcal W_G$
for the linear functional on monomials given by summing over all
pairings of their factors, with covariance $G$. Put
\[
 \Omega=\begin{pmatrix}0&B\\B\T&0\end{pmatrix},\qquad
 \Gamma=u\Omega(I+u\Omega)^{-1},\qquad
 r(x)=(1+x)e^{-x+x^2/2}.
\]
As formal series in $u$ one has
\begin{equation}\label{eq:wick}
 F(u)=\mathcal W_{\Gamma}\prod_{i=1}^{2n}r(x_i).
\end{equation}
Indeed the Gaussian change of quadratic form gives
\[
 \mathcal W_{u\Omega}\big(e^{-x\T x/2}g(x)\big)
 =\det(I+u\Omega)^{-1/2}\mathcal W_\Gamma g(x).
\]
For a monomial $g$ this follows by completing the square for real
positive definite $\Omega$ and positive $u$, then by polynomial
identity in $\Omega$ at each coefficient. It extends termwise to
formal $g$, since degree $2e$ requires at least $e$ powers of $u$.
With $g=\prod_i r(x_i)$ the exponential of $-\sum_i x_i$ on the
left can be dropped because $\Omega\one=0$ kills every pairing
involving this linear form. The block determinant gives \eqref{eq:wick}.

Each entry of $\Gamma$ has absolute coefficient sum at radius $b$
at most $C/n$. For powers of $\Omega$ of degree $j\ge2$ this follows
by bounding the first and last factors by their row and column
Euclidean norms and the others by $\rho$, giving $A^2\rho^{j-2}/n$.
Since $r(x)=1+O(x^3)$, a term of degree $2e>0$ in the variables
involves $v\le2e/3$ distinct indices. With
$G(t)=\sum_{j\ge3}|[x^j]r(x)|t^j$, we have
$G(t)\le (1+t)e^{t+t^2/2}\le e^{3t^2}$ for $t\ge1$. Taking
$t=\sqrt{e/v}$ bounds $[t^{2e}]G(t)^v$ by
$\exp(3e)(v/e)^e$. Thus the total absolute coefficient sum at radius
$b$ from these terms of given $e,v$ is at most
\[
 \binom{2n}{v}(2e-1)!!\,\exp(3e)(v/e)^e(C/n)^e
 \ \le\ C_1^e(e/n)^{e-v}.
\]
For degrees in $u$ up to $K_0\sqrt n$, one need only sum over
$e\le K_0\sqrt n$. For fixed $K_0$ the sum tends to zero by
$e-v\ge e/3$. On a circle of radius $b'>b$ with $b'\rho<1$,
\eqref{eq:amgm} and the trace series give $|F|\le\exp(C'\sqrt n)$.
Cauchy's bound makes the remaining tail at radius $b$ negligible
once $K_0\log(b'/b)>C'$. This proves \eqref{eq:rook}.

If $U_0$ has density $t^ne^{-t}/n!$ on $(0,\infty)$, expansion of
the permanent gives $\per D/p_n=\E R(n/U_0)$ by integrating each
monomial. On $n/U_0\le b$, \eqref{eq:rook} applies, and the determinant
factor has bounded derivative near one by its trace series.
Since $U_0/n$ tends to one in probability, this part contributes
$P(B)+o(1)$. For the other part, integrating \eqref{eq:amgm}
and substituting $v=t+q$ bounds its modulus by
\[
 \E_q\left[e^q\,\Pr\{U_0<n/b+q\}\right]
\]
with independent $U_0$. For $q\le\epsilon n$ with $1/b+\epsilon<1$
the probability is exponentially small, by the exponential moment
$\E e^{-sU_0}=(1+s)^{-n-1}$ at small fixed $s>0$.
For $q>\epsilon n$ use $e^q\le e^{bq-(b-1)\epsilon n}$.
Both contributions tend to zero by \eqref{eq:amgm}.

\subsection{Perturbing the line sums}

\begin{lemma}\label{lem:scale}
Suppose $Q$ is a complex $m$ by $m$ matrix, $\norm Q_{\max}\le A/m$,
and $\norm{(I-J)Q(I-J)}_{\op}\le\rho<1$. If all line sums differ from
one by at most $\eta$, for sufficiently small $\eta=\eta(A,\rho)$
there are $x,y$ of equal coordinate sum with
\[
 \diag(e^x)Q\diag(e^y)\ \text{balanced},\qquad
 \norm x_\infty+\norm y_\infty=O(\eta).
\]
The small solution depends holomorphically on the entries. At a
balanced matrix, the derivative of $(x,y)$ in any direction is bounded
in maximum norm by a constant times the largest modulus of a line sum
of that direction.
\end{lemma}

\begin{proof}
Set $D_0=J+(I-J)Q(I-J)$. It differs from $Q$ entrywise by
$O(\eta/m)$, as seen by subtracting row and column means.
On the space $\one\T x=\one\T y$ the linear map
\[
 L(x,y)=(x+D_0y,y+D_0\T x)
\]
has uniformly bounded inverse in Euclidean norm. It acts by two on
the common constant part, and on the two mean-zero parts it differs
from the identity by an operator of norm at most $\rho$.
Its inverse is also bounded in maximum norm. For right hand side
$(u,v)$ of maximum norm at most one we get
$\norm x_2+\norm y_2=O(\sqrt m)$, and then
$x=u-D_0y,\ y=v-D_0\T x$ give the assertion by the entry bound.

Let $\Phi$ be the two vectors of line sums after scaling, minus one.
Its values belong to the same space. In a ball of radius $s\le1$
the derivative differs from $L$ by $O(\eta+s)$ in maximum operator
norm, by differentiating the exponentials row and column wise.
The map $(x,y)\mapsto(x,y)-L^{-1}\Phi(x,y)$ is therefore a
contraction on a ball of radius $C\eta$ for large fixed $C$ and
small $\eta$. Indeed its value at zero is $O(\eta)$ and the
Lipschitz constant can be taken below $1/2$.
Iteration or the analytic implicit function theorem gives holomorphic
dependence. Differentiating at zero scaling gives the last assertion.
\end{proof}

\subsection{Minors and cyclic permutations}

If $k\le\epsilon n$ rows and $k$ columns, possibly with different
labels, are removed from $D$, the remaining matrix $Q$ has line sum
errors $O(k/n)$. In any ordering of the remaining labels its
compression to mean-zero vectors has norm at most $\rho$, by extension
by zero and restriction. Lemma~\ref{lem:scale} supplies logarithmic
corrections $O(k/n)$. For fixed small $\epsilon$ the resulting matrix
$\widetilde D=J_{n-k}+\widetilde B$ satisfies \eqref{eq:bounds}
with relaxed constants and a gap still bounded away from zero.
With $m=n-k$, the sum $s$ of the two log corrections satisfies
\begin{equation}\label{eq:minor}
 s=m-\sum_{ij}Q_{ij}+O(k^2/n)=k+O(k^2/n).
\end{equation}
Indeed the linear terms in the sum of the scaled entries are $s$
up to $O(k^2/n)$ by the line sum bounds. The removed rectangle has
sum $O(k^2/n)$, giving the second equality.

For a principal deletion of fixed size, $\widetilde B$ padded by
zeroes differs from $B$ by $O(\sqrt{k/n})$ in Frobenius norm and
by $O(k/n)$ in trace. Thus $P$ and $Z$ change by $o(1)$ by the
trace series. For instance in each difference of powers of degree at
least two one can put the difference and one further factor in
Frobenius norm and the others in operator norm. Since
$\per Q=e^{-s}\per\widetilde D$ and $p_m/p_n\sim e^k$ for fixed $k$,
the asserted permanent asymptotic for minors follows.
For $k\le\epsilon n$ we get the bound $p_n C^{k+1}$ by Stirling's
formula. For larger $k$ it follows from $m!(C/n)^m$ by increasing $C$.
The empty minor obeys the same bound.

The Hamiltonian cycle identity of Liu \cite{Liu} reads
\begin{equation}\label{eq:liu}
 n\cyc D=\sum_{\varnothing\ne U\subseteq[n]}
 (-1)^{|U|-1}|U|\det D[U]\per D[U^c].
\end{equation}
For each permutation, $U$ selects a nonempty set of its cycles.
Selecting $j$ cycles gives sign $(-1)^{j-1}$. Marking one vertex of $U$
cancels the contributions unless there is just one cycle.
For $|U|=k$, Hadamard's inequality gives
$\sum_{|U|=k} k|\det D[U]|\le k(C/\sqrt k)^k$.
The permanent bound is thus summable after normalization by $p_n$,
so the fixed-size asymptotic permits replacement of every permanent
in \eqref{eq:liu} by $p_nP(B)$ at total cost $o(p_n)$.
The remaining sum is the negative derivative of
$\det(I-tD)=(1-t)\det(I-tB)$ at one. This proves the formula for
$\cyc D$. Applying it to $\widetilde D$ and using
\eqref{eq:minor} with $f_m/f_n$ as above proves the assertions for
cyclic minors. For $k>\epsilon n$ use $(m-1)!(C/n)^m$.
This finishes the proof of Proposition~\ref{prop:complex}.

\section{From directed cuts to matrix scaling}

Set $M=J_h+K$ for a tournament $H$ of order $h$, where now $K=S/h$.
Thus $M$ has entries $2/h$ on arcs, zero on reverse arcs and $1/h$
on the diagonal. The diagonal facilitates scaling and will be omitted
from the original cycles.

\begin{lemma}\label{lem:dense}
Under \eqref{eq:cut}, for sufficiently large $h$ there are positive
vectors $a,b$ bounded above and away from zero in terms of $\delta$
alone, for which $D=\diag(a)M\diag(b)$ is balanced and satisfies
\eqref{eq:bounds} with constants depending only on $\delta$.
\end{lemma}

\begin{proof}
The tournament is strong. Each arc therefore lies on a simple
directed cycle, which extends by fixed points to a permutation
supported on $M$. Averaging such permutations and the identity gives
a balanced matrix positive on the support. Minimize
$\sum_{M_{ij}>0} D_{ij}\log(D_{ij}/M_{ij})$ over nonnegative
balanced matrices supported there. Compactness gives a minimizer,
and moving towards the average excludes zeros on the support by the
infinite negative slope at zero. The gradient is orthogonal to all
perturbations with zero line sums on the support, so is a sum of
row and column potentials by linear algebra. Exponentiating gives
the required scaling.

We record a consequence of \eqref{eq:cut}. For any fixed small
$\alpha>0$ there exist $\tau,\gamma>0$ such that for
$|X|,|Y|\ge\alpha h$ and $|X|+|Y|\ge(1-\tau)h$ there are at
least $\gamma h^2$ positive entries in $M[X,Y]$. If the
intersection has at least $\beta h$ elements, the subtournament there
suffices. Otherwise $|H\sm X|\ge(\alpha-\beta)h$ and at most
$(\tau+\beta)h$ vertices of $H\sm X$ lie outside $Y$.
Apply \eqref{eq:cut} with $\beta,\tau$ sufficiently small.

Sort the row factors $a_i$ downwards and, independently, the column
factors $b_j$ upwards, writing the resulting sequences as $u_i,v_j$.
Fix $0<\alpha<\delta/16$ and choose $\tau,\gamma$ from the
rectangle estimate with threshold $\alpha/2$. Set $l=\lceil\alpha h\rceil$
and
$t=\lfloor\min(\tau,\alpha)h/4\rfloor$. For
$l\le i\le h-l$ the first $i$ rows and columns numbered
$i+2t,\ldots,h$ have sizes at least $\alpha h/2$ and total size
$h-2t+1\ge(1-\tau)h$. Thus $u_i v_{i+2t}\le1/\gamma$ from the
total mass $h$. The first $i+2t$ columns must get at least $t$ units
from rows numbered $i+t,\ldots,h$, whence
$u_{i+t} v_{i+2t}\ge t/(2h)$. Iteration bounds $u_l/u_{h-l}$
by a constant. The first row has at least $\delta(h-1)$ nonzero
entries, giving $u_1v_{2l}\le C$. The first $2l$ columns similarly
give $u_l v_{2l}\ge l/(2h)$. Normalize $u_1=1$. The last column
has at least $\delta(h-1)$ nonzero entries, giving
$u_{h-l}v_h\le C$. Both upper bounds are now uniform, and both
lower bounds follow from the line sums.

To see the spectral gap, put $P_0=DD\T$. For $0<|X|\le h/2$ let
$p_j=\sum_{i\in X}D_{ij}$. The mass across this cut in $P_0$ is
$W=\sum_j p_j(1-p_j)$. If $|X|$ is a sufficiently small fraction
of $h$, then $\max p_j\le1/2$ and $W\ge |X|/2$. Otherwise
$W\ge c_0 h$ for a uniform $c_0>0$. Indeed if $W=o(h)$ along
a subsequence, the set $Y=\{j:p_j\le1/2\}$ has size
$h-|X|+O(W)$, and $\sum_{j\in Y}p_j\le2W$, contradicting the
rectangle estimate with a suitably small fixed $\alpha$ and the lower
bound on positive entries of $D$.

For completeness, write $W\ge\phi |X|$. For a nonnegative vector
$g$ supported on at most half the indices, integration over level sets
of $g^2$ yields
$\sum_{ij}(P_0)_{ij}|g_i^2-g_j^2|\ge2\phi\norm g_2^2$.
Cauchy--Schwarz and $\sum_{ij}(P_0)_{ij}(g_i+g_j)^2\le4\norm g_2^2$
give $g\T(I-P_0)g\ge\phi^2\norm g_2^2/2$.
Apply this to the positive and negative parts after subtracting a
median from a real mean-zero vector. Their energies sum to at most
the original energy, and their squared norms sum to at least its
squared norm. This bounds $\norm{D-J}_{\op}$ away from one.
\end{proof}

\section{Prescribing the exterior of a cycle}\label{sec:prescribe}

We vary only entries inside $H$. Let $E$ be a real skew matrix with
$\norm E_{\max}\le 2/h$ and $E_{ij}=S_{ij}w_{ij}/h$,
$0\le w_{ij}=w_{ji}\le2$. The weights on internal ordered steps
are the off-diagonal entries of $(h/2)(M+zE)$.
All other steps retain their original zero-one weights.

Fix the collection of excursions of a cycle that uses an internal
arc. Excursions are taken between successive visits to $H$ whenever
the intervening exterior segment is nonempty. There are $q\le r_T(H)$
of them. The prescribed links between their endpoints form disjoint
directed paths on $H$. A closed component would already be the whole
cycle and would have no internal arc. Contract each path to a mandatory
node, retaining its first label for incoming arcs and its last label for
outgoing arcs. All other vertices of $H$ are optional singleton nodes.
There are $m=h-q$ nodes, with distinct row labels $u_i$ and distinct
column labels $v_i$. They agree except on the mandatory nodes, of which
there are at most $q$. Let $O$ be the optional set and put
\[
 Q(z)_{ij}=(M+zE)_{u_i v_j}.
\]
The polynomial $F_\pi(z)$ for this prescribed collection $\pi$ is
\begin{equation}\label{eq:patterns}
 \sum_{U\subseteq O} (h/2)^{m-|U|}\cyc Q(z)[U^c],
\end{equation}
with inadmissible sizes omitted. For the empty collection require
$m-|U|\ge3$. Otherwise allow $m-|U|\ge1$, since a single
contracted path closes using a genuine internal step. The inverse
expansion of the nodes restores each cyclic order exactly once.
The identity applies also to cycles using steps of zero weight at
$z=0$. Cycles without internal arcs have zero derivative.

\begin{lemma}\label{lem:patterns}
Assume the scaling of Lemma~\ref{lem:dense} is available, with
uniform constants. Let $q=o(h)$. On a fixed complex disk about
zero, $Q(z)$ has holomorphic row and column factors $A_i(z),B_i(z)$
giving a balanced matrix $D_\pi(z)=J_m+R_\pi(z)$ satisfying
\eqref{eq:bounds} uniformly with relaxed constants. The factors
and their reciprocals are bounded, positive at zero, and
\[
 A_i(0)=a_{u_i}(1+O(q/h)),\qquad
 B_i(0)=b_{v_i}(1+O(q/h)).
\]
Writing $L_\pi=\sum_i\log(A_i B_i)$ and
$V_\pi=(2/h)\sum_{i\in O}A_i B_i$, one has
\begin{equation}\label{eq:uniform}
 \frac{F_\pi(z)e^{L_\pi(z)}}{(h/2)^m f_m}
 = Z(R_\pi(z))\exp(V_\pi(z))+o(1)
\end{equation}
uniformly on this disk. In particular $F_\pi(0)>0$ for all
sufficiently large $h$. With dots denoting differentiation at zero,
\begin{align}
 \frac{\dot F_\pi}{F_\pi(0)}
 &=\sum_{ij} A_i(0) E_{u_i v_j} B_j(0)
   +\left.\frac{\diff}{\diff z}\log Z(R_\pi(z))\right|_{0}
   +\dot V_\pi+o(1) \label{eq:log}\\
 &= a\T E b+O(q+1).\label{eq:rough}
\end{align}
\end{lemma}

\begin{proof}
First apply the inherited factors $a_{u_i}, b_{v_i}$. This gives a
submatrix of $D$ perturbed entrywise by $O(|z|/h)$, so the line
sum errors are $O(q/h+|z|)$ and the mean-zero compression has norm
at most $\rho+O(|z|)$. Lemma~\ref{lem:scale} gives the asserted
factors by exponentiating small corrections. Their changes preserve
a uniform gap by taking the disk sufficiently small.

After scaling, each omitted set $U$ contributes to the left side of
\eqref{eq:uniform} the term
\[
 \prod_{i\in U}\frac{2A_i B_i}{h}
 \cdot \frac{\cyc D_\pi[U^c]}{f_m}.
\]
By Proposition~\ref{prop:complex} the absolute sum at $|U|=k$ is
bounded by $C^{k+1}/k!$. For each fixed $k$ the second factor can
be replaced by $Z(R_\pi)+o(1)$. The sum of the products is
$V_\pi^k/k!+O_k(1/h)$ by discarding repeated indices. This proves
\eqref{eq:uniform}, including the harmless omission of very small
cycle sizes. At zero its main term is positive and bounded below.
Cauchy's formula bounds the derivative of the normalized error by
$o(1)$ as well. Differentiating the sum of the entries of $D_\pi$
gives $-\dot L_\pi=\sum_{ij}A_i(0)E_{u_iv_j}B_j(0)$, proving
\eqref{eq:log}. The last two derivatives there are bounded by the
same disk estimates. Omitting $q$ rows and columns and changing
factors by $O(q/h)$ costs $O(q)$ in the first term, proving
\eqref{eq:rough}.
\end{proof}

\section{Choosing a direction}

We first prove Theorem~\ref{th:main}. If it fails for some fixed
$\delta$, taking $c=1/j$ and $h_0=j$ gives a sequence of examples
with $h\to\infty$, $r=r_T(H)=o(\sqrt h)$ and no decreasing internal
arc. All estimates in this section are along that sequence.

\subsection{Imbalance}
Use the factors in Lemma~\ref{lem:dense}, normalized by reciprocal
constants so a median of $t_i=a_i/b_i$ is one. The factors still have
uniform positive upper and lower bounds. On an arc $i\to j$ take
$w_{ij}=1$ if $t_i>t_j$ and zero otherwise. Then
\begin{equation}\label{eq:level}
 a\T E b=\frac1h\sum_{i\to j}b_i b_j(t_i-t_j)_+
 \ \ge\ \frac{c_1}{h}\sum_{i<j}|t_i-t_j|
 \ \ge\ c_2\sum_i|t_i-1|.
\end{equation}
For the first inequality integrate \eqref{eq:cut} on the sets
$\{i:t_i>s\}$ over $s$. For the second, each $t_i$ has at least
$h/2$ entries on the opposite side of the median, including equality.
All constants here are positive and independent of the example.
By \eqref{eq:der} the derivative is nonpositive. Yet
\eqref{eq:rough} would make it positive for every prescribed collection
if $a\T E b>C(r+1)$ for a sufficiently large constant $C$.
There is always at least the empty collection. Consequently
$\sum_i|a_i-b_i|=O(r+1)$.

Writing $\bar b=h^{-1}\sum_i b_i$, the sum of row $i$ and column
$i$ of $D$ now gives
\[
 2=2b_i\bar b+O(|a_i-b_i|+(r+1)/h),
\]
by $M+M\T=2J$. Averaging first, then summing absolute differences,
gives
\begin{equation}\label{eq:lone}
 \norm{a-\one}_1+\norm{b-\one}_1+\norm d_1=O(r+1),
 \qquad d=K\one .
\end{equation}
Here $d=M\one-\one$, so the last bound follows by subtracting the
scaled row sums, using the uniform entry bound.

Remove from $H$ all vertices with $|d_i|>1/8$. There are $O(r+1)$
of them. Regard them as exterior vertices in the same tournament
$T$. The new excursion number is at most $r$ plus the number removed,
since the interiors are disjoint. The remaining subtournament,
again denoted $H$ with its own $h,K,M,d$, has
$\norm d_\infty\le1/4$ for large $h$ and $\norm d_1=o(\sqrt h)$.
It still has uniformly bounded factors and gap, with
$\norm{a-\one}_1+\norm{b-\one}_1=o(\sqrt h)$.
Indeed restrict the old scaled matrix and use
Lemma~\ref{lem:scale} with errors $O((r+1)/h)$, absorbing also
the change of normalization into the factors. These facts justify
another application of Lemma~\ref{lem:patterns} to the smaller set.

\subsection{A circulation}
For this set choose
\begin{equation}\label{eq:circ}
 E=K-\frac{d\one\T-\one d\T}{h}.
\end{equation}
The skew matrix $E$ has zero line sums and gives weights
$w_{ij}=1-d_i+d_j\in[1/2,3/2]$ on arcs $i\to j$.
For any prescribed collection, pad the vectors $A(0)$ and $B(0)$
by zeroes at missing row and column labels respectively, restoring
the original label order. Call these vectors $a',b'$. Uniformly,
\[
 \norm{a'-\one}_1+\norm{b'-\one}_1=o(\sqrt h).
\]
This follows from the factor estimates and $q=o(\sqrt h)$.
Hence the first term in \eqref{eq:log} is
\begin{equation}\label{eq:small}
 (a'-\one)\T E(b'-\one)=o(1)
\end{equation}
by the entry bound. Moreover the line sums of
$(A_i(0)E_{u_iv_j}B_j(0))_{ij}$ are $o(1/\sqrt h)$ in maximum
norm by the same zero sums. Applying the derivative assertion in
Lemma~\ref{lem:scale} after the initial scaling shows that the
logarithmic derivatives of the factors are $o(1/\sqrt h)$, in a
common choice of gauge. In particular $\dot V_\pi=o(1)$.

Order the nodes by their row labels and pad both rows and columns
with zeroes at the missing row labels. In these coordinates,
at $z=0$ we have
\begin{equation}\label{eq:close}
 \norm{R_\pi-K}_{\F}+\norm{\dot R_\pi-K}_{\F}=o(1),
 \qquad \tr\dot R_\pi=o(1).
\end{equation}
Indeed at most $q$ columns have changed labels, and all entries of
these matrices are $O(1/h)$. Missing or relabelled lines therefore cost
$O(\sqrt{q/h})$ in Frobenius norm. Scaling by bounded factors differing
from one by $o(h)$ in total costs $o(1)$ in this norm by summing
squares. Replacing the padded $J_m$ by $J_h$ costs $o(1)$, as does
replacing $E$ by $K$ by \eqref{eq:circ} and the bound on $d$.
The derivatives of the scaling factors contribute $o(1)$ also in
trace, and $E_{u_i v_i}=0$ except on at most $q$ indices.

For a differentiable matrix argument $R$,
\begin{equation}\label{eq:trace}
 \frac{\diff}{\diff z}\log Z(R)
 =-\tr\big((I-R)^{-1}\dot R\big)
 +\tr\big((I-R\T R)^{-1}R\T\dot R\big).
\end{equation}
A real skew $K$ has paired singular values and
$\norm K_{\F}^2=1-1/h$, so $\norm K_{\op}\le1/\sqrt2$.
We can replace both $R_\pi$ and $\dot R_\pi$ in \eqref{eq:trace}
by $K$ at cost $o(1)$. For the linear trace use \eqref{eq:close}
directly. All remaining traces involve at least two factors and
converge uniformly by the Frobenius bounds and the geometric series
for the inverses. Pairing the imaginary eigenvalues of $K$, we obtain
\begin{equation}\label{eq:positive}
 \frac{\dot F_\pi}{F_\pi(0)}
 =\sum_j\left(\frac{\sigma_j^2}{1+\sigma_j^2}
              +\frac{\sigma_j^2}{1-\sigma_j^2}\right)+o(1)
 \ \ge\ 2-o(1).
\end{equation}
The estimate is uniform in $\pi$. Summing with positive weights
$F_\pi(0)$ gives a positive derivative for the full
ambient count, contradicting \eqref{eq:der}. This proves
Theorem~\ref{th:main}.

\begin{proof}[Proof of Theorem~\ref{th:regular}]
Take $H=T$ and $E=K$. There is only the empty collection and
$M+zK=J+(1+z)K$ remains balanced, so the scaling factors are one.
Restricting \eqref{eq:patterns} to $|U|\le n-L$ replaces
$\exp(V_\pi)$ in \eqref{eq:uniform} by
$\sum_{j=0}^{n-L}2^j/j!$. The summable majorant proves uniformity
also in the truncation. This constant is at least one and independent
of $z$, so \eqref{eq:positive} applies without change to the
restricted count. Use \eqref{eq:der} and
$\sum_j\sigma_j^2=1-1/n$.
\end{proof}

\section{Differentiating in a single pair}\label{sec:sparse}

The error in \eqref{eq:uniform} suffices for an aggregate direction.
For a single arc in a regular tournament the logarithmic derivative
is of order $n^{-2}$. We next control the error on that scale.
Write $\norm W_{\Sigma}=\sum_{ij}|W_{ij}|$ and
$\lambda(W)=\sum_i|W_{ii}|$. A dot in this section denotes a
directional derivative at a balanced matrix $D=J+B$ in a direction
$W$ with zero line sums and
\begin{equation}\label{eq:sparse}
 \norm W_{\Sigma}\le C/n,\qquad \lambda(W)\le C/n^2.
\end{equation}
All estimates are uniform for a fixed $C$ in addition to the constants
in \eqref{eq:bounds}.

\begin{proposition}\label{prop:sparse}
Under \eqref{eq:bounds} and \eqref{eq:sparse},
\[
 \frac{(\per D)^{\cdot}}{p_n}=\dot P(B)+o(n^{-2}),\qquad
 \frac{(\cyc D)^{\cdot}}{f_n}=\dot Z(B)+o(n^{-2}).
\]
For either formula, replace the matrix on the left by $D[U^c]$,
keeping the original normalization, and take a uniform $k$-set $U$.
For each fixed $k$ the mean absolute difference from the same main
term is $o(n^{-2})$. For all $0\le k<n$ the mean absolute derivative
on the left is at most $C_1^{k+1}/n^2$.
\end{proposition}

\begin{proof}
We prove the permanent assertion first, then the minor estimates
for it, then the cyclic assertion and its minor estimates.

\smallskip\noindent
\emph{Marking a pairing.}
In the proof of \eqref{eq:rook} we have
$\dot\Gamma=(I+u\Omega)^{-1}u\dot\Omega(I+u\Omega)^{-1}$.
For a series use as norm the absolute coefficient sum at radius $b$.
The entries of $(I+u\Omega)^{-1}-I$ have norm $O(1/n)$.
Thus the sum of the norms of all entries of $\dot\Gamma$ is $O(1/n)$.
The sum on its diagonal is $O(1/n^2)$, since $\dot\Omega$ has zero
diagonal and each remaining diagonal contribution has at least one
extra $O(1/n)$ factor after summing. More explicitly the terms with
one extra matrix are bounded by $C\norm{\dot\Omega}_\Sigma/n$,
and those with two by $Cn\norm{\dot\Omega}_\Sigma/n^2$.

In each pairing of $2e$ factors on $v$ distinct indices, mark one
pair to differentiate. Average over all injective assignments of the
$v$ indices to $[2n]$. The mean norm at the marked pair is $O(n^{-3})$,
whether the two indices coincide or differ. All other factors have
norm $O(1/n)$. This averaging is legitimate by using ordered indices
and dividing by $v!$ in the coefficient count. Thus the previous
bound for each $e,v$ becomes
\[
 n^{-2}e\,C_2^e(e/n)^{e-v}.
\]
Its sum for $1\le e\le K_0\sqrt n$ is $o(n^{-2})$.
For higher coefficients first allow $B+wW$ on a sufficiently small
fixed complex disk in $w$. It still satisfies \eqref{eq:bounds} with
relaxed constants, so Cauchy's formula in $w$ gives the same
exponentially small tail as before, increasing $K_0$ if necessary.
This proves $\dot F(u)=o(n^{-2})$ uniformly on $|u|\le b$.

The logarithmic derivative of $P(uB)$ in this perturbation is
\[
 u^2\tr\big((I-u^2B\T B)^{-1}B\T W\big).
\]
It is $O(n^{-2})$ on the disk, because the matrix multiplying $W$
has entries $O(1/n)$ by its converging power series.
Thus $\dot R(u)=(P(uB))^{\cdot}+o(n^{-2})$ there.
The derivative of the gamma tail is exponentially small by Cauchy's
formula in $w$ applied to the same tail integral as before. On the
central part $n^2(P(uB))^{\cdot}$ is uniformly bounded and
equicontinuous near one by analyticity, which proves the first formula.

\smallskip\noindent
\emph{Passing to minors.}
We give the argument for either functional, assuming its full-size
estimate. Write $\Psi=P$ or $Z$, and use the notation $Q,\widetilde
D,\widetilde B,s$ of \eqref{eq:minor} for $k\le\epsilon n$.
The inverse linear map of Lemma~\ref{lem:scale} also has uniformly
bounded $\ell^1$ operator norm at a balanced matrix. Indeed its
matrix is symmetric for the ordinary transpose on the equal-sum
space, and the projection onto that space along $(\one,-\one)$
has bounded maximum norm. Extend the inverse by zero on that
line and use duality.

Let $A_i,B_i$ denote the two minor scaling factors, extended by zero
on $U$. They differ from one in absolute value by at most
$1_{i\in U}+Ck/n$. Differentiating the balanced sum gives
\[
 -\dot s=\sum_{ij}(A_i-1)W_{ij}(B_j-1).
\]
A given index is omitted with probability $k/n$ and two distinct
ones with probability at most $(k/n)^2$. Hence
\begin{equation}\label{eq:smin}
 \E_U|\dot s|=O((k+k^2)/n^3).
\end{equation}
Also $\dot{\widetilde D}$ obeys \eqref{eq:sparse} with a uniform
constant. To see this, the total absolute row and column sums of the
direct perturbation $(A_i W_{ij} B_j)_{i,j\notin U}$, taking the
absolute value after each line sum, are $O(1/n)$ and on average
$O(k/n^2)$. For instance, the row sums are
$A_i\sum_j W_{ij}(B_j-1)$, and the analogous column formula holds.
By the inverse bound just proved, the two vectors of derivatives
of log factors satisfy the same $\ell^1$ estimates. Their contribution
to the entry sum of the derivative is bounded by a constant times
this norm, and to the diagonal sum by a further factor $O(1/n)$.
The direct perturbation already satisfies \eqref{eq:sparse}. Padding
by zeroes and also counting the deleted entries now gives
\begin{equation}\label{eq:dmin}
 \E_U\norm{\dot{\widetilde D}-W}_\Sigma=O(k/n^2),\qquad
 \E_U\lambda(\dot{\widetilde D}-W)=O(k/n^3).
\end{equation}

The logarithmic derivative of $\Psi$ is a trace pairing with
a matrix of entries $O(1/n)$, plus $-\tr W$ in the case of $Z$.
This follows from \eqref{eq:trace} and the series for the inverses.
For fixed $k$ those entries change by $o(1/n)$ on retained indices
when passing to $\widetilde B$. Indeed the retained entries of $B$
change by $O(k/n^2)$, and in a fixed matrix word each removed
intermediate index costs $O(k/n^2)$. The tails of the series after
multiplication by $n$ are uniformly geometric by the row and column
Euclidean bounds on the two end factors. Together with \eqref{eq:dmin}
and the value estimates, this gives
$\E_U|(\Psi(\widetilde B))^{\cdot}-\dot\Psi(B)|=o(n^{-2})$
for fixed $k$. For general $k\le\epsilon n$ both derivatives are
$O(n^{-2})$. Rescaling by $e^{-s}$ and the corresponding ratio of
normalizations, using \eqref{eq:minor} and \eqref{eq:smin}, proves
the minor assertions. For $k>\epsilon n$, use Cauchy's formula on a
fixed disk for $D+wW$ and absorb a factor $n^2$ into $C_1^{k+1}$.

\smallskip\noindent
\emph{Cyclic permutations.}
We now differentiate \eqref{eq:liu}. By \eqref{eq:sparse},
$\E_U\norm{W[U]}_\Sigma=O((k+k^2)/n^3)$ for a uniform $k$-set.
Expanding a determinant derivative by cofactors and using Hadamard's
inequality therefore gives
\[
 \sum_{|U|=k}k\,|(\det D[U])^{\cdot}|
 \le k\binom nk(C_3\sqrt k/n)^{k-1}\frac{C_3(k+k^2)}{n^3}
 \le n^{-2}(C_4/\sqrt k)^k .
\]
After dividing by $p_n$, this bound and the uniform value estimates
for permanent minors permit replacement of undifferentiated
permanents by $p_n P(B)$ at cost $o(n^{-2})$. For the terms with
differentiated permanents combine the mean absolute estimate with
Hadamard's bound on $|\det D[U]|$.
Again the normalized cost is $o(n^{-2})$, since the bounds are
summable over $k$. The empty permanent has zero derivative.
The differentiated determinant identity now gives $\dot Z(B)$.
The minor argument applies once more to this result.
\end{proof}

\section{A common reversal for all upper tails}\label{sec:single}

For a tournament under \eqref{eq:cut} use the scaling factors
$a,b$ of Lemma~\ref{lem:dense}. The ratios $t_i=a_i/b_i$ are
defined up to a common multiplier. Indeed strict convexity in the
scaling proof gives a unique balanced matrix, and the diagonal and
the arcs make its positive support connected as a bipartite graph.

\begin{theorem}\label{th:common}
For each fixed $\delta>0$ and every sufficiently large tournament
satisfying \eqref{eq:cut}, any arc $i\to j$ maximizing $t_i/t_j$
has $\Delta_{ij,\ge L}<0$ simultaneously for $3\le L\le n$.
If all outdegrees differ from $(n-1)/2$ by $o(n)$, every arc with
$t_i\ge t_j$ works for sufficiently large $n$.
In particular in every sufficiently large regular tournament
\emph{every arc} works for all these thresholds.
\end{theorem}

\begin{proof}
Fix an arc $i\to j$ and let $E$ have just two nonzero entries
$E_{ij}=1/n$, $E_{ji}=-1/n$. In Lemma~\ref{lem:patterns} take
$H=T$ and prescribe no excursions. At zero write $D=J+B$,
$g_s=a_sb_s$, and let $x,y$ be the logarithmic derivatives of the
scaling factors, chosen with equal coordinate sum. Put
$U=\diag(a)E\diag(b)$. Then
\begin{equation}\label{eq:linearsystem}
 \begin{gathered}
 x+Dy=-U\one,\qquad y+D\T x=-U\T\one,\\
 W=\dot D=U+\diag(x)D+D\diag(y).
 \end{gathered}
\end{equation}
The inverse bound in the proof of Proposition~\ref{prop:sparse}
gives $\norm x_1+\norm y_1=O(1/n)$, so $W$ satisfies
\eqref{eq:sparse} and $\sum_s|\dot g_s|=O(1/n)$.

Put $V=(2/n)\sum_s g_s$ and $p_{\le m}(V)=\sum_{k=0}^m V^k/k!$,
with $p_{\le-1}=0$. For $N=n-L$, the weighted upper-tail count
$F_{\ge L}$ has logarithmic derivative at zero
\begin{align}
 \frac{\dot F_{\ge L}}{F_{\ge L}(0)}
 &=\frac{a_i b_j-a_j b_i}{n}
   +\frac{\dot Z(B)}{Z(B)}
   +\frac{p_{\le N-1}(V)}{p_{\le N}(V)}\dot V
   +o(n^{-2}). \label{eq:single}
\end{align}
The normalized value in \eqref{eq:uniform} becomes
$Z(B)p_{\le N}(V)+o(1)$ under truncation.
Apply Proposition~\ref{prop:sparse} in the same sum with
$|U'|\le N$ omitted vertices. For each fixed $k=|U'|$ the
mean derivative error is $o(n^{-2})$ and each product of the
$k$ factors $2g_s/n$ is at most $(C/n)^k$. The sum of absolute
derivatives of those products is at most
$C^k/((k-1)!\,n^2)$ for $k\ge1$. For fixed $k$ replacing
their sum by $V^k/k!$ costs $O_k(n^{-3})$ in derivative, by
marking one differentiated index and requiring a repetition.
These summable bounds prove the differentiated approximation
uniformly in $N$. Its main derivative is $O(n^{-2})$, so the
value estimate suffices in the denominator. The extracted factor
has logarithmic derivative equal to the first term of
\eqref{eq:single} exactly.

The last three terms in \eqref{eq:single} are $O(n^{-2})$.
The directed diameter is bounded in terms of $\delta$. Indeed
from any reached set $X$ at least $\delta(n-|X|)$ new vertices
are reachable in one more step, and every vertex has at least
$\delta(n-1)$ in-neighbors. A path from a maximizer of $t$ to a
minimizer thus contains an arc with log ratio at least a fixed
positive multiple of the range of $\log t$. If a maximizing arc
fails along a sequence, \eqref{eq:single} forces that range to be
$O(1/n)$. Normalizing a median to one as in \eqref{eq:level}
then gives $a_s,b_s=1+O(1/n)$ uniformly by the same row and
column sum calculation. In particular $K\one=o(1)$ in maximum norm.

It remains to treat $\norm{K\one}_\infty=o(1)$ and $t_i\ge t_j$.
Here we may take $a_s,b_s=1+o(1)$ uniformly by
Lemma~\ref{lem:scale}. To see that its gap hypothesis holds, recall
the bound $\norm K_{\op}\le2/\pi<2/3$. For a unit complex vector
$v$, bound $|v^*Kv|$ by $(2/n)\sum_{s<t}|\operatorname{Im}(\bar
v_s v_t)|$. Change signs of coordinates to put their arguments in
$[0,\pi)$ and sort by argument. This sum with its factor is then
the absolute quadratic form of the transitive skew matrix divided
by $n$. The latter matrix has eigenvectors $(1,q,\ldots,q^{n-1})$
for $q^n=-1$, with eigenvalues $(1+q)/(n(1-q))$ by summing
geometric series. The largest modulus is $\cot(\pi/(2n))/n<2/\pi$.
Since $K$ is skew, the quadratic form bound gives the asserted norm.

Write $e=E\one$ and $p=(I+K^2)^{-1}e$. Then
\begin{equation}\label{eq:approx}
 x=-p-Kp+o_{\ell^1}(1/n),\qquad y=p-Kp+o_{\ell^1}(1/n).
\end{equation}
In fact $U=E+o_{\Sigma}(1/n)$ and $D=J+K+o_{\max}(1/n)$.
Summing \eqref{eq:linearsystem} shows that the common coordinate
sum of $x,y$ is $o(1/n)$. Thus the $J$ terms can be dropped
with this same $\ell^1$ error. Substituting $y=e+Kx$ into $x+Ky=-e$ gives
$(I+K^2)x=-(I+K)e$ up to the stated error, yielding \eqref{eq:approx}. The inverses have bounded $\ell^1$
operator norm by the geometric series, using the outer row and
column bounds for powers of $K$. In particular $\dot V=o(n^{-2})$.

For matrices use the bilinear pairing $\langle A,H\rangle=\tr(A\T H)$.
The derivative of $\log Z$ pairs $W$ with
\[
 G(B)=-(I-B\T)^{-1}+ B(I-B\T B)^{-1}.
\]
In this pairing we may replace $B$ by $K$ and $W$ by
$E+\diag(x)(J+K)+(J+K)\diag(y)$ at cost $o(n^{-2})$.
Indeed $G(B)+I$ has entries $O(1/n)$ differing from those of
$G(K)+I$ by $o(1/n)$ by the same series argument as for minors.
The replacement in $W$ costs $o(1/n)$ in entry sum and
$o(n^{-2})$ on the diagonal.

Set $A_0=K(I-K^4)^{-1}$ and let $v$ be the diagonal vector of
$-2K^2(I-K^4)^{-1}$. The skew part of $G(K)$ is $2A_0$.
The diagonals of $G(K)(J+K)\T$ and $(J+K)\T G(K)$ are both
$-\one/n+v+o_{\infty}(1/n)$, since $K\one=o_\infty(1)$ and
the symmetric part of $G(K)$ commutes with $K$.
In particular $v\T(x+y)=-2v\T Kp+o(n^{-2})
=2(\xi_i-\xi_j)/n+o(n^{-2})$ by skew symmetry, where
$\xi=K(I+K^2)^{-1}v$. Thus \eqref{eq:approx} gives
\begin{equation}\label{eq:point}
 \frac{\dot Z(B)}{Z(B)}
 = \frac4n(A_0)_{ij}+\frac2n(\xi_i-\xi_j)+o(n^{-2}).
\end{equation}

Take $\rho_0=2/3$. Each row of $K$ has squared norm
$(n-1)/n^2$. Bounding the first and last factors in each power
by the row and column norms gives
\[
 (A_0)_{ij}\ge\frac1n\left(1-\frac{\rho_0^3}{1-\rho_0^4}\right),
 \qquad 0\le v_s-\frac{2(n-1)}{n^2}
 \le\frac{2\rho_0^4}{n(1-\rho_0^4)}.
\]
For the second bound the remaining terms are diagonals of
positive semidefinite powers of $-K^2$. Subtract the midpoint
of this interval from every entry of $v$. Its constant part
contributes $o_\infty(1/n)$ to $\xi$ by $K\one=o_\infty(1)$.
The remaining vector has Euclidean norm at most
$\rho_0^4/(\sqrt n(1-\rho_0^4))$. Each row of
$K(I+K^2)^{-1}$ has norm at most $1/(\sqrt n(1-\rho_0^2))$.
Thus \eqref{eq:point} is bounded below by
\[
 \frac4{n^2}\left(1-\frac{\rho_0^3}{1-\rho_0^4}
 -\frac{\rho_0^4}{(1-\rho_0^2)(1-\rho_0^4)}\right)+o(n^{-2})
 =\frac{244}{325n^2}+o(n^{-2}).
\]
Since $a_i b_j-a_j b_i\ge0$, \eqref{eq:single} and \eqref{eq:der}
give the required strict sign. Regularity permits $a=b=\one$.
\end{proof}

\section{Individual lengths in a regular tournament}\label{sec:length}

A common decrease in upper tails need not mean a decrease at
each length. We now locate the transition for the latter assertion,
up to an additive constant. Throughout this section $K=S/n$ is
from a regular tournament and $E$ is the single-pair direction
of Section~\ref{sec:single}, for the arc $i\to j$.
Write $L_n=\log n/\log(\pi/2)$.

\begin{theorem}\label{th:length}
For all sufficiently large $n$, every arc reversal in every
regular tournament of order $n$ strictly decreases the number
of cycles of each length $\ell$ with $L_n+8\le\ell\le n$.
In the regular tournament on $\mathbb Z/n\mathbb Z$ in which
each vertex beats the next $(n-1)/2$ vertices, the mean change
is strictly positive at each length $6\le\ell\le L_n-1$ with
$\ell\equiv2\pmod4$.
\end{theorem}

The mechanism is a trace term which oscillates with the length,
and a second term which has a fixed sign. Earlier results in
\cite{Repo} give examples at fixed lengths and estimates of the
mean in growing windows. Here we need an error estimate uniform
from short cycles to Hamilton cycles, for one specified arc.
We use falling factorials $(a)_{\underline s}=a(a-1)\cdots(a-s+1)$.
For an $n$ by $n$ matrix $M$, define
\[
 N_\ell(M)=\frac{\ell n^\ell}{(n)_{\underline\ell}}
             \sum_{|I|=\ell}\cyc M[I],\qquad N_\ell(J)=1 .
\]

For a complex parameter $t$ put $B=tK$, $W=tE$, $e=W\one$.
A dot means differentiation at $z=0$ in $J+B+zW$.
For $0\le c\le1$ put $a=1-2c$ and write
\begin{align*}
 Z_c(B)&=\det(I-B)\det(I-aB^2)^{-1/2},\\
 A_c&=B(I-B^2)^{-1}(I-aB^2)^{-1},\\
 v_c&=\diag_{\rm vec}\big(-B^2(I-B^2)^{-1}
                  +(2-3c) B^2(I-aB^2)^{-1}\big),\\
 \xi_c&=B(I-aB^2)^{-1}v_c .
\end{align*}
Here $\diag_{\rm vec}$ extracts the diagonal as a column.
The determinant powers again use the series at the origin.

\begin{proposition}\label{prop:length}
There is a fixed $t_0>1$ such that, uniformly on $|t|\le t_0$
and for all $3\le\ell\le n$, putting $c=\ell/n$ gives
\begin{align}
 N_\ell(J+B)&=Z_c(B)+\tr B^\ell+O(1/n), \label{eq:lengthvalue}\\
 \dot N_\ell&=\ell\tr(B^{\ell-1}W)
 +\frac{ct}{n}Z_c(B)
       \big(4(A_c)_{ij}+2(\xi_{c,i}-\xi_{c,j})\big)
 +O(n^{-3}). \label{eq:lengthder}
\end{align}
\end{proposition}

\subsection{A coefficient identity}

Separate the part affecting the line sums. Put
\[
 \begin{gathered}
 V=W-(e\one\T-\one e\T)/n,\qquad B_z=B+zV,\\
 l=\one+ze,\qquad r=\one-ze,\qquad M_z=B_z+lr\T/n.
 \end{gathered}
\]
Thus $V$ is centered and skew, $\norm V_\Sigma=O(1/n)$,
$\norm e_1=O(1/n)$, and $M_0=J+B$, $\dot M=W$.
Use two auxiliary variables $b,c$ and the formal pairing
functional of \eqref{eq:wick}. Set
\[
 \Omega_z=\begin{pmatrix}0&B_z\\-B_z&0\end{pmatrix},\qquad
 h_j=1+c(l_jr_j-1)+\sqrt c\,(r_j x_j+l_j y_j)+x_j y_j .
\]
The pairing variables are $(x_1,\ldots,x_n,y_1,\ldots,y_n)$.
Form the polynomial
\begin{equation}\label{eq:calH}
 \mathcal H(b,c,z)=
 \sum_{\varnothing\ne I\subseteq[n]}(-1)^{|I|-1}|I|\,
 b^{|I|}\det M_z[I]\,
 \mathcal W_{b\Omega_z}\prod_{j\notin I} h_j .
\end{equation}
Square roots of $c$ disappear by parity. Up through first order
in $z$, a term $b^s c^q$ has $q\le s$ and $s+q\le n$.
Indeed the constant correction $l_jr_j-1$ then vanishes,
each pair gives one $b$, and $2q$ linear factors replace
$q$ quadratic ones.

For the value and first derivative, $N_\ell(M_z)$ results from
the following linear replacement on monomials:
\begin{equation}\label{eq:replace}
 b^s c^q\longmapsto
 \frac{n^s(\ell-s)_{\underline q}}{(n)_{\underline{s+q}}}
 \quad(s\le\ell),\qquad 0\quad(s>\ell).
\end{equation}
To verify this and control high degrees, insert an extra variable
$u$ to record $s$. Let $T$ have the exponential distribution of
mean one, and put $w=\sqrt{T/n}$. Consider
\begin{align}
 \mathcal P(u,z)
 ={}&\frac{n^\ell}{(n)_{\underline\ell}}[q_0^\ell]\,
 \E_T\sum_{\varnothing\ne I} (-1)^{|I|-1}|I|
 (uq_0)^{|I|}\det M_z[I] \notag\\
 &\hspace{6mm}\cdot\mathcal W_{u\Omega_z}
 \prod_{j\notin I}\big(1+q_0(wl_j+x_j)(wr_j+y_j)\big).
 \label{eq:Paux}
\end{align}
At $u=1$ this is exactly $N_\ell(M_z)$ by
\eqref{eq:liu} on each $\ell$-set. Indeed on any selected
set the pairing expansion supplies the permanent of the
$B_z$ part on the paired rows and columns. The $p$ remaining
rows and columns give the rank-one permanent through
$\E w^{2p}=p!/n^p$.
Factor out $(1+q_0 w^2)^n$. The polynomial remaining under
the expectation is \eqref{eq:calH} with
$b=uq_0/(1+q_0w^2)$, $c=q_0 w^2/(1+q_0 w^2)$, by rescaling
the pairing variables. A monomial gives
\[
 u^s\frac{n^\ell}{(n)_{\underline\ell}}
 \binom{n-s-q}{\ell-s-q}\frac{(\ell-s)!}{n^{\ell-s}}
\]
when $s+q\le\ell$ and zero otherwise. This proves
\eqref{eq:replace}, retaining $u^s$.

\subsection{The high degrees}

Fix $t_0>1$ and $u_0>1$ close enough to one that
$u_0t_0(2/\pi)<1$. For $|u|\le u_0$ and $|z|\le1$,
$\norm{uB_z}_{\op}$ stays uniformly below one at large $n$.
We claim $|\mathcal P(u,z)|\le \exp(C\sqrt n)$.
Use the complex Gaussian representation of Section~\ref{sec:complex}
for $uB_z$. The two centered vectors $X,Y$ have squared norm
$Q$ with $\E e^Q\le \exp(C\sqrt n)$. By orthogonality to
$\one$ and $\norm e_2=O(1/n)$,
\[
 \norm{wl+X}_2^2,\ \norm{wr+Y}_2^2
 \le(1+O(n^{-3/2}))(T+Q).
\]
For coefficient extraction take $|q_0|=R=n/\max(1,n-\ell)$.
Use $|1+q_0 xy|\le(1+R|x|^2)^{1/2}(1+R|y|^2)^{1/2}$
and the arithmetic--geometric mean on each vector, omitting
$k=|I|$ indices. The modulus of the product in
\eqref{eq:Paux} is at most
\[
 \exp(k+O(1))(1+R(T+Q)/n)^{n-k},
\]
since $(n/(n-k))^{n-k}\le e^k$, with the empty product
understood. Integration in $T$ after the substitution
$y=T+Q+n/R$ gives an upper bound
\[
 \exp(k+O(1))e^{Q+n/R}(R/n)^{n-k}(n-k)!.
\]
Combining with $R^{k-\ell} n^\ell/(n)_{\underline\ell}$
leaves, apart from $\exp(k+O(1))e^Q$, the factor
\[
 e^{n/R}(R/n)^{n-\ell}(n-\ell)!\,
 \frac{n^k}{(n)_{\underline k}}\le C\sqrt n\,e^k
\]
by Stirling's bound and $(n)_{\underline k}\ge(n/e)^k$.
Hadamard's inequality gives
\[
 \sum_{|I|=k}k|\det M_z[I]|\le k(C/\sqrt k)^k,
\]
which absorbs all exponential factors in $k$. This proves
the claim. Cauchy's estimates in $u,z$ therefore allow us to
discard $s>K_0\sqrt n$ with exponentially small total error
in both the value and derivative, taking $K_0$ sufficiently
large. The exponential here is in $\sqrt n$.

\subsection{The low degrees}

We calculate \eqref{eq:calH} through first order in $z$.
The following functions depend also on $b,c$. Write
\[
 D(b)=\det(I-bB),\quad
 P(b)=-b\,\partial_b\{(1-b)D(b)\},\quad
 \chi=\det(I-a b^2 B^2)^{-1/2}.
\]
Here $P$ is local notation for a polynomial. Set
\[
 \begin{gathered}
 R=bB(I-a b^2B^2)^{-1},\qquad U=b^2B^2(I-a b^2B^2)^{-1},\\
 p_j=\sum_{I\ni j}(-1)^{|I|-1}|I|b^{|I|}\det M_0[I].
 \end{gathered}
\]
Thus $P$ sums the same signed terms over all $I$, since
$\det(I-bM_0)=(1-b)D(b)$. Put $p=(p_j)_j$. Define
\begin{align}
 H_0(b,c)&=\chi P,\notag\\
 H_1(b,c)&=\partial_V(\chi P)
     +2c\chi e\T R\big(p+(2-3c)P\,\diag_{\rm vec}U\big).
 \label{eq:Hone}
\end{align}
The symbol $\partial_V$ denotes variation of $B$ in the
centered direction $V$. In the determinant sum the rank-one
variation has zero contribution at first order. In fact for
$B_z$ centered the factor beyond $\det(I-bB_z)$ is
$1-(b/n)r\T(I-bB_z)^{-1}l=1-b+O(z^2)$.

Choose $b_0>1$ and a complex neighborhood of $[0,1]$ for $c$
sufficiently small that all resolvents below converge geometrically
on a slightly larger domain, with $|b|\le b_0$. Use absolute
coefficient sums in $b$ at radius $b_0$, uniformly in this
neighborhood. In this norm $H_0=O(1)$ and $H_1=O(n^{-2})$.
Indeed the trace series apply as before, and a differentiated
trace of degree at least two contains $V$ of entry sum $O(1/n)$
paired with entries $O(1/n)$, with a geometric bound in the
degree. Linear traces vanish. Also $p_j=O(1/n)$ by the
Hadamard bound restricted to sets containing $j$, and $R,U$
have entries $O(1/n)$.

We claim the following bounds for the coefficient sums
restricted to $0\le s\le K_0\sqrt n$:
\begin{align}
 \mathcal H(b,c,0)-H_0(b,c)&=O(1/n),\notag\\
 \dot{\mathcal H}(b,c,0)-H_1(b,c)&=O(n^{-3}).
 \label{eq:lowpair}
\end{align}
We prove them by the quadratic change of pairing functional
used in \eqref{eq:wick}. For one label put
\[
 L=\sqrt c(x+y),\qquad Q=xy-c(x+y)^2/2.
\]
Since the total linear form is killed by $\Omega_z$, we can
extract $e^Q$ at every label, replacing the included factors
by $h_j e^{-L-Q}$ and the omitted factors by $e^{-L-Q}$.
With
\[
 H=\begin{pmatrix}-cI&(1-c)I\\(1-c)I&-cI\end{pmatrix}
\]
the new covariance and prefactor are
\[
 \Gamma_z=(I-b\Omega_z H)^{-1}b\Omega_z,\qquad
 \det(I-b\Omega_z H)^{-1/2}.
\]
This is the same formal Gaussian identity, now for a symmetric
quadratic form. It follows by completing the square with a
positive definite covariance at small real $b$, then by
polynomial identity at each coefficient. The norm of $H$ is
$\max(1,|1-2c|)$. At zero, block multiplication gives prefactor
$\chi$ and
\begin{equation}\label{eq:newcov}
 \Gamma_0=
 \begin{pmatrix}
 cU&R+(1-c)U\\
 -R+(1-c)U&cU
 \end{pmatrix}.
\end{equation}
Indeed $(\Omega_0 H)^2$ has both diagonal blocks $aB^2$ and
zero off-diagonal blocks, and the block determinant is
$\det(I-a b^2 B^2)$. These identities also apply with $B_z$.

Here are estimates for the terms left after this extraction.
Entries of $\Gamma_0$ have coefficient norm $O(1/n)$.
The derivative $\dot\Gamma$ has sum of entry norms $O(1/n)$,
and the sum for pairs on the same label, including $x_i,y_i$,
is $O(n^{-2})$. Indeed
\[
 \dot\Gamma=(I-b\Omega_0 H)^{-1} b\dot\Omega
             (I-bH\Omega_0)^{-1}.
\]
Both inverses differ from the identity by entries of norm
$O(1/n)$ by the outer row and column estimate. The middle
factor has zero entries on each same-label pair.
The estimate follows by expanding the two inverses about the
identity as in Proposition~\ref{prop:sparse}.

At $z=0$ an included factor $h_j e^{-L-Q}$ is one plus terms
of degree at least three. An omitted factor $e^{-L-Q}$ can
begin at degree one above its constant. At total positive
degree $2d$ let $v$ be the number of nonconstant included
labels. Thus $3v\le2d$. For a fixed omitted set of size $k$,
the absolute coefficient sum from these terms is at most
\[
 \binom nv 2^k C^d(2d-1)!!\,n^{-d}
 \ \le\ 2^k C_1^d(d/n)^{d-v}.
\]
In fact after choosing the nonconstant labels, distributing
$2d$ factors of two kinds among at most $2d$ labels costs
at most an exponential in $d$. The local Taylor coefficients
are bounded exponentially as well. For the last inequality
use $d^v/v!\le e^d$. The factor $2^k$ is harmless under the
summable determinant bound. Since each pairing consumes at
least one power of $b$ we need only $d\le K_0\sqrt n$.
Summing gives $O(1/n)$: for $d<6$ use $d-v\ge1$, and
thereafter sum the geometric bound from $d-v\ge d/3$.
The constant term in the pairing variables gives $\chi P$.
This proves the first part of \eqref{eq:lowpair}.

Differentiating the covariance in a nonconstant pairing costs
a factor $O(d/n^2)$ on the summed bound. To see this, use the
Hadamard majorant for determinants, which depends only on $k$,
and average over injective assignments of all distinct labels,
including the omitted ones. A marked pair has mean norm
$O(n^{-3})$ whether or not its labels agree. The same-label
estimate above is needed here. Differentiating the prefactor
also costs $O(n^{-2})$. For the determinant minor derivative
use that $\dot M=W$ is supported on the prescribed pair.
Both labels must be in $I$, and a cofactor bound gives
\[
 \sum_{|I|=k} k\, |(\det M_z[I])^{\cdot}|
 \le k\binom{n-2}{k-2}(2|t|/n)
               (C\sqrt k/n)^{k-1}
 \le n^{-2}(C_2/\sqrt k)^k
\]
for $k\ge2$, with zero for $k=1$. Thus these differentiations
give the first term of \eqref{eq:Hone}, with error $O(n^{-3})$.

It remains to differentiate an included factor. Its derivative
at label $i'$ is
\[
 e_{i'}\sqrt c\,(y_{i'}-x_{i'})e^{-L-Q}.
\]
Its absolute weights sum to $O(1/n)$ over $i'$.
If $v$ counts the \emph{other} nonconstant included labels,
$3v+1\le2d$. The same bound with the extra factor $O(1/n)$
gives $O(n^{-3})$ whenever $d-v\ge2$. Indeed take $d<12$
separately and then sum the geometric bound from $d-v\ge d/3$.
The only exceptions
are $(d,v)=(1,0),(2,1)$. We give the contractions explicitly.

The quadratic term at $i'$ gives zero because the diagonal
entries of the two diagonal blocks in \eqref{eq:newcov} agree.
Pairing the linear part with the linear term $-L$ at an
omitted label $j'$ gives $2c e_{i'}R_{i'j'}$. Pairing it
with the cubic at another included label $j'$ gives
$2c(2-3c)e_{i'}R_{i'j'}U_{j'j'}$. Indeed that cubic is
\[
 -\sqrt c(x+y)xy+(c^{3/2}/3)(x+y)^3 .
\]
Either first partial derivative has pairing expectation
$\sqrt c(3c-2)U_{j'j'}$, and $y_{i'}-x_{i'}$ pairs with
$x_{j'}+y_{j'}$ to give $-2R_{i'j'}$.
In the first sum we may remove the requirement $i'\notin I$,
and in the second both requirements $i',j'\notin I$, at total
cost $O(n^{-3})$. Indeed the unrestricted absolute estimate
is $O(n^{-2})$ after summing the determinant majorant
($O(k/n^2)$ at fixed $I$ for the first sum), and a prescribed
additional distinct label belongs to a uniform $k$-set with
probability $O(k/n)$. Coincident indices contribute zero by
$R_{i'i'}=0$. These are precisely the last two contributions
to \eqref{eq:Hone}, proving \eqref{eq:lowpair}.

\subsection{Recovering a specified length}

We detail the effect of \eqref{eq:replace}. For
$s\le\min(\ell,K_0\sqrt n)$ and a polynomial $p$ of degree
at most $s$, applying that replacement to $b^s p(c)$ gives
\begin{equation}\label{eq:replaceerror}
 p(\ell/n)+O\big((s+1)^2\sup |p|/n\big),
\end{equation}
Take the supremum on the fixed complex neighborhood of $[0,1]$.
To see the estimate, first observe that
$n^s/(n)_{\underline s}=1+O(s^2/n)$ in this range.
The remaining linear functional maps $c^q$ to
$(\ell-s)_{\underline q}/(n-s)_{\underline q}$.
These are product moments when sampling without replacement
from $N=n-s$ numbers $z_i$ consisting of $\ell-s$ ones
and the rest zeros. Write $\theta=(\ell-s)/N$.
On $(c-\theta)^q$ the functional takes the value
\[
 \binom Nq^{-1}[w^q]\prod_{i=1}^N (1+w(z_i-\theta)).
\]
The linear coefficient vanishes. For $q\ge2$ the product
is bounded in modulus by $\exp(N|w|^2/2)$, using
$|1+x|\le\exp(\operatorname{Re}x+|x|^2/2)$. At radius
$\sqrt{q/N}$ the resulting bound on the functional is
$(e q/N)^{q/2}$, since $\binom Nq\ge(N/q)^q$.
Taylor expansion about $\theta$ and Cauchy's bound on the
coefficients give total cost $O(\sup |p|/n)$ beyond the
constant term. For example take $q=2,3$ separately and
use $q/N=O(n^{-1/2})$ on the remaining geometric tail.
Replacing $\theta$ by $\ell/n$ proves \eqref{eq:replaceerror}.

For $\epsilon=0,1$, apply this to the coefficients in $b$ of
the value or first derivative of $\mathcal H$ at zero.
Use \eqref{eq:lowpair} and the bounds on $H_\epsilon$.
The error after summation is $O(n^{-1-2\epsilon})$, since the
coefficient bounds have an extra factor $b_0^{-s}$. The same
bound absorbs the high-degree error from \eqref{eq:Paux}.
Thus the answer is
\[
 \sum_{s=0}^\ell [b^s]H_\epsilon(b,\ell/n)
          +O(n^{-1-2\epsilon}).
\]
Here and in this display the coefficients in $b$ are summed
at $b=1$. To recover the tail $s>\ell$ we may replace
$c=\ell/n$ in the tail by zero, at cost
$O(n^{-2\epsilon}(\ell/n)b_0^{-\ell})=O(n^{-1-2\epsilon})$,
by analyticity in $c$. At zero, $\chi=D(b)^{-1}$, and
\[
 H_0(b,0)=b+(1-b)\sum_{s\ge1}b^s\tr B^s,\qquad
 H_1(b,0)=\partial_V H_0(b,0).
\]
It follows by telescoping that replacing the partial sum
by $H_\epsilon(1,\ell/n)$ requires adding $\tr B^\ell$
for the value and $\ell\tr(B^{\ell-1}V)$ for the derivative.
In the latter trace $V$ can be replaced by $W$ by centering.

It remains to evaluate \eqref{eq:Hone} at $b=1$.
Here $\chi P=Z_c(B)$ and logarithmic differentiation gives
\[
 \partial_V\log Z_c(B)=-2c\tr(A_c V)
        =4ct(A_c)_{ij}/n .
\]
Indeed only the skew part of the resolvent contributes
against $V$, and $A_c$ is centered.
For $p_j$ subtract the polynomial omitting $j$ from $P$.
The corresponding determinant omitting $j$ is
\[
 \det\big((I-bM_0)[\{j\}^c]\big)
 =D(b)\big((1-b)(I-bB)^{-1}_{jj}+b/n\big),
\]
where the determinant on the left is taken on the indicated
principal submatrix. This follows by the diagonal cofactor
identity and $B\one=B\T\one=0$. Taking $-b\partial_b$ at
one and subtracting gives, up to a common constant,
\[
 p_j/P=-[B^2(I-B^2)^{-1}]_{jj}.
\]
The common constant disappears under $R$. Thus the last
part of \eqref{eq:Hone} gives $2cZ_c(B)e\T\xi_c$.
This proves Proposition~\ref{prop:length}.

\subsection{Sign of the nonoscillating term}

We give a uniform lower bound for $0\le t,c\le1$:
\begin{equation}\label{eq:marginlength}
 4(A_c)_{ij}+2(\xi_{c,i}-\xi_{c,j})
 \ \ge\ \frac{44t}{169n}.
\end{equation}
Use $\rho=2/3$ and $T_0=\rho^2=4/9$. By the two outer
row bounds and the spectral theorem,
\[
 |(A_c-B)_{ij}|\le \frac{t^2}n
 \max_{0\le s\le\rho}
 \frac{s|1+a+a s^2|}{(1+s^2)(1+a s^2)} .
\]
Indeed divide the scalar multiplier of $B$ minus one by
$s$ in modulus. It is enough to check the ends of each
range of $a$, since $1/((1+s^2)(1+a s^2))$ decreases in $a$.
For $0\le a\le1$ the maximum is at most $132/169$, from
$s(2+s^2)/(1+s^2)^2$ at $s=2/3$. This function is increasing
there since $2-3s^2-s^4>0$. For $-1\le a\le0$ the bound is
$6/13$, using $s/(1+s^2)$ and $s^3/(1-s^4)$.

Write $v_c$ as the diagonal of $(-B^2)F(-B^2)$, where
\[
 F(x)=\frac1{1+x}-\frac{1+3a}{2(1+a x)}.
\]
For $0\le x<y\le T_0$ the difference $F(x)-F(y)$ equals
\[
 (y-x)\left(\frac1{(1+x)(1+y)}
  -\frac{a(1+3a)}{2(1+a x)(1+a y)}\right).
\]
For $0\le a\le1$ the second fraction increases from zero to
twice the first, so the oscillation of $F$ is at most $4/13$.
For $-1\le a\le-1/3$ the second fraction is between zero
and $1/((1-x)(1-y))$. Hence the oscillation is at most
$\max(4/13,2T_0^2/(1-T_0^2))=32/65$ by the two endpoint
differences. For $-1/3\le a\le0$ the bound
$4/13+T_0/(24(1-T_0/3)^2)<32/65$ suffices.

All diagonal entries of $-B^2$ equal $t^2(n-1)/n^2$.
Subtract the midpoint of the resulting interval for $v_c$,
which leaves $\xi_c$ unchanged. Using the row norm bound
for $B(I-aB^2)^{-1}$ gives
\[
 |\xi_{c,i}|\le
 \frac{t^3}{2n}\frac{\operatorname{osc}F}{\min(1,1+aT_0)} .
\]
Since $B_{ij}=t/n$, the two lower bounds after removing
$4t/n$ as a factor are $1-132/169-2/13=11/169$ and
$1-6/13-144/325=31/325$, proving \eqref{eq:marginlength}.

\begin{proof}[Proof of Theorem~\ref{th:length}]
Take $t=1$. We have $Z_c(K)\ge1$, by comparing the factors
$(1+s^2)^{1/2}/(1+a s^2)^{1/2}$ for singular values $s$.
The trace in \eqref{eq:lengthder} satisfies
\[
 |\ell\tr(K^{\ell-1}E)|\le
 (2\ell/n^2)(2/\pi)^{\ell-3}
\]
by the row and column bounds and the sharp operator norm
bound of Section~\ref{sec:single}. For $\ell\ge L_n+8$
this is at most $2(2/\pi)^5\ell/n^3$.
As $2(2/\pi)^5<44/169$, \eqref{eq:marginlength} gives a
strictly positive derivative for large $n$, since the remaining
error is $O(n^{-3})$ and $\ell\to\infty$.
The sign in \eqref{eq:der} proves the first assertion.

For the second assertion sum \eqref{eq:lengthder} over the arcs.
Their $E$ sum to $K$ and the $\xi_c$ term cancels by regularity.
The sum is
\[
 \ell\tr K^\ell+
 2c Z_c(K)\sum_j \frac{\sigma_j^2}
      {(1+\sigma_j^2)(1+(1-2c)\sigma_j^2)}
 +O(1/n).
\]
For $\ell=O(\log n)$ the second term is at most
$(2+o(1))\ell/n$ since $Z_c(K)=1+O(c)$.
In the cyclic example the first Fourier character gives
a pair of singular values $\cot(\pi/(2n))/n=2/\pi+O(n^{-2})$
by summing the sines of the positive steps. At the indicated
lengths $\tr K^\ell=-\sum_j\sigma_j^\ell$. The first term
is therefore at most $-(2-o(1))\ell(2/\pi)^\ell$.
For $\ell\le L_n/2$ this dominates all the other terms in
magnitude. Above $L_n/2$ and up to $L_n-1$, use
$(2/\pi)^\ell\ge\pi/(2n)$ and $\ell\to\infty$.
Thus the sum of derivatives is negative, as required.
\end{proof}

These cyclic examples are prime. Indeed any module with a pair
of vertices, translated so the pair is $0,d$ with
$1\le d\le(n-1)/2$, contains every vertex between them, since
each distinguishes the pair. In particular it contains $0,1$.
The vertex $(n+1)/2$ distinguishes these. Applying the same
interval argument from $1$ to $(n+1)/2$ and then from there to
$0$ gives the whole tournament.

\section{Arbitrary exteriors of regular modules}\label{sec:modules}

A module is a set $H$ such that each vertex outside it beats all of
$H$ or loses to all of $H$. Write $h_{j,\ell}(H)$ for the
number of ordered $j$-tuples of disjoint nonempty directed
simple paths in $H$ using exactly $\ell$ vertices between them.
Singleton paths are permitted.

\begin{lemma}\label{lem:longpaths}
There is an absolute $\ell_0$ such that in any sufficiently large
regular tournament of order $n$ every arc reversal strictly
decreases $h_{j,\ell}$ whenever $\ell_0\le\ell\le n$ and
$1\le j\le\ell-2$.
\end{lemma}

\begin{proof}
Write $P_\ell(t)$ for $\dot N_\ell$ in
Proposition~\ref{prop:length}, and $c=\ell/n$.
The polynomial $P_\ell$ has degree at most $\ell$ and is
divisible by $t^2$. Indeed transposition makes the cyclic
sum even in $t$, and the constant term does not vary with $z$.
Define
\[
 H_\ell(t)=\frac{n^2}{ct^2}
      \left(P_\ell(t)-\ell t^\ell\tr(K^{\ell-1}E)\right).
\]
Uniformly for $|t|\le t_0$ this is bounded. Moreover, uniformly
on $[0,1]$ it is at least $44/169-O(1/\ell)$.
In fact the term involving $Z_c$ in \eqref{eq:lengthder}
is holomorphic, has a double zero at zero and is
$O(c/n^2)$ on the disk by the entry bounds. The error term
therefore has a double zero as well, and dividing by $t^2$
preserves the uniform $O(n^{-3})$ bound by the maximum modulus
principle. Apply \eqref{eq:marginlength} and $Z_c(tK)\ge1$
on the real interval.

Add $u\one\one\T$ to $(n/2)(J+K+zE)$, and sum cyclic products
over all $\ell$-sets. A term of degree $j\ge1$ in $u$ marks
$j$ steps around a cyclic order. Cutting at those steps gives
an ordered tuple of paths with $j$ choices of the first path.
Conversely such a tuple determines the marked cycle on forgetting
which path was first. For $\ell\ge3$ the derivative at zero
in $z$ of this coefficient is $-\Delta h_{j,\ell}/(2j)$,
with $\Delta$ denoting after minus before. Indeed a tuple can
use only one of the two opposed steps, at most once.

The perturbed matrix is
$(n/2)(1+2u)\{J+t(K+zE)\}$ with $t=(1+2u)^{-1}$.
The trace term of $P_\ell(t)$ contributes only at $u$-degree
zero, which is why the logarithmic obstruction from
Theorem~\ref{th:length} disappears here. More precisely,
\[
 \frac{-\Delta h_{j,\ell}}{2j}
 =\frac{(n)_{\underline\ell}}{\ell\,2^\ell}\frac{c}{n^2}
   [u^j](1+2u)^{\ell-2}H_\ell((1+2u)^{-1}).
\]
Put $m=\ell-2$ and $H_\ell(t)=\sum_{s=0}^m h_s t^s$.
Dividing the extracted coefficient by $2^j\binom mj$ gives
\[
 \sum_{s=0}^m h_s\frac{(m-j)_{\underline s}}{m_{\underline s}}
       =H_\ell(1-j/m)+O(1/m).
\]
Indeed the falling factorial ratio differs from $(1-j/m)^s$
by at most $\binom s2/m$ by coupling sampling with and without
replacement. Cauchy's estimate gives $|h_s|\le C t_0^{-s}$.
This proves strict descent for all $\ell\ge\ell_0$ by choosing
$\ell_0$ large enough. The cases of $j=\ell-1,\ell$ are
orientation independent, since the paths then have at most
one step in total.

\end{proof}

\subsection{Short path tuples}

We now consider tuples using a bounded number of vertices. The
weights supplied by cutting at least one step have a useful
convexity which is absent for the internal cycle count.

\begin{lemma}\label{lem:short}
For each fixed $\ell\ge3$ and $1\le j\le\ell-2$, every arc of
every sufficiently large regular tournament gives
$\Delta h_{j,\ell}<0$.
\end{lemma}

\begin{proof}
Use the notation of Section~\ref{sec:length}, renaming the
marked arc $i\to i'$ to reserve $j$ for the path count.
Set $L=\ell-1$, $D=J+tK$ and let $P_{uv}$ be the weighted
sum of simple $L$-step paths from $u$ to $v$ with step weights
from $D$. The derivative $P_\ell(t)$ in the preceding proof is
\[
 \frac{\ell n^\ell}{(n)_{\underline\ell}}\,
       \frac{t}{n}(P_{i'i}-P_{ii'}).
\]
For distinct endpoints we may compute $P$ by subtracting
single coincidences from unrestricted walks:
\begin{equation}\label{eq:walks}
 P_{uv}=(D^L)_{uv}
 -\sum_{\substack{a+q+b=L\\q\ge1}}
 \big(D^a\diag(\diag_{\rm vec}(D^q)) D^b\big)_{uv}
 +O_\ell(n^{-3}).
\end{equation}
The error is coefficientwise in $t$. Each coincidence fixes
equality of two positions. Two distinct such constraints
either force the two different endpoints to agree or reduce
the number of free labels from $L-1$ by at least two.
All weights have coefficient sum at most $2/n$ per step.
This proves the bound by inclusion-exclusion for fixed $\ell$.

For $s\ge1$ put $v_{2s}=\diag_{\rm vec}K^{2s}$ and define
\[
 B_s=s(K^{2s-1})_{ii'}
   +\tfrac12\big(z_{s,i}-z_{s,i'}\big),\qquad
 z_s=\sum_{\substack{r+p=s\\r,p\ge1}}K^{2r-1}v_{2p}.
\]
Up to a strictly positive multiplier, the sign of
$-\Delta h_{j,\ell}$ is the sign of
\begin{equation}\label{eq:weightedshort}
 \sum_{s\ge1} w_s B_s+O_\ell(n^{-2}),\qquad
 w_s=\binom{\ell-2s}{j}\big/\binom{\ell-2}{j},
\end{equation}
where the numerator is zero for $\ell-2s<j$.
To see this, recall that the coefficient operation on
$P_\ell(t)$ sends $t^a$ to $2^j\binom{\ell-a}{j}$.
It annihilates $t^\ell$ since $j\ge1$. For $q\ge1$,
$D^q=J+t^q K^q$. The unrestricted term in \eqref{eq:walks}
therefore gives zero after antisymmetrizing and extracting.
The $1/n$ part of the diagonal contributes
$(2s)K^{2s-1}/n$ at power $2s-1$ before antisymmetrizing,
since there are $2s$ splits of $a+b=2s-1$.
For the other part, $q=2p$ must be even. Using powers of $K$
on both sides of the diagonal gives only the annihilated degree,
where a zeroth power means $I$. Two copies of $J$ give a
symmetric term. With just one $J$, summing the two placements
leaves the skew term from $K^{2r-1}$ and $v_{2p}$ exactly
when $2r-1+2p\le L-1$. This gives
$2(z_{s,i}-z_{s,i'})/n$ in the difference at degree $2s-1$.
Together the two contributions are $4B_s/n$, proving
\eqref{eq:weightedshort}.

The weights are nonnegative, decreasing and convex, start at
one and are eventually zero. Indeed $\binom{x}{j}$ extended
by zero to integers $x<j$ is convex for $j\ge1$ by Pascal's
identity. Thus $w$ is a convex combination of
\[
 w_s^{(m)}=(m+1-s)_+/m\qquad(m\ge1)
\]
with coefficients $m(w_m-2w_{m+1}+w_{m+2})$, by telescoping.
We bound \eqref{eq:weightedshort} for each of these sequences.

Put $S_0=-K^2$ and $\rho=16/25>2/\pi$.
The first sum becomes the $(i,i')$ entry of $K F_m(S_0)$,
where, for $0\le x\le\rho^2$,
\begin{align*}
 F_m(x)&=\sum_{s=1}^m s w_s^{(m)}(-x)^{s-1}\\
 &=\frac1{(1+x)^2}+
   \frac{2x+(-x)^{m+1}(m+2+mx)}{m(1+x)^3}.
\end{align*}
The alternating terms decrease in magnitude because
$2x<1$, so $F_m(x)\le1$. Also
$(m+2+mx)x^m\le 2$ since it decreases in $m$ for $x\le\rho^2$
and the bound holds at one. Hence $F_m(x)\ge(1+x)^{-2}$.
As in the proof of \eqref{eq:marginlength}, the deviation
of this entry from $1/n$ is at most
$\rho(2+\rho^2)/(n(1+\rho^2)^2)$.

To control the second sum, put
\[
 V_r=\sum_{p\ge1}w_{p+r}^{(m)}v_{2p},\qquad
 T_r=\sum_{s=1}^r K^{2s-1}.
\]
Then $\sum_s w_s^{(m)}z_s=\sum_{r=1}^{m-1}T_r(V_r-V_{r+1})$.
Every row of $T_r$ has norm at most $1/\sqrt n$, since
$\sum_{a=0}^{r-1}(-x)^a\in[1-\rho^2,1]$ on the spectral
interval. Moreover
\[
 V_r-V_{r+1}=\frac1m\diag_{\rm vec}
       \left(K^2\sum_{a=0}^{m-r-1}(-S_0)^a\right).
\]
The same spectral bounds and the constant diagonal of $S_0$
place all coordinates in an interval of length at most
$\rho^2/(mn)$. Subtracting its midpoint has no effect under
$T_r$. Therefore every coordinate of the summed vector has
modulus at most $\rho^2/(2n)$. Altogether
\[
 n\sum_s w_s B_s\ \ge\
 1-\frac{\rho(2+\rho^2)}{(1+\rho^2)^2}-\frac{\rho^2}2
 > \frac1{100}.
\]
This proves the lemma.
\end{proof}

\begin{theorem}\label{th:module}
In every sufficiently large regular tournament of order $n$,
each reversal strictly decreases $h_{j,\ell}$ for every
$3\le\ell\le n$ and $1\le j\le\ell-2$.
Every internal arc of such a module in an arbitrary tournament
decreases the total cycle count. If the ambient tournament
is strong, each such arc strictly decreases every upper tail
of the ambient cycle counts.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:longpaths} and take the maximum of
the finitely many sufficient orders from Lemma~\ref{lem:short}
for the remaining pairs $(j,\ell)$. For each $j$ the counts
with $\ell=j,j+1$ are independent of orientation.
Thus every upper tail of $h_{j,\ell}$ over $\ell$ decreases
strictly whenever $j\le n-2$ and the lower threshold is
at most $n$.

In a mixed cycle fix the exterior vertices in cyclic
order starting with their least label, and specify which $j$
gaps contain internal runs. The module condition makes this
either impossible or counted exactly by $h_{j,\ell}$ at
occupancy $\ell$, since all exterior incidences are uniform.
A length threshold in the ambient tournament translates into
a lower bound on $\ell$. The mixed contribution never increases.
Cycles inside the module give strict descent in the total by
Theorem~\ref{th:common}.

If the ambient tournament is strong and the module is proper,
contract the module to one vertex. The quotient is strong
by projecting paths, so it has a Hamilton cycle. For completeness,
a longest cycle in a strong tournament can insert any exterior
vertex having both kinds of neighbors on it. If no insertion
is possible and vertices remain, some vertex beaten by the
cycle beats a vertex dominating the cycle, by strong connectivity.
The pair can be inserted together, a contradiction.
The quotient Hamilton cycle supplies a choice of all exterior
vertices with one internal run. This choice contributes strictly
at every threshold, as claimed. If the module is the whole
tournament, use Theorem~\ref{th:common}.
\end{proof}

\subsection{One choice for all exteriors near regularity}\label{sec:near}

The preceding theorem for regular modules works with every arc.
If we only ask for a single arc, we can allow a fixed amount
of degree variation.

\begin{theorem}\label{th:near}
There are absolute constants $\epsilon>0$ and $n_0$ with
the following property. Let $H$ have order $n\ge n_0$ and
all its outdegrees differ from $(n-1)/2$ by at most $\epsilon n$.
One arc of $H$ strictly decreases its total cycle count in
\emph{every} tournament containing $H$ as a module. The same
arc strictly decreases every upper tail of cycle lengths in
every such strong tournament.
\end{theorem}

The choice must be made without knowing how often a cycle
will visit the module. We first give the coefficient argument
which lets us do this.

\begin{lemma}\label{lem:saddle}
Let $m\to\infty$ and suppose
\[
 P_m(w)=(1+w)^m\exp\{F_m((1+w)^{-1})\}\,H_m((1+w)^{-1})
\]
is a polynomial of degree at most $m$. Suppose $F_m,H_m$ are
holomorphic on a fixed disk $|t|\le b$, $b>1$, real on $[0,1]$,
and the identity is given wherever $|(1+w)^{-1}|\le b$.
On the disk assume $|F_m|=o(m)$ and $|H_m|=O(1)$, and on
$[0,1]$ assume $H_m\ge c>0$ uniformly. Then every coefficient
from degree zero through $m$ is strictly positive for large $m$.
\end{lemma}

\begin{proof}
Write $F,H$ for the two functions. For bounded $j$, the
polynomials $P_m(z/m)/P_m(0)$ tend to $e^z$ uniformly on
bounded sets by the derivative bounds on a slightly smaller
disk. This gives positivity at degree $j$. Apply the same
argument to $w^m P_m(1/w)$ at the other end, where the
arguments of $F,H$ become $w/(1+w)$.

Suppose $j,m-j\to\infty$. Choose $0<q<1$ satisfying
\[
 j=mq-q(1-q)F'(1-q),\qquad r=q/(1-q),\qquad
 V=mq(1-q).
\]
The right side of the first equation increases from zero to
$m$ since $F',F''=o(m)$ on $[0,1]$, and $V\to\infty$ by
comparison with $j(m-j)/m$. Extract the coefficient on
$w=r e^{i\theta}$, $-\pi\le\theta\le\pi$. Put
$t=(1+w)^{-1}$, $t_*=1-q$ and choose $1<b'<b$.
For $|t|\le b'$ we have
\[
 |t-t_*|^2+|\operatorname{Re}(t-t_*)|
 \le C q(1-q)(1-\cos\theta).
\]
Indeed $t-t_*=-q(1-q)(e^{i\theta}-1)/(1-q+qe^{i\theta})$,
where the denominator is bounded below in modulus, by
$1/3$ if $q\ge2/3$ and by $1/(3b')$ otherwise. Multiply by
the conjugate in the real-part estimate.
Taylor's formula and reality of $F'(t_*)$ now give
\[
 \left|\frac{P_m(w)}{P_m(r)}\right|
 \le C\exp\{-(1-o(1))V(1-\cos\theta)\}.
\]
Here $|1-q+qe^{i\theta}|^2=1-2q(1-q)(1-\cos\theta)$.
On the rest of the circle, apply the maximum modulus principle
to the polynomial $t^m P_m(1/t-1)$ of degree at most $m$,
divided by $t^m$ outside $|t|=b'$. This gives
$|P_m(w)|\le (b')^{-m}\exp(o(m))$, negligible after division
by $P_m(r)$ as well.

For bounded $s$ take $\theta=s/\sqrt V$. Then
\[
 \frac{P_m(r e^{i\theta})}{P_m(r)}e^{-ij\theta}
 \longrightarrow e^{-s^2/2}.
\]
Separate the amplitude $H(t)/H(t_*)$ from the exponential.
In the phase
\[
 m\log(1-q+qe^{i\theta})+F(t)-F(t_*)-ij\theta
\]
the linear term vanishes by the choice of $q$.
The second derivative from $m\log(1-q+qe^{i\theta})$
is $-V$ at zero, and its third derivative near zero is
$O(V)$. Derivatives of $t$ of orders one through three there
are $O(q(1-q))$ by the quotient formula. Thus the second
and third derivatives of $F(t)$ are $o(V)$, and the $H$
ratio tends to one. The bounds above and Gaussian integration
give the coefficient as
$P_m(r)r^{-j}(1+o(1))/\sqrt{2\pi V}>0$.
The three subsequence cases prove uniformity in the degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:near}]
If the theorem fails, take a sequence of counterexamples $H$
with $n\to\infty$ and $\eta=\norm d_\infty=o(1)$,
$d=K\one$. We can assume $d\ne0$ by
Theorem~\ref{th:module}. All norms on vertices or arcs in
this proof use counting measure. Put $K_0=(I-J)K(I-J)$,
$S_0=-K_0^2$ and $\rho=16/25$. We have
$\norm{K_0}_{\op}\le\norm K_{\op}\le\rho$.
For $|t|\le b$ with $b>1$ sufficiently close to one, scale
$J+tK$ by factors $a_i=\exp x_i$, $b_i=\exp y_i$ of
Lemma~\ref{lem:scale}. Use equal log sums. Put
\[
 q(t)=(y-x)/(2t),\qquad
 p(t)=(I-t^2 S_0)^{-1}d .
\]
The singularity at zero is removable. Uniformly on a slightly
smaller disk still of radius greater than one,
\begin{equation}\label{eq:scoreapprox}
 \norm{q(t)-p(t)}_2=O(\eta\norm d_2).
\end{equation}
Indeed the linearized equations are
\[
 x+(J+tK_0)y=-td,\qquad y+(J-tK_0)x=td
\]
up to errors of Euclidean norm at most
$C\eta(\norm x_2+\norm y_2)$. To see this use
$\norm x_\infty+\norm y_\infty=O(\eta)$,
$\norm{K-K_0}_{\op}=O(\eta)$, and the bounded operator
norm of the entrywise absolute matrix in the exponential
remainders. The uniform inverse gives
$\norm x_2+\norm y_2=O(\norm d_2)$ by absorption.
The exact linear solution is $x=-tp-t^2K_0p$ and
$y=tp-t^2K_0p$. Divide the error by $t$, using analyticity
at zero and the maximum principle. This proves
\eqref{eq:scoreapprox}. The same bound holds for the
Euclidean norm of the coordinatewise suprema of the error
on a further smaller disk, by summing the vector Taylor
coefficients there using Cauchy's bounds. In particular, with
a fixed such radius $b_1>1$, the vector
$V_i=\sup_{|t|\le b_1}|q_i(t)|$ has $\norm V_2=O(\norm d_2)$.

\smallskip\noindent
\emph{Selecting an arc on the whole interval.}
For any mean-zero vector $f$ let
$A=\sum_{i\to j}(f_j-f_i)_+^2$ and $D=n\norm f_2^2$,
so the sum for decreases is $D-A$.
The total signed change of $\phi(x)=x|x|$ along the arcs
is $-n\sum_i d_i\phi(f_i)$, of magnitude at most $\eta D$.
For $x\le y$ we have
\[
 (y-x)^2/2\le \phi(y)-\phi(x)\le(y-x)(|x|+|y|).
\]
Apply the lower bound to decreases and Cauchy--Schwarz to
increases to get $(D-A)/2\le\sqrt{2DA}+\eta D$,
so $A\ge0.09D$ for small $\eta$.

Use $f=(p(0)+p(1))/2$, which is mean zero, with
$\norm f_2\ge\norm d_2$. For edge differences
$\nabla f(i,j)=f_j-f_i$ the Euclidean norm is
$\sqrt n\norm f_2$. The following bound uses the supremum
on each edge separately:
\begin{align*}
 \left\|\sup_{0\le t\le1}
        |\nabla(p(t)-f)|\right\|_2
 &\le \tfrac12\sqrt n\sum_{r\ge1}\norm{S_0^r d}_2\\
 &\le \frac{\rho^2}{2-\rho^2}\sqrt n\,\norm f_2
 < 0.26\sqrt n\,\norm f_2 .
\end{align*}
Indeed $|t^{2r}-1/2|\le1/2$ and
$d=(I-S_0)(I-S_0/2)^{-1}f$. For $r\ge1$ the function
$x^r(1-x)/(1-x/2)$ increases on $[0,\rho^2]$, as is seen
first for $r=1$. Sum its upper bounds at $\rho^2$.
By \eqref{eq:scoreapprox} we may replace $p$ by $q$ in the
left side with an additional $o(\sqrt n\norm f_2)$.
The edge vector $V_i+V_j$ has norm $O(\sqrt n\norm f_2)$.
Since the positive part of $\nabla f$ has norm at least
$0.3\sqrt n\norm f_2$, some arc $i\to j$ satisfies
\begin{equation}\label{eq:onechoice}
 q_j(t)-q_i(t)\ge c_0(V_i+V_j)\qquad (0\le t\le1)
\end{equation}
for a fixed $c_0>0$. Otherwise the positive part would be
bounded coordinatewise by the error supremum plus
$c_0(V_i+V_j)$, a contradiction for small $c_0$.

\smallskip\noindent
\emph{Turning the choice into coefficient signs.}
Let $E$ be the single-pair direction for this arc. For any
$3\le L\le n$ form
\[
 G(t,z)=\frac1{(n/2)^n f_n}
 \sum_{|I|\ge L} t^{n-|I|}
 \cyc\big((\tfrac n2(J+tK+ztE))[I]\big),
\]
where the principal submatrix is taken before the cyclic sum.
Write $G_1(t)=\partial_z G(t,0)$ and $s(t)=\sum_i(x_i+y_i)$.
Set
\[
 D_* = n^{-2}+(V_i+V_j)/n,\qquad
 H_*(t)=\frac{e^{s(t)}G_1(t)}{t^2 D_*}.
\]
This has a removable singularity at zero by transposition.
We show that $H_*$ is bounded on a fixed disk larger than the
unit disk and uniformly positive on $[0,1]$.

Scale also at small $z$ with log sum $s(t,z)$, and write
$N(t,z)=e^{s(t,z)}G(t,z)$. By differentiating the full line
sums as in \eqref{eq:log},
\begin{equation}\label{eq:near-split}
 e^{s(t)}G_1(t)=
 \frac t n(a_i b_j-a_j b_i)N(t,0)+\partial_z N(t,0).
\end{equation}
The first term is $O(|t|^2(V_i+V_j)/n)$ and on $[0,1]$
is at least a fixed positive constant times
$t^2(V_i+V_j)/n$. Indeed
$\log(a_i b_j/(a_j b_i))=2t(q_j-q_i)$,
and \eqref{eq:uniform} gives $N(t,0)$ bounded on the
disk and bounded below on the real interval.

For specificity the estimates from Section~\ref{sec:single}
for the second term give, uniformly on a slightly smaller disk,
\begin{align*}
 N(t,0)&=Z(tK)p_{\le n-L}(2t)+o(1),\\
 \partial_z N(t,0)&= Z(tK)p_{\le n-L}(2t)\,
     \frac{t^2}{n}\big(4A_{ij}+2(\xi_i-\xi_j)\big)
                 +o(n^{-2}),\\
 A&=K(I-t^4K^4)^{-1},\\
 \xi&=K(I+t^2K^2)^{-1}\diag_{\rm vec}
                   (-2t^2K^2(I-t^4K^4)^{-1}).
\end{align*}
Here the coefficient multiplying a singleton omission is
$2t a_i b_i/n$ in place of $2a_i b_i/n$.
To verify the uniformity, the centered scaled matrix differs
from $tK$ entrywise by $o(1/n)$, has a uniform gap, and
its trace differs by $o(1)$. The log derivatives in $z$
have total absolute sum $O(1/n)$ as in
\eqref{eq:linearsystem} and common coordinate sum $o(1/n)$
since the factors are $1+o(1)$. Thus the omission parameter
has derivative $o(n^{-2})$. Proposition~\ref{prop:sparse}
applies to the same sums with the geometric constants enlarged
by the disk radius for each omission. Use the product rule
before division by the normalized value, so no zero-free
assumption on the truncated exponential is needed. Finally
\eqref{eq:approx}--\eqref{eq:point} apply with $K,E$
replaced by $tK,tE$, since $tK\one=o_\infty(1)$ and
$|t|\rho<1$. The inverse series and bilinear identities there
hold for complex $t$ by the same bounds, using transpose.
The leading expression is $O(n^{-2})$ on the disk.
On $[0,1]$ the estimate with constant $244/325$ in
Section~\ref{sec:single} applies to the bracket after
multiplication by $1/n$, up to $o(n^{-2})$, because the
remaining powers of $t$ have modulus at most one.
Both terms in \eqref{eq:near-split} vanish to order two at
zero, the second by subtracting the first from the left.
The uniform error can therefore be divided by $t^2$ by the
maximum modulus principle. This proves the claimed bounds
on $H_*$.

The marking argument of Section~\ref{sec:modules} gives the
sign of $-\sum_{\ell\ge L}\Delta h_{j,\ell}$, for
$1\le j\le n-2$, as the sign of the coefficient of $w^j$ in
\[
 (1+w)^{n-2}\exp\{-s((1+w)^{-1})\}\,
                  H_*((1+w)^{-1}).
\]
Indeed take $w=2u$ there and use the factor $t^{n-|I|}$
to bring every term to the same exponent. This is a polynomial
because $G_1(t)$ has degree at most $n$ and a double zero.
Since $s(t)=o(n)$ on the disk, Lemma~\ref{lem:saddle}
gives all these strict signs uniformly. The constant coefficient
also has positive sign, giving strict internal upper-tail
descent at $t=1$. Lower cutoffs below three only add
orientation-independent terms to the path counts. The same
exterior decomposition as in Theorem~\ref{th:module} now
proves the result for this one arc, independently of the exterior.
\end{proof}

\section{A large part between two sparse cuts}\label{sec:shore}

The excursion hypothesis in Theorem~\ref{th:main} concerns what
is possible on one cycle. We now allow a linear number of excursions.
Instead we compare the numbers of cycles with different numbers of
visits to $H$.

\begin{theorem}\label{th:shore}
For all fixed $\alpha,\delta>0$ there are $\epsilon>0$ and $n_0$
with the following property. Let $T$ have order $n\ge n_0$, and
suppose $H$ has order $h\ge\alpha n$, satisfies \eqref{eq:cut},
and its exterior admits a partition $E,Y$ with
\[
 e(H,E)+e(Y,H)+e(Y,E)\le\epsilon h^2 .
\]
Then $T$ has a decreasing reversal. Either exterior part can
be empty.
\end{theorem}

\begin{corollary}\label{cor:quarter}
There is an absolute $\eta>0$ such that every sufficiently large
tournament with all indegrees and outdegrees at least
$(1/4-\eta)n$ has a decreasing reversal.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:quarter}]
Otherwise take a sequence of counterexamples of increasing order
with minimum semidegree at least $n/4-o(n)$. By
Corollary~\ref{cor:prime} some cut $A,B$ has
$e(B,A)=o(|A||B|)$. Summing indegrees on $A$ and outdegrees on
$B$ gives $|A|,|B|=n/2+o(n)$. On $A$ the sum of the negative
parts of the deviations of internal indegrees from their mean
is $o(n^2)$, by the semidegree bound and $e(B,A)=o(n^2)$.
The positive parts have the same sum. Thus, discarding $o(n)$
vertices, we obtain $H\subseteq A$ with all internal degrees
$h/2+o(h)$ uniformly. For instance if $s$ is the sum of the absolute deviations,
discard those exceeding $\sqrt s$. On the smaller
shore of a cut of $H$ sum the appropriate degrees and subtract the
internal arcs. This gives density $1/2+o(1)$ uniformly. Only $o(h^2)$
arcs enter $H$ from outside, contradicting Theorem~\ref{th:shore}.
\end{proof}

We prove the theorem by excluding a sequence with $h\to\infty$,
$n=O(h)$ and $e(H,E)+e(Y,H)+e(Y,E)=o(h^2)$. We may assume $T$ is strong
by restricting to the strong component containing $H$. The set $H$
is strong by \eqref{eq:cut}, and all comparisons inside its component
remain the same in the ambient tournament.

\subsection{Counting completions}
Put $X=T\sm H$. Call a maximal nonempty consecutive segment of
a mixed cycle in $X$ a run. For a cycle wholly in $X$ set $q=0$.
For a cycle with $q$ runs record their
directed words, and for each word its predecessor and successor in
$H$. Thus we prescribe $q$ links as in Section~\ref{sec:prescribe}.
Do not prescribe the cyclic order of the runs. We will also count
such records with one specified step at or inside a run formally
allowed in the wrong direction. This is the step of a gained cycle.
All other steps must be present. For a record with distinct
predecessors and distinct successors the links either form paths,
or include a closed component. In the latter case they give at most
one cycle. We allow a link from a vertex to itself in this convention.
Whenever a wrong step would require the use of the opposite step on
the same cycle of length at least three, that cycle is impossible
by simplicity.

\begin{lemma}\label{lem:comparison}
For $q\le c_0 h$ with $c_0>0$ sufficiently small, a record whose
links form paths has at least $h^{h-q}\exp(-Ch)$ completions.
The following comparisons hold with constants independent of $q$.
Changing one end label in $H$ changes the count by at most a
constant factor if both records have path links. Splitting a run
at an internal step, inserting a new successor and a new predecessor
in $H$ at the break, gives a count at least $1/(Ch)$ times the old
count when the new links form paths and $q+1\le c_0 h$.
Both lower comparisons still hold if the old record has at most
one completion.
\end{lemma}

\begin{proof}
In the proof of Lemma~\ref{lem:patterns} at zero, the line sum
errors are $O(q/h)$ and the gap is uniform after scaling for
$q\le c_0 h$. With $m=h-q$ and $s$ the sum of all logarithmic
scaling factors, the number of completions lies between constant
positive multiples of
\begin{equation}\label{eq:countfactor}
 (h/2)^m f_m e^{-s}.
\end{equation}
For the lower bound keep the full cyclic permutation term, and for
the upper bound sum the minor bounds in Proposition~\ref{prop:complex}.
All factors and reciprocals are bounded, giving the first assertion.

For clarity we compare the scaling sums. For $Q$ with balanced
scaling $e^x,e^y$, the minimum of
\[
 \sum_{ij}Q_{ij}e^{u_i+v_j}-\sum_i u_i-\sum_j v_j
\]
is $m-s$, by convexity and the line sums at $(x,y)$. Order the rows
and columns independently. Changing a link end replaces at most
one row or one column of the original submatrix of $M$.
Splitting a run removes one row and one column.
Thus these minima differ by $O(1)$, by transferring a minimizer
in each direction, omitting a coordinate or filling a missing
one with zero. The affected lines have bounded sums and all log
factors are bounded. Since $f_m/f_{m-1}$ is bounded above and
below, \eqref{eq:countfactor} gives the comparisons.
\end{proof}

\subsection{Combining exterior words}\label{sec:insert}

We use the following counting lemma twice. It permits the exterior
to lie on \emph{both} sides of $H$ in an approximate ordering.
Write $X=E\cup Y$ as a disjoint union, either part possibly
empty, with the intended order $E,H,Y$. Suppose
\begin{equation}\label{eq:ordered}
 |T|=O(h),\qquad
 e(H,E)+e(Y,H)+e(Y,E)=o(h^2).
\end{equation}
Fix $\lambda_h\to0$ sufficiently slowly, with $\lambda_h h\ge1$,
that all but $o(h)$ exterior vertices are incident with at most
$\lambda_h h$ of these backward arcs. Call those with more
incidences exceptional.

A position consists of a predecessor in $H$ and a successor in
$H$. The predecessors must be distinct and the successors must
be distinct. Some positions carry nonempty, pairwise disjoint
directed words in $X$ between the two labels. At these positions
both boundary steps must be legal. Other positions can be bare.
The positions are partitioned into groups of size at most $B$,
a fixed constant. The partition can depend on the whole input.

\begin{lemma}\label{lem:insert}
Given any fixed $\epsilon>0$ one can retain at most $\epsilon h$
positions, in whole groups, so that the following conclusions
hold. They continue to hold if further positions are retained.
Let $s$ be the number of words at nonretained positions.
Split some $t$ of these $s$ words into two nonempty pieces each,
leaving the rest intact. There are at least
\[
 \exp(-O(h))h^{s+t}
\]
ways to assign the pieces to retained words, a bounded number
per word, and incorporate them as subsequences to form legal
directed words between the \emph{same} two labels as before.
All letters are used exactly once.
For prescribed resulting words with their two labels, the number
of ways to recover the original retained words, the unordered
collection of the $s$ other words with both of their labels,
and the assignment of pieces is at most
\begin{equation}\label{eq:slotcost}
 \exp(O(h))h^{2s+t}\lambda_h^s .
\end{equation}
This recovery does not ask for the partition into groups or
the bare positions.
\end{lemma}

\begin{proof}
Classify a word by the parts of its first and last letters.
The four rules below send each piece to a word of its own
original type. A gap with specified ends may already contain
a word, possibly empty. To insert pieces there, it suffices
that the left end beats each first letter and each last
letter beats the right end. Indeed merge the old interior
and the assigned pieces, keeping the order of each. Two
directed paths can be merged by taking the first letter
which beats the other first letter, then repeating, appending
the remainder when one runs out. The first and last letters
of a merge are first and last letters of constituents. Fix
a deterministic order and rule for all merges.

Write a receiving position as $a,w,b$, $a,b\in H$. Use
$x,y$ for the first and last letters of $w$. For a word
to be placed use subscript $i$.
\begin{itemize}
\item Type $EE$. Place the whole word between $x$ and $b$.
We need $x\to x_i$ and $y_i\to b$.
\item Type $YY$. Place the whole word between $a$ and $y$.
We need $a\to x_i$ and $y_i\to y$.
\item Type $EY$. Split at the first step $u_i\to v_i$
from $E$ to $Y$. Place the prefix and suffix independently
between $x$ and $y$ of receiving words. For the prefix we need
$x\to x_i$ and $u_i\to y$. For the suffix we need
$x\to v_i$ and $y_i\to y$.
\item Type $YE$. Mark the first step $z\to w'$ from $Y$ to $E$
in each such word. Split the word to be placed at its marked
step $z_i\to w'_i$. Insert its prefix between $a$ and $z$
of a receiving word, using $a\to x_i$ and $z_i\to z$.
Independently insert the suffix between $w'$ and $b$ of a
receiving word, using $w'\to w'_i$ and $y_i\to b$.
The marked step of each receiving word is kept.
\end{itemize}
These rules include singleton words of the first two types,
and adjacent gap ends in the last two types.

For each piece one condition is within a single part, against
a list of distinct designated letters, and the other is
forward across the parts of \eqref{eq:ordered}. Retain the
groups of all words containing exceptional vertices. For a
small fixed $\gamma>0$, retain also the groups of every word
having fewer than $\gamma h$ candidate receivers for either
required within-part condition. For each list there are at
most $2\gamma h+1$ exceptions by the tournament degree sum
on that list. There are six lists. The other condition
excludes at most $\lambda_h h$ candidates for each remaining
piece by distinctness of the relevant letters or labels.
Thus every remaining piece has at least $\gamma h/2$ eligible
receivers for large $h$.

Take $\gamma$ sufficiently small for $\epsilon,B$.
Retain, in addition, whole groups independently with a small
fixed probability less than $\epsilon/4$. There is a choice
within the size budget leaving every remaining piece at least
$c h$ retained eligible receivers for a fixed $c>0$.
Indeed the bounded independent summands have exponentially
small lower tails at half the mean by Hoeffding's inequality,
and the same concentration holds for the total size.
One may exclude a specified singleton group carrying no word
throughout. The receiver guarantee persists after additional
retentions since all originally retained receivers remain.
Assign pieces successively, forbidding a receiver after
$\lceil 6/c\rceil$ pieces. At least $ch/2$ choices remain
at each step because there are at most $2h$ pieces.
This proves the lower bound.

For the inverse count, color the letters at each output
position according to their boundedly many constituent pieces
and the original retained word. Include type, prefix and
suffix flags. The cost is $\exp(O(h))$ as $|T|=O(h)$.
Reading colors recovers all pieces, with their assigned
positions. For type $EE$ the forgotten predecessor in $H$
has at most $\lambda_h h$ choices, and the successor at
most $h$. For $YY$ these bounds are interchanged.
For $EY$ each prefix can be paired with a suffix in at
most $h$ ways, and both forgotten boundary labels have
at most $\lambda_h h$ choices each. For $YE$ the lost
step $z_i\to w'_i$ gives at most $\lambda_h h$ choices
of suffix per prefix since the first suffix letters are
distinct. Both boundary labels have at most $h$ choices.
These are upper bounds even without consistency restrictions,
and give \eqref{eq:slotcost}.
\end{proof}

\subsection{Cycles with many runs}

For a set of arcs $F$, write $L(F)$ and $G(F)$ for the numbers
of lost and gained cycles summed over separate reversals in $F$.
Thus $L(F)$ marks one occurrence of an arc in $F$ in an old cycle,
and $G(F)$ marks the wrong step in a new cycle. Use $G_{\ge\theta h}$
to restrict to cycles with at least $\theta h$ runs. Write $U\to V$
in the argument of $L$ or $G$ for the set of all actual arcs of
that direction. Put $d_b=e(\{b\},H)$ for $b\in X$.

\begin{lemma}\label{lem:many}
Suppose \eqref{eq:ordered} holds and $H$ has the bounded scaling
and gap used in Lemma~\ref{lem:comparison}. Fix $\theta,\gamma>0$.
Assume $d_z\ge\gamma h$ on $E$ and $h-d_b\ge\gamma h$ on $Y$.
Then
\begin{align*}
 G_{\ge\theta h}(H\to E)+G_{\ge\theta h}(Y\to E)
   &\le o(1)L(E\to H),\\
 G_{\ge\theta h}(Y\to H)&\le o(1)L(X\to H).
\end{align*}
The inequalities include the case of zero counts on the right.
\end{lemma}

\begin{proof}
In a marked gain with $q\ge\theta h$ runs keep the word at the
wrong step apart. Apply Lemma~\ref{lem:insert} to the other
words with singleton groups and $\epsilon$ sufficiently small
for $\theta,\gamma,c_0$. We may take $s\ge\theta h/2$.
The retained positions with their enlarged words keep their
two labels. Repair the word kept apart as follows, avoiding
all previously used labels of $H$ in these retained positions
and the ends of the word being repaired.
\begin{itemize}
\item For a wrong $z\to a$ with $z\in E$, $a\in H$, replace
$a$ by a fresh legal successor of $z$.
\item For a wrong $z\to b$ with $z\in E$, $b\in Y$, split there.
Choose a fresh legal successor in $H$ of $z$ and a different
fresh legal predecessor in $H$ of $b$.
\item For a wrong $a\to b$ with $a\in H$, $b\in Y$, replace
$a$ by a fresh legal predecessor of $b$.
\end{itemize}
The degree conditions allow all choices. The unchanged links
are a proper subset of links of a cycle and the new ends are
fresh, so the resulting $p=q-s$ or $p=q-s+1$ links form paths.
They have at least $\exp(-O(h))h^{h-p}$ completions by
Lemma~\ref{lem:comparison}. Mark the return from $z$ in the
first two cases, and any return in the third.

Here and below we count the assignment of pieces as part of
the construction even when different assignments give the same
output. An output determines its exterior words with the two
adjacent labels. The repair positions, erased labels and other
flags have at most $\exp(O(h))$ choices, including the choice
of the two words to concatenate in the split case.
Use \eqref{eq:slotcost} for the remaining inverse data.
Given all $q$ original words with their two labels, completing
the input costs at most $h^{h-q}$ choices: record the next
visited $H$-label at every other row of $H$, using a fixed
point for an unused vertex. At given $q,s,t,p$ the ratio of
inputs to eligible marked outputs is therefore bounded by
\[
 \exp(O(h))\,
 \frac{h^{2s+t}\lambda_h^s h^{h-q}}{h^{s+t}h^{h-p}}
 \le \exp(O(h))\lambda_h^s.
\]
Polynomial factors have been absorbed. Summing the bound proves
the lemma.
\end{proof}

\subsection{Cycles with few runs}

Choose a small fixed $\gamma>0$ and now set
$E=\{z\in X:d_z>(1-\gamma)h\}$, $Y=X\sm E$.
This changes the original parts by $o(h)$ vertices, since
\eqref{eq:ordered} holds for them. Thus it still holds, and
the two degree hypotheses hold for the new parts.
By Lemma~\ref{lem:many}, the high-run bounds hold also for a
sequence $\theta=\theta_h\to0$ chosen sufficiently slowly, by
diagonalization over fixed thresholds $1/j$. Thus we may use
$q=o(h)$ uniformly in the remaining comparisons. Suppose first
that $E$ is nonempty.

For a gain at $H\to E$ the wrong step is $z\to a$, $z\in E$.
Keep the full record of the runs and their adjacent labels, but
replace $a$ by any legal fresh successor. There are at least
$(1-\gamma)h-2q$ choices. A closed component of links cannot
remain, since the modified link has a fresh head and any old
closed component would have used every link. Each resulting record
is marked at the new step from $z$, and can come from at most
$\gamma h$ old choices of $a$. By Lemma~\ref{lem:comparison},
\[
 G_{<\theta h}(H\to E)\le C\gamma L(E\to H)
\]
with $C$ independent of sufficiently small $\gamma,\theta$.

For a gain at $Y\to E$, split the run at the wrong $z\to b$.
Choose a fresh successor of $z$ in $H$ and a distinct fresh
predecessor of $b$ in $H$. There are at least $c_\gamma h^2$
choices if $\theta$ is sufficiently small. The new links form
paths, and each new record marked at $z\to H$ determines the old
one upon choosing which of at most $q+1$ runs followed the break.
If the entire gained cycle was in $X$, break it at $z\to b$,
obtaining one word from $b$ through to $z$ with the same choices
of fresh labels. This case has one input per broken word. Hence
Lemma~\ref{lem:comparison} gives
\[
 G_{<\theta h}(Y\to E)\le C_\gamma(\theta+1/h)L(E\to H).
\]
The comparison counts completions, so the new cyclic order need
not preserve the old order of the runs.

Choose $\gamma$ sufficiently small that the two coefficients
sum to less than $1/2$ for large $h$.
Adding Lemma~\ref{lem:many} gives total gains strictly less than
$L(E\to H)$, positive by strong connectivity. Every cycle enters
$E$ as often as it leaves, so $L(H\to E)+L(Y\to E)\ge L(E\to H)$.
Some incoming arc of $E$ therefore gives descent.

It remains to consider $E=\varnothing$. Now $e(X,H)=o(h^2)$
by \eqref{eq:ordered}. Fix a small constant
$\kappa>0$. Enlarge $H$ by the set $S$ of exterior vertices with
$d_b\ge\kappa h$. This adds $o(h)$ vertices, each with at least
$\min(\kappa,\gamma)h$ neighbors in each direction in the old $H$.
We justify the uniformity needed when $\kappa$ is small.
In the matrix of the enlarged tournament keep the original factors
on $H$, absorbing the change of normalization. Choose the row
factor of each new vertex to make its sum over the old columns one,
and the column factor analogously. These factors and reciprocals
are bounded for fixed $\kappa,\gamma$. The line errors are $o(1)$
and the centered matrix still has a uniform gap, since the added
lines have combined Frobenius norm $o(1)$ and the old uniform
matrix changes by $o(1)$ in that norm after padding.
Lemma~\ref{lem:scale} now gives balanced factors on the enlarged
set. In particular their bounds on the old labels can be chosen
independently of $\kappa$. When applying the high-run bound to this enlargement choose
a new $\theta_h\to0$ sufficiently slowly for fixed $\kappa$.

For $q=o(h)$ the comparison constant for exchanging two \emph{old}
labels can be chosen independently of $\kappa$. Indeed the scaling
factors at old labels are uniformly bounded above and below,
as the corrections in Lemma~\ref{lem:patterns} tend to one.
In the variational argument transfer the log factor of the replaced
old line to the other old line. In the affected line sums the
$o(h)$ new entries contribute $o(1)$ for fixed $\kappa$.
In \eqref{eq:uniform} the centered matrix differs in Frobenius norm
by $o(1)$ from the original centered matrix on the old labels after
padding, as in \eqref{eq:close}. The trace difference is $o(1)$
as well, since only $o(h)$ lines are relabelled and all old scaling
corrections tend uniformly to one. The optional sum likewise differs
from the original full sum by $o(1)$. Thus the bounds on the factor
multiplying \eqref{eq:countfactor} may also be taken independently
of $\kappa$ for large enough $h$.

Rename the enlarged set $H$ and its complement $X$, using the new
$h$. If $X$ is empty, \eqref{eq:cut} holds with a possibly smaller
fixed parameter. Indeed the old cuts remain dense when both old
shores have linear size, and the uniform semidegree bound handles
smaller shores. Apply Theorem~\ref{th:main}. Otherwise take all
arcs $X\to H$. Each gain has a wrong step $a\to b$ from $H$
to $X$. Replace the predecessor $a$ of its run by any legal
fresh old label. There are at least $h/2$ choices for small
$\kappa,\theta$. Mark that step in the old tournament. As before,
a specified marked output record permits at most $\kappa h$ old
choices and $o(h)$ newly added choices for the input label.
Using the two comparison bounds, we get
\[
 G_{<\theta h}(X\to H)\le (C\kappa+o(1))L(H\to X),
\]
where $C$ is independent of $\kappa$. Lemma~\ref{lem:many} applies
to the enlarged set since only $o(h^2)$ arcs enter it, the proof
uses only the scaling and gap for completions, and every remaining
$b$ loses to at least $h/2$ members of $H$.
As $L(H\to X)=L(X\to H)>0$, taking $\kappa$ sufficiently small
gives descent. This completes the proof of Theorem~\ref{th:shore}.

\section{Distance from transitivity}\label{sec:oneside}

Write $b(T)$ for the fewest backward arcs in a linear ordering
of the vertices. This is the minimum number of arcs that must
be reversed to make $T$ transitive.

\begin{theorem}\label{th:oneside}
For every fixed $a>0$, every sufficiently large tournament
of order $n$ with $b(T)\ge a n^2$ has an arc whose reversal
strictly decreases $C(T)$.
\end{theorem}

In particular, on \emph{every} sequence of counterexamples of
increasing order, both the minimum indegree and the minimum
outdegree must be $o(n)$. Indeed if the minimum indegree is
at least $cn$ for a fixed $c>0$, every first $\lfloor cn\rfloor$
vertices receive at least $(c^2/2-o(1))n^2$ arcs from the
remaining vertices. Use the reverse ordering in the converse
tournament for the other assertion. Also every such sequence
of counterexamples has $o(n^3)$ directed triangles, since
each triangle uses a backward arc.

The issue is that a large part cut off by few backward arcs
may itself have vertices with very small internal degrees.
A direct application of Lemma~\ref{lem:dense} would then have
no uniform bounds. We use two ways to choose a smaller matrix.
For upper bounds on exceptional events we may see an entire
cycle before choosing rows and columns. For the signed comparison
this would bias the count. We instead reveal selected steps
one at a time. Each such step is frozen, so that all completions
of the remaining paths are still available.

\subsection{Two rectangle conditions}

For a zero-one matrix $P$ of order $m$, let $e_P(U,V)$ be the number
of ones in its rectangle with row set $U$ and column set $V$.
The row and column labels need not agree. We say that $P$ satisfies
the rectangle bound with parameter $b>0$ if
\begin{equation}\label{eq:rb}
 e_P(U,V)\ge b|U||V| \qquad (|U|+|V|=m).
\end{equation}
For a sequence with $m\to\infty$ the weaker condition used below is
that, for every fixed $u>0$, some $\nu=\nu(u)>0$ gives
\begin{equation}\label{eq:macro}
 e_P(U,V)\ge \nu m^2\qquad
 (|U|,|V|\ge um,\quad |U|+|V|\ge(1-\nu)m)
\end{equation}
for all sufficiently large $m$. It suffices to check
\eqref{eq:macro} when $|U|+|V|=m$, with possibly different
constants, by adding or deleting rows or columns and using threshold
$u/2$. The rectangle bound implies \eqref{eq:macro} and minimum
line sums at least $b(m-1)$. Conversely these last two properties
imply \eqref{eq:rb} with a possibly smaller fixed parameter, by
subtracting the omitted entries from each line of a sufficiently
small side. In particular, deleting up to a sufficiently small
fixed proportion of the rows and the same number of columns in
\eqref{eq:rb} preserves a uniform rectangle bound. Adding one row
and column also preserves it if their sums are at least a fixed
multiple of $m$. These assertions follow by using the line sums on
sides of size at most $bm/4$ and the rectangle estimate on the rest.

Here are two consequences of the earlier proofs. If $m$ is a
positive fraction of $h$ and \eqref{eq:rb} holds, then $2P/h$ has
a balanced scaling with uniformly bounded factors and reciprocals,
and a uniform spectral gap as in Lemma~\ref{lem:dense}. Indeed each
nonempty proper row set has more neighbors than its size by
\eqref{eq:rb}. Hall's theorem after fixing any one allowed pair
then supplies a permutation through that pair. The entropy proof,
the ordered-factor argument and the gap proof of
Lemma~\ref{lem:dense} now apply verbatim with the line sums and
\eqref{eq:macro}. Thus, for any pairing of rows with columns into
nodes, the number of cyclic permutations on all $m$ nodes using
only allowed steps is at least
\begin{equation}\label{eq:macro-lower}
 h^m\exp(-C h).
\end{equation}
Indeed apply Proposition~\ref{prop:complex} to the balanced
matrix and remove the factors. For $Q(z)=2P/h+zE$, with
$|E_{ij}|\le 1/h$, the same cyclic count with step weights
$(h/2)Q(z)$ has logarithmic derivative at zero
\begin{equation}\label{eq:macro-slope}
 \sum_{i,j} a_i E_{ij} b_j+O(1),
\end{equation}
where $a,b$ are the scaling factors of $2P/h$. This is
\eqref{eq:log} with every node mandatory. Its proof here uses
only the scaling lemma and the uniform complex estimate.

\subsection{Extracting rows and their assigned columns}

We first give the less restrictive of the two selection arguments.
It is important that the permutation in this lemma need not respect
the matrix.

\begin{lemma}\label{lem:extract}
Let zero-one matrices $P$ of orders $h\to\infty$ satisfy
\eqref{eq:macro}. For every sufficiently small fixed $\epsilon>0$
there is $b>0$ such that for all sufficiently large $h$ and
every bijection $f$ from rows to columns, one can select a row
set $J$ of size at least $(1-\epsilon)h$ with the following
properties. There are partitions of $J$ and $f(J)$ into row
and column blocks $R_i,C_i$ with $|R_i|=|C_i|\ge b h$,
such that each $P[R_i,C_i]$ satisfies \eqref{eq:rb} with
parameter $b$. One block, indexed by zero, has size at least
$(1-\epsilon)h$. Every selected row or column of original line
sum at least $\epsilon h$ belongs to this block on its own side.
\end{lemma}

\begin{proof}
Suppose otherwise, taking a sequence on which the best parameter
tends to zero. Regard $P_{i,f(j)}$ as the adjacency matrix of a
digraph on the rows, ignoring its loops. All estimates in
\eqref{eq:macro} are preserved, with relaxed constants.

\smallskip\noindent
\emph{The reduced digraph.}
Choose $0<\alpha<\epsilon/100$ and a small
$\mu>0$ for \eqref{eq:macro} at threshold $\alpha/2$, with
$\mu<\alpha/10$. Choose $0<\beta<\mu/20$. Apply the degree form
of the directed regularity lemma \cite[Lemma 6.1]{KO}. Use density threshold
$d>0$ sufficiently small in terms of the constants just chosen,
regularity parameter $\rho>0$ sufficiently small in terms of $d$
and those constants, and a sufficiently large lower bound on the
number of clusters. We have $k$ equal clusters of size $l$,
at most $\rho h$ exceptional vertices, and a subdigraph losing
at most $(d+\rho)h$ incoming and outgoing arcs per vertex.
It has no intracluster arcs, and its nonempty ordered cluster
pairs are $\rho$-regular of density at least $d$. In such a
pair the density changes by at most $\rho$ on any two subsets
of relative sizes at least $\rho$. We use these subdigraph pairs
throughout the proof. The number $k$ is bounded independently of
$h$. Pass to a subsequence with $k$ and the reduced digraph $D$
of nonempty pairs fixed.

The reduced digraph $D$ has no empty rectangle with sides at
least $\alpha k$ and sum at least $(1-\mu/2)k$, by lifting its
two sets to the original clusters and using \eqref{eq:macro};
the vertices outside the clusters and the edge losses fit within
the stated slack. The same argument at threshold $\beta/2$,
choosing $d,\rho$ small also for that threshold, excludes a
one-way cut with both sides of size at least $\beta k$.
Ordering the strong components, all but at most $2\beta k$
clusters therefore lie in one strong component $D_0$. Indeed
consider the first prefix reaching size $\beta k$.

Write $r=|D_0|$ and $a=\lceil\alpha k\rceil$. In $D_0$ every
set $I$ with $a\le |I|\le r-a$ has more than $|I|$ out-neighbors
in total, by the empty-rectangle assertion. Consider the support of
$D_0$ as a bipartite graph with separate row and column
copies. It has no isolated vertices by strong connectivity.
No union of its components has between $a$ and $r-a$ row
clusters, since applying strict expansion to both this row
set and its complement would give more than $r$ columns.
Consequently some component has more than $r-a$ row clusters:
take a first union reaching $a$, using $r>3a$.
It also has more than $r-a$ column clusters, by expansion.
Call it component zero. For every row cluster outside it in
$D_0$, a vertex has original outdegree at most
$(a/k+2\beta+d+2\rho)h+1$, by the exceptional set, omitted
clusters, subdigraph degree losses and removal of loops.
This is below $\epsilon h$. The same holds for indegrees
on the column side outside component zero.

\smallskip\noindent
\emph{A circulation on clusters.}
There is a permutation on these $r$ labels using arcs of $D_0$
and at most $3a$ artificial loops. To see this, assign cost zero
to arcs and one to loops, and minimize the cost over allowed
permutations. There are integer potentials $p_i,q_j$ with
$p_i-q_j\le c_{ij}$ on allowed pairs and equality on the optimal
permutation $\pi$. Indeed put an edge from row $s$ to row $i$
of length $c_{i,\pi(s)}-c_{s,\pi(s)}$ whenever the first cost
is defined. There is no negative cycle by optimality. Take for
$p_i$ the shortest distances from a new source joined to every
row at zero cost, and $q_{\pi(s)}=p_s-c_{s,\pi(s)}$.
For $I_t=\{i:p_i\ge t\}$, $\{j:q_j\ge t\}$ contains both
$N^+(I_t)$ and $I_{t+1}$, using the same labels on the two sides.
The cost is the sum over integer $t$ of the differences of the
two level-set sizes, with only finitely many nonzero terms.
When $a\le |I_t|\le r-a$ the difference is nonpositive.
For $|I_t|<a$ it is at most $|I_t|-|I_{t+1}|$, totaling at
most $a$. For $|I_t|>r-a$ the same telescoping bound gives at
most $a$ until the last such $t$, where $|N^+(I_t)|\ge r-a$
gives at most $a$ more. This proves the claim.

Delete the artificial loops. The remaining cycles yield a
circulation of mass at least $r-3a$ with line sums at most one.
Mix it with a small positive proportion of a circulation positive
on every arc, obtained by summing directed cycles through the
arcs of the strong digraph and scaling down. Write $w_{ij}$ for
the result, and $s_i=\sum_j w_{ij}=\sum_j w_{ji}$. Thus
$0<s_i\le1$ and we can ensure $\sum_i s_i\ge r-4a$.
Take rational weights, with common denominator $M$.
All these numbers are fixed along the subsequence.

\smallskip\noindent
\emph{Selecting vertices.}
For each pair $ij$ of $D_0$, fewer than $\rho l$ vertices in
cluster $i$ have outdegree to cluster $j$ below $dl/2$.
In each cluster $i$ discard the vertices where the sum of
$w_{ij}$ over these bad pairs exceeds $\sqrt\rho\,s_i$, and
do the same on the incoming side. This discards at most
$2\sqrt\rho\,l$ vertices per cluster. From the rest take a
uniform subset of size $s_i M\lfloor(1-3\sqrt\rho)l/M\rfloor$,
independently in each cluster, using the same selected positions
for rows and their paired columns. Their union is $J$.
Take as blocks the bipartite components, with their respective
sampled row and column labels. The two totals in each block
are equal by the circulation sums and the common multiplier
of $s_i$. Every block has size linear in $h$. Even block zero
has size at least
$(1-3\sqrt\rho)(1-\rho)(1-2\beta-5a/k)h-O(kM)$,
as the other components have fewer than $a$ row clusters.
This is at least $(1-\epsilon)h$ for large $h$.

We may ensure two properties of these samples. Every good
individual degree just considered is at least $d/4$ times the
new size of its opposite cluster, by hypergeometric concentration
and a union bound. Moreover in each reduced pair any two subsets
of the samples each having relative size at least $\xi=d/100$
have density at least $d/2$. We include details since the
fractions $s_i$ can be much smaller than $\rho$.
Subtract the original pair density from its zero-one matrix to get
$W$. Every rectangular sum divided by $l^2$ has modulus at most
$\rho$. For independent uniform indices, the quantity
\[
 \mathbb E_{x,x',y,y'} W_{xy}W_{x'y}W_{xy'}W_{x'y'}
\]
is at most $4\rho$, by fixing $x',y'$ and integrating signed
weights in $[-1,1]$ as differences of indicators. Trimming changes
this average by $O(\sqrt\rho)$. The average in the random samples
differs from the trimmed average by $o(1)$ with probability tending
to one. Indeed for the first and second moments, the finitely
many sampled positions in each cluster are distinct with probability
$1-o(1)$, and conditional on distinctness are uniform without
replacement in the trimmed cluster. This gives variance $o(1)$.
By two applications of Cauchy--Schwarz the fourth root bounds
every rectangular sum normalized by the product of sample sizes.
Taking $\rho$ sufficiently small for $d$ proves the assertion.

Within one block each row and column now has at least a fixed
positive fraction of $|J|$ neighbors by the first property and
$\min s_i>0$. If \eqref{eq:rb} fails in some fixed block with
parameter tending to zero, both sides of a witnessing rectangle
have linear size. Pass to limits $u_i,v_j$ of their fractions
within the sampled clusters of this block. Restrict all the
following sums and pairs to this bipartite component alone.
The size condition gives
\begin{equation}\label{eq:reduced}
 \sum_{ij}w_{ij}(u_i+v_j-1)=0.
\end{equation}
Along any reduced pair at least one fraction is at most $\xi$.
If $0<u_i\le\xi$, the total weight of pairs $ij$ with
$v_j>1-d/8$ is at most $\sqrt\rho\,s_i$. Otherwise every
selected row in the rectangle at $i$ would have good degree to
at least one such $j$, giving a positive limiting density.
The analogous statement holds for a small positive $v_j$.

For clarity, assign every positive term of \eqref{eq:reduced}
to its small positive endpoint. Assign half of each negative
term to each endpoint. Any small positive endpoint on the row
side receives at most
\[
 s_i\{\xi-\tfrac12(1-\sqrt\rho)(d/8-\xi)\}<0,
\]
and similarly on the column side. All other endpoints receive
nonpositive sums. Thus there are no small positive endpoints
and $u_i+v_j=1$ on every reduced pair. The fractions are zero
or one, and bipartite connectivity forces one whole side of the
rectangle to be empty in the limit. This contradiction proves
the lemma.
\end{proof}

\subsection{Keeping a single cyclic order}\label{sec:block}

To use the extracted matrices we give a completion argument.
Use the distinguished block zero of Lemma~\ref{lem:extract}.
Suppose each selected row has an assigned column, and the selected
assignments consist of a cyclic list of visited positions, together
with individual unused positions. In the list the column of one
position and the row of the next are the two ends of a node,
possibly a path already fixed. Each unused position pairs its own
column and row into one node. Assume:
\begin{itemize}
\item a specified position of the list has both labels in block
zero, and must stay free;
\item every unused position has at least one label in block zero.
\end{itemize}
Freezing a visited position joins the adjacent nodes by its
prescribed step or word, shortening the list. Freezing an unused
position omits the corresponding vertex. We need many completions
using the remaining nodes, with the row of each connected to a
column in the same block by an allowed step. No condition of
this kind is imposed on the assignments that we freeze.

Give each position the ordered pair $(i,j)$ consisting of its
row and assigned column blocks. These pairs form the edges of a
balanced directed multigraph on the blocks, since each block has
equal numbers of rows and columns. We call such an edge a
transition. Partition the positions into groups by decomposing
this multigraph into directed simple cycles, taking loops singly.
In particular the specified position is a group by itself.
With $B$ blocks every group has size at most $B$.

\begin{lemma}\label{lem:block}
We may first freeze any union of groups of sufficiently small
total size compared with $h$ and avoiding the specified position.
After freezing at most $O_B(1)$ further positions, still keeping
that position free, the remaining $m$ positions have at least
$h^m\exp(-O(h))$ completions in one cyclic order. Each remaining
block has equal row and column sizes.
\end{lemma}

\begin{proof}
The first freezing preserves the balance and the uniform
rectangle bound in each block, by \eqref{eq:rb} and the
stability after deletions. The block sizes remain linear.
Fix
\[
 K_0=4B^3+4B+2.
\]
While any off-diagonal transition type has positive multiplicity
less than $K_0$, freeze all the groups meeting this type.
There are at most $B^2$ rounds since no transitions are
created. Each freezes at most $BK_0$ positions and preserves
the balance in each block. Loops stay separate and we never
use the specified position.

Form a second directed multigraph $Q$ on the blocks. Each
remaining node is one edge from its column block to its row
block. Equivalently this joins the column of a position to the
row of the next position on the shortened list, or joins the
two labels of an unused position. It is balanced. We claim
that by the additional freezing we can make $Q$ connected in
the undirected sense while preserving balance.

Suppose $Q$ is disconnected. The specified position guarantees a
visit of the list to the component of block zero. A different
component can contain no unused position by the second hypothesis.
It has a visit of the list since its degrees are positive.
Following the list cyclically, some transition crosses between
components. It belongs to a directed simple cycle of transitions,
by balance. All types on that cycle are off-diagonal.

At the start of this round call an edge type of $Q$ frequent
if it occurs more than $2B$ times. For each transition of the
cycle choose a copy so that its incident node edges in $Q$ are
frequent, and no two chosen positions are consecutive on the
list. Indeed at most $2B^3$ node edges are infrequent, ruling
out at most $4B^3$ positions. Earlier choices in this round
and their neighbors rule out at most $3B$ more. Each available
transition type has at least $K_0-B$ copies since we will need
fewer than $B$ such rounds, each removing at most one of each
type. A crossing copy is necessarily on the list.
Freeze the chosen copies. For each chosen list position the
two incident edges $k\to i$, $j\to l$ are replaced by $k\to l$
when its transition is $i\to j$. For each chosen unused position
one edge is removed. No previous adjacency disappears, because
at most $2B$ copies of frequent edges were removed.
The crossing position gives a new adjacency between components.
The number of components decreases. Iterating boundedly many
times proves the claim. No step uses the specified loop.

A connected balanced $Q$ has an Euler tour. Thus there are
initial, possibly fictitious, bijections in the blocks from
rows to columns which link all nodes into a single cycle by pairing the entering row with the departing
column on each visit to a block.
Replace these bijections by legal ones, a block at a time,
maintaining a single cycle. When treating one block, remove its
bijection and contract the paths left by the others. This gives
as many nodes as the size $m_i$ of the block, with its rows and
columns paired in some order. Equation~\eqref{eq:macro-lower}
gives at least $h^{m_i}\exp(-O(h))$ legal choices making one
cycle. Multiplying these bounds proves the lemma, since later
choices never alter earlier bijections and the number of blocks
is bounded.
\end{proof}

\subsection{The negligible configurations}\label{sec:negligible}

Let $H$ now have order $h\to\infty$ in a tournament $T$ as in
\eqref{eq:ordered}. Assume that its zero-one adjacency matrix
$P$ satisfies \eqref{eq:macro}. Fix $0<\tau<1/100$. Call a
label of $H$ ordinary if its two degrees within $H$ are at least
$\tau h$. All but at most $4\tau h+2$ labels are ordinary,
by summing the degrees within each of the two exceptional sets.
Write $\mathcal A$ for the actual cycles with at least one direct
step between two ordinary labels of $H$, and $\mathcal B$ for
cycles with one marked wrong step between two such labels and
every other step legal. We always require simplicity and length
at least three. We assume $\mathcal A\ne\varnothing$. This is
automatic for strong $T$. In fact \eqref{eq:macro} ensures it:
in the ordering of the strong components of $H$ no cut separates
two linear sets, so one component has size $h-o(h)$, and every
arc in it belongs to a cycle.

Each object defines a permutation $f$ of $H$: take the next
visited label of $H$, and fix each unused label. Each assignment
$i\mapsto f(i)$ is a direct step, carries a nonempty word in
$X=E\cup Y$, or is an unused fixed point. The words are disjoint
with their actual orders of letters. Let $q$ be their number.

\begin{lemma}\label{lem:rare}
Relative to $|\mathcal A|$, exponentially few objects of
$\mathcal A\cup\mathcal B$ have any of the following properties,
for any fixed $\theta>0$:
\begin{enumerate}
\item $q\ge\theta h$;
\item at least $\theta h$ fixed points;
\item at least $\theta h$ direct steps in a rectangle $U\times V$
with $e_P(U,V)\le\nu h^2$.
\end{enumerate}
Here $\nu>0$ can be chosen sufficiently small for $\theta$.
\end{lemma}

\begin{proof}
Choose a direct ordinary step of the input, taking the wrong
step if present. Apply Lemma~\ref{lem:extract} with
$\epsilon<\min(\tau,\theta)/10$ to $f$. Include the chosen
position if necessary, adding both its row and column to block
zero. Each has line sum at least $(\tau-2\epsilon)h$ into
that block, and its uniform rectangle bound persists. Freeze
the positions outside the selection. An unused position
within it has the same label on both sides. One of its original
degrees is at least $(h-1)/2$, so it has a label in block zero.
The chosen step has both labels there. Thus Section~\ref{sec:block}
applies. All the frozen visited links form paths since the
chosen step stays free. This includes the case of just one
remaining visited position.

For (1), at least $9\theta h/10$ of the words are still in
the selection. Use the groups in Section~\ref{sec:block} and
apply Lemma~\ref{lem:insert} with a sufficiently small budget
for Lemma~\ref{lem:block}, also less than $\theta/10$.
Keep the chosen bare position out of the retention.
Freeze the retained groups and do the additional freezing
of Lemma~\ref{lem:block}, treating any newly frozen words
as retained too. These choices are made before inserting
any pieces. The positions originally retained are still
available as receivers. Thus at least $s\ge\theta h/2$
words are to be placed by the insertion rules. Insert them,
keeping the labels of every receiving position. Only the
interiors of frozen links change. With $m$ free positions
the result has at least
\[
 \exp(-O(h))h^{s+t}h^m
\]
outputs counted with the assignments of pieces, by the two
lemmas. We use all free nodes, even those from unused positions.
These outputs are in $\mathcal A$, since $m$ is larger than
$h/2$ and at most $8\tau h+4$ direct steps can touch a
nonordinary label. The output has no wrong step.

For an output, specify the final free row and column sets
and the positions used as receivers. All such flags cost at most
$\exp(O(h))$, since a position in the output is specified by
its row. Frozen assignments, including omitted vertices, are
read off from the output outside the free rows. Recover the
original words and the labels of the $s$ displaced positions
by \eqref{eq:slotcost}. There are at most $h^{m-s}$ further
choices for the original assignment of the free rows, including
fixed points, and a polynomial cost for any mark. We can fix
a single choice for all auxiliary selections of sets and groups
in each input; they need not be recovered separately. The ratio
to $|\mathcal A|$ at fixed $m,s,t$ is at most
\[
 \exp(O(h))\,
 \frac{h^{2s+t}\lambda_h^s h^{m-s}}{h^{s+t}h^m}
 =\exp(O(h))\lambda_h^s.
\]
This proves (1), even after summation.

For (2) and (3), by (1) we may assume $q\le\theta' h$ for
an arbitrarily small fixed $\theta'$. Choose it after the
extraction constants for $\epsilon$. Freeze whole groups
containing all words, at cost at most a constant times
$\theta' h$, and apply Lemma~\ref{lem:block}. At least
$\theta h/2$ of the specified assignments remain free.
For (2) they lie on the diagonal, and for (3) all but at
most one are among the ones of $P[U,V]$. With
$l=\lfloor\theta h/3\rfloor$ we may thus specify $l$
assignments in a prescribed set of size at most $\nu h^2$,
including the diagonal case for large $h$. For given frozen
data the input count is at most
\[
 2h^2\binom{\lfloor\nu h^2\rfloor}{l}h^{m-l}
 \le 2h^{m+2}(4e\nu/\theta)^l.
\]
The factor $2h^2$ allows for a mark. With the same data there
are at least $\exp(-O(h))h^m$ actual completions in
$\mathcal A$. One may fix one suitable block arrangement per
set of frozen data. There are at most $4^h$ choices each for
$U,V$ together and the free row and column sets together.
Choosing $\nu$ small enough proves both assertions.
\end{proof}

\subsection{Revealing assignments without bias}

We next give a deterministic procedure on these same objects.
The parameters can depend on the sequence and on $\tau$.
It either stops unsuccessfully or leaves a matrix $P[R,C]$
satisfying a uniform rectangle bound, with $|R|=|C|$ at least
$(1-\zeta)h$ for a prescribed small fixed $\zeta>0$. It
never reveals a direct assignment between ordinary labels.
The unsuccessful objects will be negligible in the sense of
Lemma~\ref{lem:rare}.

First specify all unused labels, all the exterior words and their
two ends in $H$. Delete the associated rows and columns. At
any later stage only revealed assignments have their rows and
columns deleted. In particular $C=f(R)$.
Choose $0<\sigma<\tau/10$ and
$0<\kappa<\min(\zeta,\sigma)/10$ sufficiently small for
\eqref{eq:macro} at threshold $\sigma/2$. Stop unsuccessfully
as soon as at least $\kappa h$ assignments have been deleted.
Until then, for any sufficiently small fixed $b>0$, every
rectangle $U\subseteq R,V\subseteq C$ violating
\eqref{eq:rb} for $b$, with $|U|+|V|=|R|$, has one side
smaller than $\sigma h$, by \eqref{eq:macro}. Fix all choices
of violating rectangles and labels by a predetermined order.
If no violation exists the procedure succeeds.

We describe the rule when $s=|U|<\sigma h$. When $|V|<\sigma h$
use the transposed rule, revealing an assignment to a column
by its inverse. Put $Y'=C\sm V$, of size $s$.
Choose $\eta>0$ very small for \eqref{eq:macro} at threshold
$\kappa/4$, and smaller than $\sigma/10$.
\begin{itemize}
\item When $s<\eta h$, reveal and delete one row of $U$ with
at most $(\eta+b)h$ ones in $C$, together with its assigned
column. Such a row exists by averaging on $V$.
\item When $s\ge\eta h$, reveal and delete all rows of $U$
with at most $\sqrt b\,h$ ones in $V$, along with their
assigned columns. There are at least $s-\sqrt b\,h$ such rows.
\end{itemize}
Every row revealed by these rules has original degree at most
$(\sigma+\kappa+\eta+\sqrt b)h<\tau h$. The same holds for
a column selected by the transposed rules. Thus no direct
ordinary step is revealed. Take $b$ small enough that the
second rule in either direction deletes at least $\eta h/2$
assignments each time.

Use Lemma~\ref{lem:rare} with $\theta>0$ sufficiently small
after $\eta$, then take $b$ smaller than its $\nu$ and
sufficiently small for all previous requirements. Outside
the exceptional set the initial deletions number at most
$2\theta h$. At a use of the second rule, fewer than
$\theta h$ deleted rows can be assigned into $V$, since
$e_P(U,V)\le b h^2$. Thus at most $(\theta+\sqrt b)h$
labels in $Y'$ can remain as columns after that step.
Consequently at this step there are at most
$(\theta+2\sqrt b)h^2$ ones from the selected rows to
columns remaining immediately afterwards. The same bound
holds from the then remaining rows to the columns selected
at a transposed step of this size. There are at most $2/\eta$
large steps altogether.

Suppose the procedure stops unsuccessfully. At least
$\kappa h/4$ assignments were deleted by the row rules,
or at least that many by the column rules. Consider the first
case, writing $D$ for the rows deleted by the row rules alone.
Bound the ones from $D$ to all columns except $f(D)$.
Those to initially deleted columns cost at most $2\theta h^2$.
For every other entry the earlier deletion pays: if the
row was deleted first, the column was still present then;
if the column was deleted first by a transposed rule, the
row was still present. Columns never deleted are covered
by the first alternative. Summing both kinds of bounds gives
\[
 \frac{e_P(D,H\sm f(D))}{h^2}
 \le 2\theta+\eta+b+(2/\eta)(\theta+2\sqrt b).
\]
Here small steps delete just one assignment at a time.
Since $\kappa h/4\le |D|\le(\kappa+\sigma)h$, this contradicts
\eqref{eq:macro} by taking $\eta$ small first, then $\theta$,
then $b$. The other case follows by transposition.

For each successful record, use \eqref{eq:macro-slope} on the
remaining matrix. After omitting unused labels the revealed
steps form paths, since a direct ordinary step is still free.
Contract them and keep every node mandatory. Every completion
by a cyclic permutation follows the same procedure, since
each choice depends only on the available sets and $P$, and
the only assignments examined have been fixed. Every such
completion has a direct ordinary step since all but at most
$8\tau h+4$ of its remaining steps join ordinary labels.
The same statements apply to a completion with one wrong step
on an ordinary pair. Thus successful records partition the
relevant actual and marked cycles without a multiplicity.

\subsection{A common direction on different remaining matrices}

We need a single set of marked arcs for the different records.
A near-full submatrix below has $h-o(h)$ rows and the same
number of columns. In this subsection we only use submatrices
for which positive balancing factors exist. We do not assume
uniform bounds on them.

\begin{lemma}\label{lem:common-macro}
Suppose along a sequence as in Section~\ref{sec:negligible} that
\begin{equation}\label{eq:nonreg}
 \sum_{i\in H}|d_H^+(i)-(h-1)/2|\ge c h^2
\end{equation}
for some fixed $c>0$. After passing to a subsequence, there are
fixed $\tau,\zeta,c_1>0$ and a choice of arcs $F$ on ordinary
labels in each $H$ with the following property. Put $E_{ij}=1/h$
on $F$, $E_{ji}=-1/h$ on the opposite pairs, and zero elsewhere.
For every $R,C$ with $|R|=|C|\ge(1-\zeta)h$ and any positive balancing
factors $a,b$ for $2P[R,C]/h$,
\begin{equation}\label{eq:macrosign}
 \sum_{i\in R,j\in C}a_i E_{ij} b_j\ge c_1 h.
\end{equation}
\end{lemma}

\begin{proof}
We first compare arbitrary sequences of near-full submatrices.
Normalize a median row factor to one. Outside an arbitrarily
small fixed fraction of labels both the factors and their
reciprocals are bounded by corresponding constants. Indeed,
\eqref{eq:macro} persists on all near-full matrices. Repeat
the ordered-factor argument of Lemma~\ref{lem:dense} from
$l=\lceil\alpha h\rceil$ to $m-l$, with $m$ the new order.
For sufficiently small fixed $t/h>0$ the inequalities
$u_i v_{i+2t}\le C_\alpha$ and $u_{i+t} v_{i+2t}\ge t/(2h)$
hold in this range, by \eqref{eq:macro} and the line sums.
Iteration bounds the middle row factors above and below.
The same inequalities give both bounds on column factors from
$2l$ to $m-2l$. Here $\alpha$ can be taken arbitrarily small.
Also, on labels of original degree in the relevant direction
at least $\tau h$, the corresponding factors are bounded
\emph{above} uniformly for each fixed $\tau$, since that line
meets at least $\tau h/2$ opposite factors bounded below.

Consider two such submatrices, with balanced matrices $D,D'$
padded by zeros. On common rows and columns respectively put
\[
 x_i=\log(a'_i/a_i), \qquad y_j=\log(b_j/b'_j).
\]
Their empirical distributions are tight by the preceding bounds.
Every subsequential pair of weak limits consists of the same
point mass. To prove this, note that, for any real $t$,
\[
 \sum_{\text{common }i,j}(D'_{ij}-D_{ij})
 \big(\mathbf1_{x_i>t}-\mathbf1_{y_j>t}\big)=o(h).
\]
Indeed the full line sums agree on the common labels and the
exceptional lines carry only $o(h)$ total mass. Each summand is
nonnegative because $D'_{ij}=D_{ij}\exp(x_i-y_j)$ there.
Take a common continuity point $t$ of the limits, with limiting
fractions $p,q$ above it. If $p\ge q$, $p>0$, $q<1$, the
rectangle $x_i>t,\ y_j\le t$ has two positive limiting side
fractions with sum at least one. After discarding a sufficiently
small fraction on each side we may insist on $x_i>t+\epsilon$,
$y_j<t-\epsilon$ and all factors bounded below, for some fixed
$\epsilon>0$. By \eqref{eq:macro} there are still at least a
fixed multiple of $h^2$ ones, each giving a term at least a
fixed multiple of $1/h$. This contradicts the display. The
case $q\ge p$, $q>0$, $p<1$ follows by interchanging sides.
Thus $p=q\in\{0,1\}$ at all such points, proving the assertion.
In particular, on common ordinary labels the two arrays
$a_i b_j,a'_i b'_j$ differ by $o(1)$ in mean absolute value.
This follows by boundedness there and convergence in measure of
$x_i-y_j$ to zero, passing to further subsequences if necessary.

Choose as reference the zero blocks in Lemma~\ref{lem:extract},
using the identity bijection and letting the
omitted fraction tend to zero sufficiently slowly. On labels
present on both sides write $t_i=a_i/b_i$ for the reference.
After a subsequence the empirical distributions of $\log t_i$
converge. Their limit cannot be a point mass. Otherwise
$t_i=t_*+o(1)$ for some $t_*>0$ uniformly on a set $I$ of
$h-o(h)$ common labels. There
\[
 D_{ij}+D_{ji}=(2/h)(t_*+o(1))b_i b_j \qquad(i\ne j)
\]
by the tournament identity. For precision, no individual $b_i$
on $I$ can be unbounded: summing over the positive fraction
of $j$ with $b_j$ bounded below and using the two line sums
gives a uniform bound. The sum of the left side on $I\times I$
is $2h-o(h)$, since only $o(h)$ lines are omitted. Hence
$h^{-1}\sum_I b_i\to1/\sqrt{t_*}$. Summing instead along
individual lines, all but $o(h)$ of which have sum $2-o(1)$
on this square, gives $b_i\to1/\sqrt{t_*}$ in measure.
Thus $a_i b_j=1+o(1)$ on all pairs of a set of size $h-o(h)$.
Using the row sums once more gives $d_H^+(i)=h/2+o(h)$ for
all but $o(h)$ labels, contrary to \eqref{eq:nonreg}.

Choose a continuity point strictly separating two sets of
positive limiting mass in the distribution of $\log t_i$.
As above, \eqref{eq:macro} gives a positive fraction of all
pairs as arcs from above this level to below it, with a fixed
positive separation, and all four factors bounded above and
below. Choose $\tau>0$ small enough that a positive fraction
remain between ordinary labels. Let $F$ consist of these arcs.
For each, $a_i b_j-a_j b_i$ is bounded below by a positive
constant. This gives \eqref{eq:macrosign} for the reference
with room to spare. The mean absolute comparison and the
ordinary-label upper bounds prove the same lower bound, with
a fixed smaller constant, on any sequence of near-full
submatrices. If no fixed $\zeta>0$ sufficed we could take
a violating sequence with $\zeta\to0$, a contradiction.
\end{proof}

\subsection{Conclusion of the distance argument}

For $H$ as in Section~\ref{sec:negligible}, the preceding
arguments rule out a sequence with no decreasing reversal.
Indeed if \eqref{eq:nonreg} holds on a subsequence, choose
$F,\tau,\zeta$ by Lemma~\ref{lem:common-macro}. For each
successful record vary the steps on $F$ as in \eqref{eq:der}.
No such step was revealed. By \eqref{eq:macro-slope} and
\eqref{eq:macrosign} the derivative is at least $c_1 h/2$
times its value for all sufficiently large $h$. This estimate
is uniform since the final rectangle parameter is fixed.
The sum of these values at zero is $(1-o(1))|\mathcal A|$.
Unsuccessful actual cycles have nonnegative contribution to
the derivative. Unsuccessful wrong-step cycles cost at most
$o(|\mathcal A|)$ in total by Lemma~\ref{lem:rare} and the
revealing procedure. Hence \eqref{eq:der} gives descent.

In the remaining case the left side of \eqref{eq:nonreg}
is $o(h^2)$. Removing $o(h)$ labels as in the proof of
Corollary~\ref{cor:quarter} gives a set with all degrees
asymptotic to half its order. It has uniformly dense cuts.
Placing the discarded labels in $Y$ preserves \eqref{eq:ordered}.
Apply Theorem~\ref{th:shore}.

\begin{proof}[Proof of Theorem~\ref{th:oneside}]
Suppose that a sequence of counterexamples has $b(T)\ge an^2$
with $n\to\infty$. Order each by nondecreasing indegree.
The first $j$ vertices minimize the number of incoming arcs
over all $j$-sets, since this count is the degree sum less
$\binom j2$. Divide this number by $n^2$, linearly interpolate
at $j/n$, and pass to a uniformly convergent subsequence
with limit $g$. This is possible by compactness since the
unscaled count changes by at most $n$ per step.

The nonnegative continuous function $g$ cannot vanish
identically. Otherwise the sum of the incoming counts would
be $o(n^3)$. This sum is exactly the sum of the spans of
backward arcs in the ordering. For any fixed $\epsilon>0$,
only $o(n^2)$ backward arcs could have span at least
$\epsilon n$, and there are at most $\epsilon n^2$ shorter
pairs. This contradicts $b(T)\ge an^2$.

Let $(x,y)$ be a component of $\{t:g(t)>0\}$, so
$g(x)=g(y)=0$ since also $g(0)=g(1)=0$. Cut the ordering at
$\lfloor xn\rfloor,\lfloor yn\rfloor$ into $E,H,Y$ in that
order. We have $h=|H|\sim(y-x)n$ and \eqref{eq:ordered}.
Every internal cut of $H$ with both sides at least $u h$,
for fixed $u>0$, has at least a fixed positive multiple
of $h^2$ arcs each way. Otherwise, joining the side receiving
few arcs to $E$ would give sets with $o(n^2)$ incoming arcs
whose size fractions converge, on a subsequence, to a point
strictly between $x$ and $y$. This contradicts minimality
of the prefix counts and positivity of $g$ there.
The adjacency matrix of $H$ therefore satisfies \eqref{eq:macro}.
Indeed for $|U|+|V|=h$ a linear intersection supplies a
quadratic number of arcs, while for intersection $o(h)$ the
cut of $U$ suffices. The preceding argument on $H$ now gives
a decreasing reversal, a contradiction.
\end{proof}

\section{Long transitive sets and sparse orderings}\label{sec:chain}

The preceding restriction is at the scale of $n^2$ arcs.
We now give finite restrictions at the opposite end of the
range. They are most naturally stated for strong tournaments,
since one may otherwise add arbitrarily many isolated strong
components of order one.

\begin{theorem}\label{th:feedback}
Suppose $T$ is strong of order $n\ge3$ and has no decreasing
reversal. Then $b(T)>n/20$. For every deletion of $k$ vertices
leaving a transitive tournament we have
\[
 n\le 8k^2-6k+1.
\]
Furthermore, if all backward arcs in an ordering have both
endpoints in a set of $k$ vertices and $m=n-k>0$, then
\[
 m< 6k\sum_{i=1}^m 1/i.
\]
\end{theorem}

\subsection{Moving one letter}

Let $X$ be the set of $k$ deleted vertices. Write the remaining
chain as $v_1,\ldots,v_m$ with all steps forward.
For any partition into nonempty parts $A,B$ separating a
prefix of the chain from its suffix, let $F$ be the arcs from
$B$ to $A$. Put
\[
 r_e=\#\{w\notin X:a\to w\to b\}\qquad(e=b\to a\in F).
\]
Use $G_e$ and $L_e$ for the individual numbers gained and lost.

\begin{lemma}\label{lem:move}
For every such partition,
\[
 \sum_{e\in F}(r_e-2k+2)(G_e+1)
 \le 2k\sum_{e\in F} L_e .
\]
Consequently if all $r_e\ge 4k-2$, some arc of $F$ works.
\end{lemma}

\begin{proof}
For $e=b\to a$ count every simple path from $b$ to $a$,
including the direct arc, giving $G_e+1$ inputs. Close it
formally by $a\to b$. It meets $X$ since $e$ is backward
across the cut. Between successive visits to $X$ there are at
most $k$ gaps, possibly empty, and every chain segment is
increasing. The gap containing the formal step contains no
candidate $w$ counted in $r_e$. If both endpoints are in
$X$ the gap is empty. If $a$ lies on the chain the gap ends
at $a$, before every candidate. If $b$ lies on the chain
the gap begins at $b$, after every candidate.

Choose a candidate $w$ either unused or strictly interior
to a chain segment. At most $2(k-1)$ candidates are excluded
as first or last letters of other gaps. If $w$ was used, remove
it. Its neighbors are joined by a forward chain step. Replace
the formal step by $a\to w\to b$. This gives an actual cycle,
also for an augmented direct input. Mark the unique step of
this two-step path from $A$ to $B$.

In the output the marked step has at most two possible
interpretations, according to which end is $w$. The neighboring
letter determines the full two-step path. Remove $w$ and restore
the formal step. The letter $w$ was either unused or internal
to one of the other gaps. Its position in a given gap is unique
by the chain order, giving at most $k$ choices overall for each
interpretation. Starting at $b$ recovers the input without any
rotation factor. Every actual cycle has as many steps from $A$
to $B$ as from $B$ to $A$, proving the inequality.
Strong connectivity gives $F\ne\varnothing$, so the added direct
inputs give strict descent under the stated condition.
\end{proof}

For each $x\in X$ put $p_x=\#\{i:v_i\to x\}$. Order these $k$
numbers as $p_1\le\cdots\le p_k$, with ties arbitrary, and set
$R=4k-2$. In a cut with chain prefix of size $j$ on side $A$,
an arc from a late pivot $x\in X\cap B$ to $v_i$ has
$r_e\ge p_x-i+1$, since $x$ beats $v_i$. An arc from $v_l$
to an early pivot $y\in X\cap A$ has $r_e\ge l-p_y$.
For a backward arc between these pivots we have
$r_e\ge p_x-p_y$ by taking a difference of sets.

Suppose there is no descent. For $m\ge2$, using just $v_1$
on the first side and then just $v_m$ on the last gives
$p_1\le R-1$ and $m-p_k\le R-1$ by Lemma~\ref{lem:move}.
If $p_{i+1}-p_i\ge2R-2$, put the first $i$ pivots and
$j=p_i+R-1$ chain vertices on the first side. All three
bounds on $r_e$ are at least $R$, again impossible. Hence
\[
 m\le 2(R-1)+(k-1)(2R-3)=8k^2-7k+1.
\]
For $m<2$ this bound holds directly, since $k\ge1$.
This proves the quadratic bound of Theorem~\ref{th:feedback}.

\subsection{Transferring an empty gap}

Now suppose all backward arcs in a linear ordering have both
ends in $X$. Every chain vertex has its actual position in this
ordering, so its relation to every other label agrees with the
order. Fix one chain position $t$, referring to $v_t$.
Let $F_t$ be the backward arcs whose endpoints straddle $v_t$.
For $e\in F_t$ the chain labels strictly between its ends
form a nonempty interval $I_e$ of size $\ell_e$ containing $t$.
Let
\[
 D_t=\max_{I\ni t}\frac{b_I}{|I|},\qquad
 S_t=\sum_{e\in F_t}\frac1{\ell_e},
\]
where $I$ runs over intervals of chain indices and $b_I$
counts pivots in $X$ strictly between the first and last
chain labels of $I$. A singleton has $b_I=0$.

\begin{lemma}\label{lem:gap}
If $D_t+S_t\le1/2$, some arc of $F_t$ decreases the total.
In this test the sum defining $S_t$ can be restricted to
a maximum-weight matching of $F_t$ with weights $1/\ell_e$.
\end{lemma}

\begin{proof}
Strong connectivity gives $F_t\ne\varnothing$, since $v_t$
is neither first nor last and no backward arc touches it.
Fix a cyclic order of a subset of at least two pivots, anchored
at its least label. A descending step between successive pivots
can only be direct, so it must be an actual arc. In an ascending
step one can place any subset of the intervening chain labels,
in their given order. The subsets must be disjoint. A slot
is required to be nonempty if the direct ascending step is
absent. Cycles meeting fewer than two pivots have no marks.

Let $p$ be the number of ascents straddling $v_t$. It equals
the number of descents straddling $v_t$. Let $Z$ count legal
assignments and let $J$ be the required slots straddling $v_t$.
For $j\in J$ let $Z_j$ count assignments making exactly that
required slot empty. The actual losses for this cyclic order,
summed over $F_t$, are $pZ$. The augmented gains are
$G=\sum_{j\in J} Z_j$. This includes the direct input for each
arc when the cyclic order has two pivots and both slots are empty.
A legal assignment cannot give a two-cycle in a tournament.
The arcs corresponding to $J$ are a matching, since their
initial pivots are all on one side, their final pivots on the
other, and consecutive-step assignments have distinct tails and
distinct heads.

Write $I_j,\ell_j$ for the interval and length belonging to
slot $j$. At most $b_{I_j}$ ascending slots that do not straddle
$v_t$ can contain any letter of $I_j$. Those to the left have
their final pivot strictly inside this interval, those to the
right their initial pivot there. These are distinct pivots.

In an assignment counted by $Z_j$, choose a letter in $I_j$.
Exclude the unique occupant of each required nonstraddling slot
having just one letter. There remain at least $\ell_j-b_{I_j}$
choices. Move the chosen letter into $j$, taking it from its
old slot or the unused labels. If the result is legal, its
singleton in $j$ identifies the letter, and at most $p+b_{I_j}$
choices recover its former location, including the unused
option and excluding $j$. Otherwise exactly one other slot
$i\in J$ is deficient. From that assignment the inverse is
unique for fixed $j,i$: put the singleton of $j$ back into $i$.
Thus
\[
 (\ell_j-b_{I_j})Z_j\le (p+b_{I_j})Z+\sum_{i\in J\sm\{j\}}Z_i.
\]
Divide by $\ell_j$ and sum, writing $S=\sum_{j\in J}1/\ell_j$.
Since $|J|\le p$ we obtain
\[
 (1-D_t-S)G\le (D_t+S)pZ.
\]
Under the condition in the lemma this gives $G\le pZ$,
including when $Z=0$. Sum over the cyclic orders and subtract
the $|F_t|$ direct inputs to obtain strict descent.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:feedback}]
For each pivot $x$ let $d_t(x)$ count chain labels between $x$
and $v_t$, including $v_t$, and let $H_t=\sum_{x\in X}1/d_t(x)$.
Every pivot counted by $b_I$ has $d_t(x)\le|I|$, so
$D_t\le H_t$. For a matching, both ends of each edge
$e\in F_t$ have $d_t(x)\le\ell_e$, giving $S\le H_t/2$
for its weight. Thus $H_t\le1/3$ suffices. Summing over
$t=1,\ldots,m$ gives
$\sum_t H_t\le 2k\sum_{i=1}^m1/i$ by considering the two
sides of each pivot separately. This proves the last assertion.

Finally take an order with $b=b(T)$ backward arcs and let $X$
consist of all their endpoints, so $k\le2b$. If $m=0$ the
result is immediate. The unrestricted sums satisfy
$\sum_t S_t\le b$ by counting each backward arc on its
interval. There are fewer than $6k$ indices with $D_t>1/3$.
Indeed choose a witnessing interval for each such index and
take an inclusion-minimal subcollection covering their union.
No chain index belongs to three of the retained intervals,
since one of three meeting intervals is covered by the other
two. Each pivot is then counted in at most two $b_I$,
so the total of the retained lengths is less than $6k$.
Fewer than $6b$ indices have $S_t>1/6$. In the absence of
descent Lemma~\ref{lem:gap} forces $m<6k+6b$. Hence
$n<7k+6b\le20b$, as claimed.
\end{proof}

\begin{remark}
The arbitrary-attachment bound applies in particular to prime
tournaments. For example, adjoin a pivot to a chain of even
length at least four, beating exactly the odd positions.
The result is strong and prime. A chain-only module containing
two vertices would be an interval, contradicted by alternation.
A module containing the pivot and a chain vertex must contain
both chain ends by their relations to the pivot, hence the
whole chain. The bounds using \emph{both} endpoints
of the backward arcs are mainly relevant with modules.
In a strong prime tournament the first and last vertices must
be among these endpoints, and consecutive ordinary vertices
would form a module. This already gives $m\le k-1$ and
$n\le4b(T)-1$ in a minimizing ordering.
\end{remark}

\section{An arbitrary number of separating vertices}\label{sec:pivots}

For a different use of transfers between single reversals, let
$T$ be partitioned into nonempty sets $A,X,B$, where all arcs
between $A$ and $B$ go from $A$ to $B$. The set $X$ consists of
$k$ pivots. Write
\[
 u=\min_{x\in X}|\{b\in B:b\to x\}|,\qquad
 v=\min_{x\in X}|\{a\in A:x\to a\}|.
\]
Let $F$ consist of all arcs from $X$ to $A$ and from $B$ to $X$.

\begin{theorem}\label{th:pivots}
Suppose $k\ge3$ and $u,v\ge 3k-3$. Then
$\sum_{e\in F}\Delta_e\le-|F|$. In particular some single
reversal in $F$ works. The internal orientations of all three
parts are arbitrary.
\end{theorem}

The one- and two-pivot cases without degree thresholds for a
minimum separating set have different proofs in \cite{Repo}.
The point here is that a modification which fails to give a
legal cycle on the first try can be passed to the opposite
family of gains. At every such transfer one more gap visits
both parts.

\begin{proof}
In a cyclic word visiting pivots, a gap between consecutive
visits to $X$ has a possibly empty path in $A$ followed by
a possibly empty path in $B$. This holds also for a single
pivot, with just one gap. Write $a,b,c$ for the numbers of
gaps using $A$, using $B$, and using both, respectively.
An actual cycle contributes $a+b$ losses summed over $F$.

Count gains augmented by the direct path, as in
Lemma~\ref{lem:move}: for each tested arc count the artificial
two-step word using that arc followed by its reversal exactly
once. A gain of type $A$ has a single wrong
step from the end of an $A$-only gap into a pivot $x$.
A gain of type $B$ has a single wrong step from a pivot to
the start of a $B$-only gap. Write $Z_{abc},P_{abc},Q_{abc}$
for the numbers of actual cycles and of augmented gains of
types $A,B$, respectively, at the indicated indices.
In particular $P_{abc}$ requires $a>c$, hence $b\le k-1$.
Use zero counts for impossible indices.

Take a type $A$ input. Choose a vertex of $B$ beating $x$
which is not the last letter of an occupied $B$ path. There
are at least $u-b$ choices. If unused, insert that singleton
between the end of the deficient gap and $x$. If used,
move the prefix of its $B$ path through the chosen vertex
to this same location. A nonempty suffix stays at the donor
gap. The inserted path starts legally since $A$ beats $B$,
and ends legally by choice of the vertex. At the donor gap
the only possible failure is a new wrong step from a pivot
to the first letter of the suffix. Such a failure gives a
type $B$ input. In every case the new indices are
$(a,b+1,c+1)$.

In an actual output choose the receiving gap among the
$c+1$ mixed gaps. The entire $B$ part there is the transferred
path. It can be prefixed back onto at most $b$ other $B$
paths, and a singleton could also have been unused. If $s$
receiving candidates have a singleton $B$ part, at least
$\binom s2$ ordered returns are impossible, one for each
pair of these singletons by the tournament orientation.
Since $s-\binom s2\le1$, the number of inverse choices is at
most $(c+1)b+1$. In a type $B$ output the wrong step already
specifies the donor gap, so there are at most $c+1$ inverse
choices. The recovered wrong step determines the original
rotation and the chosen vertex is the last transferred letter.
Consequently
\begin{align}
 (u-b) P_{abc}
 &\le ((c+1)b+1)Z_{a,b+1,c+1}
             +(c+1) Q_{a,b+1,c+1},\label{eq:transferA}\\
 (v-a) Q_{abc}
 &\le ((c+1)a+1)Z_{a+1,b,c+1}
             +(c+1) P_{a+1,b,c+1}.\label{eq:transferB}
\end{align}
The second inequality follows by taking the converse and
interchanging $A$ and $B$.

Put $d=2(k-1)$ and
\[
 M_0=1/d,\qquad M_i=(1+iM_{i-1})/d\quad(1\le i\le k-1).
\]
Multiply both inequalities at level $c$ by $M_c$ and sum
over the respective possible gain indices with $c\le k-1$.
The coefficient on each gain on the left is at least $dM_c$,
and its coefficient on the right at most $cM_{c-1}$ for $c>0$
or zero at $c=0$. Their difference is at least one. An actual
cycle with $c\ge1$ receives coefficient at most
\[
 \big(c(a+b-2)+2\big) M_{c-1}
 \ \le\ (a+b)(k-1+1/k) M_{k-1}.
\]
Indeed $M_i$ is increasing, and the ratio of the first factor
to $a+b$ is at most $c$ if $c<k$ and is $k-1+1/k$ when
$a=b=c=k$. Cycles with $c=0$ receive zero.

For $k=3$ the final multiplier is $(7/3)(13/32)=91/96$.
For $k\ge4$, let $r=k-1$. Expanding the recurrence, the term
of index $j$ inside $2rM_r$ is
$r(r-1)\cdots(r-j+1)/(2r)^j$ for $0\le j\le r$.
For $j\ge2$ it is at most $(1-1/r)2^{-j}$, whence
\[
 M_r\le \frac1r\left(1-\frac1{4r}\right),\qquad
 \left(r+\frac1{r+1}\right) M_r\le1
\]
since $r^2-3r+1\ge0$. Thus the augmented gains are at most
the losses, proving the theorem after deleting the direct inputs.
\end{proof}

For instance, in the prime example of order $27$ in
Section~\ref{sec:basins} take $X=\{0,1,2\}$, $A$ the labels
$3$ through $14$, and $B$ the remaining labels. We have
$k=3$, $u=8$, $v=6$. In this example all three arcs within
$X$ have positive change. Theorem~\ref{th:pivots} instead
tests arcs incident with $X$ across its two boundaries.

\section{A cut with dispersed backward arcs}\label{sec:spread}

There is also a criterion using just the bipartite graph across
a cut. Unlike a bound on the number of separating vertices, it
is useful when the backward arcs have many different endpoints.

\begin{theorem}\label{th:spread}
Partition a tournament into two parts $A,B$. Let $F$ be the
$q>0$ arcs from $B$ to $A$ and let $d$ be the largest degree
of the bipartite graph with edge set $F$. If $q\ge324d^2$,
some arc of $F$ has negative change. In fact the sum of the
changes over $F$ is strictly negative.
\end{theorem}

\begin{proof}
For each $k\ge1$ count unordered collections of $k$ disjoint
directed paths of the following form. Take a nonempty path
in $B$, a step of $F$, then a nonempty path in $A$. Singleton
paths within a part are allowed. Each collection is called
a record. Let $R_k$ be the number of records and
$N_k=(k-1)!R_k$. Thus $N_k$ counts all cyclic orders of the
paths with no conditions on the steps connecting them.

For a record, call a join bad if it goes against the actual
arc between the last vertex of one path and the first vertex
of the next. Let $p_j$ count cyclic orders with $j$ bad joins.
For this record $kp_0$ counts the losses and $p_1$ the
augmented gains, summed over $F$. Indeed one cuts at all
steps from $A$ to $B$, even the one wrong step of a gain.
An order giving a digon consists of a single path containing
just its $F$ arc and has one bad join. It accounts for the
additional direct input at that arc. All other represented
cycles have length at least three.

First, for $1\le k<12d$ we have
\begin{equation}\label{eq:records}
 N_{k+1}\ \ge\
 \frac{k(q-(2d-1)k)}{(k+1)^3}N_k.
\end{equation}
Choose a further step $v\to u$ of $F$ avoiding both ends
of every marked $F$ step in the record. At least $q-(2d-1)k$
choices remain. If $v$ is used, cut its $B$ path after $v$
and take the prefix; if unused take the singleton $v$.
If $u$ is used, cut before it in its $A$ path and take the
suffix; otherwise take $u$ alone. The old paths keep their
$F$ steps and nonempty parts. Join the new pieces by $v\to u$.
In reverse one can choose the new path and, separately on
each side, choose an old path for reattachment or an unused
singleton. This costs at most $(k+1)^3$ choices and proves
\eqref{eq:records}.

For $d\ge2$ the multiplier in \eqref{eq:records} exceeds two.
The two positive factors $k/(k+1)^3$ and $q-(2d-1)k$ decrease
with $k$, so it suffices to check $k=12d-1$. There the lower
bound is
\[
 \frac{(12d-1)(300d^2+14d-1)}{(12d)^3}>2
\]
since $144d^3-132d^2-26d+1>0$ for $d\ge2$.

We next estimate the fraction of usable cyclic orders in
a fixed record. In the matrix of joins at most $d$ choices
in each row and column are bad. For $k>4d+3$ and $j\ge1$,
\begin{equation}\label{eq:permute}
 j p_j(k-4d-3)
 \le kd\sum_{i=1}^4 p_{j-i},
\end{equation}
using zero for negative subscripts. In an order counted by
$p_j$ choose one bad join $U,V$. Interchange $V$ and a path
$W$ other than $V$ or its two immediate neighbors, requiring
all four new joins to be good. Each requirement excludes at
most $d$ choices: it tests $W$, its predecessor or its successor
against one fixed label. Between one and four bad joins
disappear. In the output choose the original ordered bad pair
$U,V$ in at most $kd$ ways. Swapping $V$ with the present
successor of $U$ recovers the input, proving \eqref{eq:permute}.

In particular $p_1\le kp_0$ for $k\ge5d+3$.
At $m=12d$ and $d\ge2$, the factor $md/(m-4d-3)$ is at
most $2d$. Thus $p_1\le2d p_0$ there, and
$P(x)=\sum_j p_j x^j$ satisfies
\[
 P'(x)\le 2d(1+x+x^2+x^3)P(x) \qquad(0\le x\le1).
\]
Integrating with an integrating factor gives
$p_0\ge e^{-25d/6}P(1)$.
At this level the excess of losses over augmented gains
therefore totals at least $10d e^{-25d/6}N_m$.
The only possible deficits lie at $k\le5d+2$ and sum to
at most
\[
 \sum_{k=1}^{5d+2} N_k \le 2^{3-7d}N_m
 <10d e^{-25d/6}N_m
\]
by \eqref{eq:records} and $7\log2>25/6$. Here $N_m>0$
by $N_1\ge q$ and the same growth estimate. This proves
strictness.

If $d=1$, no arc $b\to a$ in $F$ has a two-step shortcut,
so its gains inject into its losses by keeping the interior
and exchanging the endpoints. Equality requires $a,b$ to be
indistinguishable from outside, since otherwise a return
triangle is missed. Two disjoint pairs in $F$ cannot both
be indistinguishable: with $b'\to a'$ the other pair,
$a\to b'$ and $a'\to b$ would force both $b\to b'$ and
$b'\to b$. The hypothesis gives at least two pairs.
\end{proof}

\subsection{Arbitrary exceptional vertices}\label{sec:robust}

The preceding condition is sensitive to a single vertex with
many backward incidences. There is a version permitting arbitrary
exceptional vertices. It uses only the arcs between the two
remaining parts.

\begin{theorem}\label{th:robust}
Partition a tournament into $A,B,X$ with $|X|=r$.
Let $F$ consist of the $q>0$ arcs from $B$ to $A$ and let $d$
be the maximum degree of their bipartite graph. Then
\[
 q\ge5120(d+r)^2
 \quad\Longrightarrow\quad
 \sum_{f\in F}\Delta_f\le -q .
\]
There are no assumptions on arcs incident with $X$.
\end{theorem}

\begin{proof}
Set $D=d+r$ and $m=32D$. The point of the proof is to separate
two operations. We first increase the number of paths while
allowing some of them to be joined in closed cycles. We then
use a supply of other paths to avoid all premature closures.

Cut at every \emph{direct} step
from $A$ to $B$. A record now consists of $k\ge1$ disjoint
directed paths starting in $B$ and ending in $A$ with no
direct step from $A$ to $B$. In particular it may contain a
segment from $A$ through one or more letters of $X$ to $B$.
Write $N_k$ for the number of records times $(k-1)!$.
At least $\max(0,k-r)$ steps of a record belong to $F$, since each
path avoiding $X$ has such a step. The same counting by joins
as in Theorem~\ref{th:spread} gives a margin at least
$\max(0,k-r)p_0-p_1$ per record, with $p_j$ defined there.
Actual cycles having no direct step from $A$ to $B$ are
unaccounted losses only. All gains, including one artificial
digon per $f$, are included.

By \eqref{eq:permute} the margin is nonnegative when
$k\ge5d+r+3$, since $kd/(k-4d-3)\le k-r$.
For $m-r\le k\le m$ we have $k\ge31D$, so the factor
on the right of $p_1\le kd p_0/(k-4d-3)$ is at most $2d$.
The same integration as before gives $p_0\ge e^{-25d/6}(k-1)!$.
Thus the margin at these levels is at least
\begin{equation}\label{eq:reserve}
 29D e^{-25d/6}\sum_{k=m-r}^m N_k .
\end{equation}
We bound the possible deficits at $k\le5d+r+2$ by comparing
with these levels.

\smallskip
\noindent\emph{Splitting the paths.}
Call a path ordered if it starts in $B$, ends in $A$, and
deleting its $X$ letters leaves a $B$ block followed by an
$A$ block. In a record, remove every maximal nonempty $X$
word immediately preceded by an $A$ letter and followed by
a $B$ letter. Split the path there. The resulting paths are
ordered. Each removed word retains its preceding $A$ terminal
and following $B$ start as marks.

More generally, on $l$ disjoint ordered paths put $j<l$
disjoint additional nonempty directed $X$ words, disjoint
also from the paths. For each word prescribe a terminal
of one path that beats its first letter, and a start
of one path beaten by its last letter. The $j$ terminals
must be distinct, as must the $j$ starts. We allow all such
data, even if reconnecting the prescribed pairs would produce
closed cycles. Let $V_{l,j}$ count these data multiplied by
$(l-j-1)!$. The splitting is reversible on its image, so
\begin{equation}\label{eq:split}
 N_k\le\sum_{j=0}^r V_{k+j,j}.
\end{equation}

\smallskip
\noindent\emph{Growth of the relaxed count.}
For $1\le l<m$, $0\le j<l$, we claim
\begin{equation}\label{eq:relaxed}
 V_{l+1,j}\ \ge\
 \frac{(l-j)(q-2d(l+r))}{(l+1)^3}\, V_{l,j}
 \ \ge\ 4\frac{l-j}{l}\, V_{l,j}.
\end{equation}
Choose $v\to u$ in $F$, requiring $v$ if used to be
immediately followed by a $B$ letter, and $u$ if used to
be immediately preceded by an $A$ letter. At most $l+r$
vertices on either side are forbidden. Indeed each path has
at most one direct $F$ step, and each occurrence of an $X$
letter can forbid at most one more vertex on each side.

As in \eqref{eq:records}, take the prefix through $v$ and
the suffix from $u$, using singletons for unused letters.
If both are taken from one path they are disjoint, with a
nonempty ordered path between them, by the definition of
ordered and the two neighbor conditions. The operation produces
$l+1$ ordered paths. All old starts and terminals are still
starts and terminals, so all the marked words remain legal.
It is here that we need to allow closed cycles of prescriptions.
In reverse the new step has at most $l+1$ choices. Each loose
end has at most $l$ other paths to reattach to, or a singleton
can have been unused. This proves the first inequality. For the
second use $q\ge5m^2$, $2d(l+r)\le66D^2$, and
$(l+1)^3/l\le m^3/(m-1)$.

\smallskip
\noindent\emph{Returning to genuine records.}
We show
\begin{equation}\label{eq:restore}
 \sum_{j=0}^r V_{m,j}
 \ \le\ 2^{10r}\sum_{t=m-r}^m N_t .
\end{equation}
Fix data counted on the left, before the factorial factor.
Write $L$ for the exceptional letters beaten by at least $m/4$
of the $m$ terminals, and $R$ for those beating at least $m/4$
of the $m$ starts. Use as spare paths only those containing
no exceptional letter and having neither end prescribed.
There are at most $3r$ paths barred from use. Each spare path
will be used at most once.

Break each additional word into a possible left fragment,
a string of individual letters outside $L\cup R$, and a
possible right fragment. A nonempty left fragment must end
in $R$, and a nonempty right fragment must begin in $L$.
This is always possible. Take the prefix through the last
$R$ letter if any, and in the remainder take the suffix from
the first $L$ letter if any. All other letters of the word are individual. In this argument
an ordinary letter means a vertex of $A$ or $B$.

A left fragment retains its prescribed $A$ terminal on the
left and connects to the start of a spare path on the right.
A right fragment retains its prescribed $B$ start on the right
and follows the terminal of a spare path on the left.
For each there are at least $m/4-4r\ge m/8$ choices, even
excluding all previously used spare paths. The connections
cannot create a cycle, since each involves a fresh spare
path with a free end. Each combines two paths into one.
An individual letter is beaten by the start and beats the
terminal on more than $m/2$ paths, by the definitions of
$L,R$. Choose a fresh spare path of this kind and insert
the letter between consecutive vertices, just before the
first vertex it beats. This too has at least $m/8$ choices.
All resulting paths obey the direct-step prohibition.

Let $s$ count nonempty fragments and $p$ individual letters.
We have $j\le s+p\le r$. For each input there are at least
$(m/8)^{s+p}$ choices, giving records with $m-s$ paths.
Fix the order of processing the items by their labels.
In reverse mark each exceptional letter as unchanged,
in a left fragment, in a right fragment, or individual,
at cost at most $4^r$. The fragments are identifiable
as whole runs between ordinary letters. Cutting them out
and deleting the individual insertions recovers the $m$
ordered paths and the choices of spare paths.
To recover the $j$ original words, partition the $s+p$
distinct items into $j$ unordered nonempty lists, each list
internally ordered. For $j>0$ this costs at most
\[
 \frac{(s+p)!}{j!}\binom{s+p-1}{j-1}
 \le 2^r m^{s+p-j}
\]
choices, and the last bound also holds for the empty data.
Each fragment determines one prescribed end, leaving at
most $m^{2j-s}$ choices. Thus the inverse count is at most
$8^r m^{p+j}$. After dividing by the number of forward
choices, the multiplier before factorials is at most
$64^r m^{j-s}$. The factorials cost at most $2^r$ more
after cancellation, since
\[
 m^{j-s}(m-j-1)!/(m-s-1)!\le 2^r
\]
by $m-r\ge m/2$. The at most $(r+1)^3\le 8^r$ triples
$(j,s,p)$ give \eqref{eq:restore}.

\smallskip
\noindent\emph{Conclusion.}
For $k\le5d+r+2$ we have $l=k+j\le7D$. Multiplying
\eqref{eq:relaxed} from $l$ to $m-1$ gives
\[
 V_{m,j}\ge 4^{m-l}\frac{\binom{l-1}j}{\binom{m-1}j}
             V_{l,j}\ge 2^{18D} V_{l,j}.
\]
At every low level the deficit is at most $N_k$, since
the deficit of a record is at most $p_1$. By \eqref{eq:split} and \eqref{eq:restore} their
sum is at most $7D\,2^{-18D+10r}\sum_{t=m-r}^m N_t$.
This is covered by \eqref{eq:reserve}, since $8\log2>25/6$.
The losses therefore cover all augmented gains, proving
the assertion.
\end{proof}

\section{A finite bound by eliminating attachments}\label{sec:finite}

Here we return to small orders. The computations in this and
the following section use integer arithmetic and the indicated
rational tests. The ancillary files in the source archive
give the programs, full outputs and replay instructions.

We recall the low-degree argument from \cite{Repo}, since it
makes a short independent check of the smaller orders possible.

\begin{lemma}\label{lem:small}
If a vertex $x$ has positive minimum outdegree at most three,
then some arc leaving $x$ has negative change.
\end{lemma}

\begin{proof}
Let $O$ and $I$ be the out- and in-neighbors of $x$.
If $O$ has a source $u$, no path $x\to v\to u$ exists,
and $u$ beats some member of $I$ by minimality.
Keeping the interiors of paths from $x$ to $u$ and exchanging
the endpoints injects gains into losses: both necessary
incidences hold by the absence of such a two-step path.
A return triangle is outside the image.

Otherwise $O$ is a directed triangle. For $a\in O$ use the
cyclic order $a,b,c$ and put $B_a=N^+(a)\cap I$, of size at
least two. The sum of the three changes counts paths in $T-x$
from $O$ to a different vertex of $O$ positively, and those
from $O$ to $I$ negatively. Indeed a gain for $x\to a$ leaves
a path ending at $a$ and a loss leaves one starting at $a$.

There are six positive paths avoiding $I$. A positive path
with two runs in $I$ uses the three vertices of $O$ separated
by those runs. Deleting its last vertex injects it into negative
two-run paths using just two vertices of $O$, since the missing
one is determined. No positive path has more runs.
Fix a single run $P$ from $s$ to $t$ in $I$, immediately
preceded by $a$, so $s\in B_a$. The signed contribution with
just this run is
\[
 3\mathbf1_{t\to b}+\mathbf1_{t\to c}-3.
\]
The negative paths have initial block $a,ca$ or $bca$.
Those continuing to $b$ have forms $aPb,caPb,aPbc$,
and the only other positive possibility is $aPc$.

A positive unit occurs only when $t$ beats both $b,c$.
Match it to a negative two-run path using all three vertices
of $O$ as follows, fixing a label order.
\begin{enumerate}
\item If $P$ misses any member $q$ of $B_b$, take the least
one and use $caPbq$.
\item Otherwise, if $P$ ever enters $B_b$ from outside,
split it into $R,S$ just before the first such entry.
Use $caRbS$. Here $S$ has at least two vertices, since
$t\notin B_b$.
\item Otherwise all of $B_b$ is an initial block of $P$.
With $P'$ obtained by deleting $s$, use $bP'cas$.
The first letter of $P'$ belongs to $B_b$, and $t$ beats $c$.
\end{enumerate}
The initial block distinguishes the last case, and the length
of the final run separates the first two. The displayed words
then recover $a,P$.

For each singleton $P=(s)$ with $s\in B_a$, at least one
negative unit remains. If $s$ loses to $b$ the single-run
contribution is at most $-2$. If $s$ beats $b$, there are
at least two choices of $q$ in the first construction, of
which at most one was needed. These images with two singleton
runs recover $(a,s)$ and cannot be used by another case.
The at least six pairs $(a,s)$ offset the six positive paths
avoiding $I$. Strictness follows unless all $|B_a|=2$ and
every such $s$ beats both $b,c$; if $s$ beats $b$ and loses
to $c$ both choices of $q$ remain. In the last case the sets
$B_a,B_b,B_c$ are disjoint. Choose one member of each to get
an extra negative path $a s_a b s_b c s_c$ with three runs.
\end{proof}

\begin{theorem}[Computer-assisted]\label{th:twelve}
Every nontransitive tournament of order at most twelve admits
a decreasing reversal. More precisely, suppose $|T|=12$, all
outdegrees lie in $[d,11-d]$ with $d=4$ or $5$, and $x$ has
outdegree $d$. If $x\to y$ and $x,y$ have at least two common
out-neighbors, then
\[
 C(T)-C(T^{xy})\ \ge\
 \begin{cases}
  1084&\text{if }d=4,\\
  5462&\text{if }d=5 .
 \end{cases}
\]
Both constants are attained.
\end{theorem}

\begin{proof}
The previous census through eleven in \cite{Repo} and
Lemma~\ref{lem:small} reduce the new case to the marked
calculation. We include a second check at orders below twelve.
First restrict to a nontrivial strong component, since a
reversal within one component leaves all arcs between components
pointing forward. Let $d$ be the smallest indegree or outdegree.
Passing to the converse if necessary, take $x$ of outdegree
$d$. Reversing all arcs preserves every corresponding cycle
total by reversing cyclic words. For $d\ge4$ the order is at
least nine and some $y$ has at least two wins inside the
out-neighborhood of $x$, by averaging. Also $d\le5$ at the
orders under consideration.

Label $x=11,y=10$, and write $H$ for the remaining ten labels
$0,\ldots,9$. Write $X,Y\subseteq H$ for the out-neighbors
of $x,y$ in $H$, with sizes $d-1,k$ and $r=|X\cap Y|$.
Let $P_{ij}$ count simple directed paths in $H$ starting at
$i$ and ending at $j$, including $P_{ii}=1$. Set
$R_i=\sum_j P_{ij}$. A gained cycle leaves a path from $X$
to $H\sm Y$ and a lost cycle one from $Y$ to $H\sm X$.
The marked step fixes rotation, so subtraction gives
\begin{equation}\label{eq:attach}
 \Delta_{xy}=\sum_{i\in X}
 \left(R_i+\sum_{j\in Y}(P_{ji}-P_{ij})\right)
 -\sum_{j\in Y} R_j .
\end{equation}
For fixed $H,Y,r$ this is linear in the indicators of $X$.
A label $i$ of outdegree $s_i$ in $H$ has to satisfy
\[
 d\le s_i+2-\mathbf1_{i\in X}-\mathbf1_{i\in Y}\le 11-d .
\]
Test its two possible memberships separately. Inside $Y$
and outside it, include the forced labels and fill the remaining
places up to $r$ and $d-1-r$, respectively, using the largest
available coefficients. Reject impossible cardinalities.
An exchange of two optional labels proves optimality, and
there are no other constraints.

Here are the maxima of \eqref{eq:attach}. A dash is an excluded
degree. Each table entry is the maximum over the entire indicated
class, allowing all $H$ and $Y$.
\[
\begin{array}{cc|rrrr}
 d&r\backslash k&4&5&6&7\\ \hline
 4&2&-1084&-3684&-6502&-10563\\
 4&3&-1428&-3378&-4976&-7824\\
 5&2&-&-5462&-14240&-\\
 5&3&-&-5842&-13478&-\\
 5&4&-&-6186&-12657&-
\end{array}
\]

We give the enumeration details for reproducibility.
Generate tournaments through nine vertices by one-vertex
extension, retaining one representative for each canonical
adjacency word. At each stage minimize over roots of minimum
outdegree. Within a fixed root, sort the other vertices into
cells by outdegree and incidence with the root, and minimize
the upper triangular bit string over orderings within cells.
Equality of words exhibits an isomorphism, and each type is
represented by extension from some parent. This gives
$191536$ types at order nine.

Every $s_i$ is in $[2,7]$. Construct $H$ by adding label 9
to each parent in all possible ways, requiring the new label
to have least outdegree, necessarily $2,3$ or $4$. Among
vertices of that degree require it to minimize the sum of
$8^{s_i}$ over its out-neighbors. Retain all ties. This
is an invariant choice always attainable by relabeling.
For a fixed parent precompute the numbers of ordered pairs
of disjoint paths on it for every choice of the four endpoints,
allowing singletons. A path through label 9 splits uniquely
into its two parts on either side of that label. Summing
compatible pairs, including the cases of an empty part by
separate single-path tables, and adding paths that avoid 9
gives $P$. The scoring routine restores the singleton diagonal.
Finally enumerate all eligible $Y$ and $r$ and carry out the
linear maximization above.

There are $6844250$ retained encodings of $H$ and
$3231955564$ grouped comparisons. With parent automorphism
order $a$ and $t$ tied choices of the mark in $H$, the
encoding has labeled weight $10\cdot9!/(at)$. Indeed choose
the label of the mark and a labeling of its parent, then
remove the multiplicity $t$. Multiply each comparison's
weight by the product of the two binomial counts of optional
choices. With $x,y$ fixed the resulting total is
$138049095732495360$ labeled marked completions. The checker
uses a factor $2520$ to clear denominators and unsigned
128-bit integers for these totals. Signed 32-bit path
calculations suffice: the number of paths from a given start
is at most $986410$ even allowing both directions, and for each
fixed endpoint quadruple a fragment pair specifies a word
on nine letters with the split determined, giving fewer
than $e\cdot9!$ possibilities.

The independent mass check uses no graph isomorphism. For a
fixed score list remove one labeled vertex in all ways,
decrementing the scores of precisely its in-neighbors, and
recurse. Sorting only memoizes equivalent lists. For each score
multiset of $H$ distribute its entries over the four membership
categories of $X,Y$ using the degree intervals above, counting
label assignments by multinomials. This gives the same
$23668001236992$ labeled bases and the same completion totals
in all fourteen classes. A second check counts cycles by their
least label before and after the reversal for an attaining
tournament in each class. The sharp drops are from $107349$ to
$106265$ and from $189007$ to $183545$. The complete row masks
of all fourteen witnesses are included in \texttt{twelve.txt}.

For a check independent of the earlier census, at orders
$n=9,10,11$ enumerate $H$ directly up to isomorphism at
order $n-2$. The same formula \eqref{eq:attach} applies.
Enumerate every $X$ of size $d-1$ and every $Y$ for which
all degrees are in $[d,n-1-d]$ and $r\ge2$, computing the
path matrix by extending paths one letter at a time. In
\texttt{smaller.cpp} the maxima at $d=4$ are $-81,-257,-675$
in that order, and the only additional case is $d=5$ at order
eleven with maximum $-1317$. This also closes the smaller
orders using just Lemma~\ref{lem:small}.
\end{proof}

\section{Two three-vertex separators}\label{sec:basins}

Let $H=R\cup A$, where $R=\{0,1,2\}$ and the vertices of $H$
are numbered $0,\ldots,h-1$. Use either of the following two
tournaments. Each integer gives the out-neighborhood of one
vertex in binary, bit $j$ of weight $2^j$ indicating a win
against $j$.
\[
\begin{array}{c|l}
 h&\text{rows in order}\\ \hline
 6&26,\ 52,\ 41,\ 18,\ 36,\ 9\\
 9&218,\ 436,\ 361,\ 146,\ 292,\ 73,\ 282,\ 116,\ 169
\end{array}
\]
In each case adding one modulo three within every consecutive
triple is an automorphism. For $d=0,1$ put
\[
 F_d=\{i\to h-3+((i+d)\bmod 3):0\le i<3\}.
\]

\begin{theorem}[Computer-assisted]\label{th:basin}
Suppose $T$ is strong, $X=T\sm H$ is nonempty and $A$ beats $X$.
There are no further restrictions on $X$ or its relations to $R$.
For each $d=0,1$ and $3\le L\le |T|$ we have
$\sum_{e\in F_d}\Delta_{e,\ge L}<0$. If $e(X,R)\ge10$,
the same strict inequality holds for each individual length.
If the indicated automorphism extends to $T$, the respective
strict inequalities hold for each of the six arcs separately.
\end{theorem}

\begin{proof}
Fix an unordered collection of $k$ disjoint nonempty words
in $X$ as the maximal exterior runs. A gained cycle uses a
new step into $R$ from $A$. Each exterior run must also end
in a step into $R$. Simplicity makes all these heads distinct.
Thus $k\ge3$ allows no gains.

For $k\le2$ replace each exterior word by a distinct symbol.
It may follow any member of $A$ and a subset of $R$. It must
be followed by a member of $R$ beaten by its last letter.
Sum over the choice of that successor for each symbol, since
every cycle specifies one. There are $2^3\cdot3=24$ elementary
patterns for one symbol. Interchanging symbol names preserves
the answer, giving $300$ unordered pairs with repetition.
The symbols remain distinguishable even for a repeated pattern.
There are no steps between symbols.

Let $p_s$ be the loss minus gain summed over the three separate
reversals for compressed cycles using all symbols and $s$
core labels. With $m$ letters in the exterior words the actual
length is $s+m$. A compressed digon has no marked step and
may be omitted. The entries below are minima over patterns
of the sum of the $p_s$, of all tails starting at $0\le j\le h$,
and of $p_s$ for $3-k\le s\le h$, respectively.
\[
\begin{array}{ccc|rrr}
 h&d&k&\text{total}&\text{tail}&\text{single}\\\hline
 6&0&0&0&0&0\\
 6&0&1&13&1&1\\
 6&0&2&0&0&0\\
 6&1&0&-3&-3&-6\\
 6&1&1&13&3&1\\
 6&1&2&0&0&0\\
 9&0&0&12&0&-3\\
 9&0&1&447&60&1\\
 9&0&2&0&0&0\\
 9&1&0&21&21&-9\\
 9&1&1&451&68&1\\
 9&1&2&0&0&0
\end{array}
\]
For each $i\to j$ enumerate paths from $j$ to $i$ with sign
$+1$ and from $i$ to $j$ with sign $-1$, omitting the direct
step. Require all symbols and sum by $s$. As a check,
\texttt{basin-cuts.cpp} also roots cycles at their least label
and counts before and after each reversal. The resulting
vectors agree entry by entry. There are at most eleven positions,
so even $4e\cdot11!$ bounds each of the signed accumulations.

Some spanning path of $X$ ends at a vertex beating a member
of $R$. Indeed take a longest path with this last property.
One exists by strong connectivity. If some unused vertex can
be inserted at the beginning or between two letters, the path
was not longest. Otherwise all used vertices beat all unused
ones. An unused vertex beating a member of $R$ could then be
appended. If unused vertices remain, they therefore have no
outgoing arc to their complement, impossible.

The contribution of that spanning word is strictly positive
for every tail. Only $h=6,d=1$ can have a negative contribution
from $k=0$, of magnitude at most three, at a threshold at most
six. Then the cutoff for the spanning word is at most five,
so it includes both $p_5\ge1$ and $p_6\ge3$.
This proves the first assertion. At each length $\ell\le h$,
each arc from $X$ to $R$ supplies a singleton word with a
specified successor, contributing at least one at $s=\ell-1$.
Ten suffice to overcome the largest possible deficit of nine.
At $\ell>h$ take the suffix of the spanning word of length
$\ell-h$ at $s=h$. The extending rotation makes all three
contributions within each triple equal.
\end{proof}

\subsection{Testing the selection rule}
The prime examples of orders $18$ and $27$ in \cite{Repo} have
the two displayed cores, with $24$ and $36$ returns from $X$
to $R$. The rotation extends in each. The three reversals in
the root triangle all \emph{increase} the cycle total by $5213$
and $60139915$, respectively. In both examples the six arcs
of Theorem~\ref{th:basin} are exactly the maximizers from
Theorem~\ref{th:common}. In particular the finite comparison
proves strict descent at each length for those six arcs,
independently of any asymptotic threshold. For instance
$0\to4$ takes $188912652$ cycles to $130964131$ at order $18$,
and $0\to7$ takes $190993844628354$ to $146698461879967$
at order $27$.

We give the error certificate for the rankings. Take a positive
integer column vector $b$ from rounded scaling iterations for
$M=I+2A_T$, where $A_T$ is the zero-one adjacency matrix.
The common normalization does not affect the ranking.
Make $D=\diag(a)M\diag(b)$ exactly row stochastic by setting
$a_i=1/(Mb)_i$. Write $\epsilon$ for the sum of absolute
column errors and $p$ for the least positive entry.
The rational test requires $B=8\epsilon/p^2<1$.
Write the exact column factors as $b_j e^{z_j}$, and
$R_0=\max z_j-\min z_j$. Consider
\[
 f(t)=\sum_i\log\left(\sum_j D_{ij}e^{t z_j}\right)-t\sum_j z_j .
\]
Then $|f'(0)|\le\epsilon R_0$, $f'(1)=0$, and $f''$ is the
sum of the row variances under the tilted probabilities.
The two extreme columns share a positive row by the diagonal
and the arc between them. For $tR_0\le1$ and $t\ge0$ both
probabilities in this row are at least $p/e$. Hence
$f''(t)\ge p^2R_0^2/e^2$ by the pairwise variance identity.
If $R_0>0$, integrate to $\min(1,1/R_0)$ and use convexity
to obtain $\min(R_0,1)\le B$. Therefore $R_0\le B$.
The log ratios change by $-z_i-\log\sum_j D_{ij}e^{z_j}$,
of spread at most $2B$. Two quotients with computed values
$u>v$ are in strict order if $(u-v)/u>4B$.
The ancillary calculation verifies all required strict gaps
by rational arithmetic and ties by the rotation.
It also recomputes the complete length spectra for the
representative reversals by counting disjoint paths through
the ordered strong components outside $R$.

\begin{remark}\label{rem:selection}
For a finite tournament a large quotient alone need not suffice.
Consider the strong tournament of order twelve with outgoing
masks in label order
\[
 (64,17,275,7,9,31,3134,127,251,511,959,1983).
\]
The quotient for $7\to6$ exceeds two, yet this reversal
increases the total from $2376$ to $2415$. The unique maximizer
is $0\to6$ and gives $199$ cycles. The ancillary file
\texttt{selection-check.py} applies the preceding rational
test and counts cycles by their least vertices. Also, on the
regular tournament with masks $(6,12,24,17,3)$ all quotients
are one. Reversing $0\to1$ changes the numbers at lengths
three through five from $(5,5,2)$ to $(4,3,2)$, so the
strict upper-tail conclusion for every maximizer needs
an order restriction.
\end{remark}

\subsection{A limitation of approximate maximization}\label{sec:almost}

The gap between a large quotient and a maximum can matter even
for arbitrarily large prime tournaments. Let $a_i,b_i>0$
scale $I+2A_T$ to a matrix with all line sums one, put
$t_i=a_i/b_i$, and set
\[
 Q(T)=\max_{i\to j}t_i/t_j .
\]
Recall that strong connectivity suffices for the scaling to exist.

\begin{theorem}\label{th:almost}
There are strong prime tournaments of unbounded orders $n$
with $b(T)=\Omega(n^2)$ and arcs $x\to y$ such that
\[
 \Delta_{xy}>0,\qquad \log(t_x/t_y)=\Omega(n),\qquad
 \log Q(T)-\log(t_x/t_y)= 2\log n+O(1).
\]
In particular the ratio of the two logarithms tends to one.
\end{theorem}

\begin{proof}
Let $m=2h+1\ge5$. Take the regular tournament $S$ on residues
modulo $m$ with steps $1,\ldots,h$, and a chain
$R=(r_1,\ldots,r_m)$ in forward order. Add $x,y$ and set
\[
 S\to y\to R,\qquad S\to R,\qquad x\to y.
\]
Vertex $x$ beats all of $S$ except $0$, and beats precisely
the even positions of $R$. This specifies every pair. The
tournament is strong since every vertex can reach $x$ and
be reached from it. Every ordering has $\Omega(m^2)$ backward
arcs just across the two halves of its restriction to $S$.

We check primeness. In $S$, a module containing $i$ and $i+j$
with $1\le j\le h$ contains the whole forward interval between
them. Thus it contains a consecutive pair $i,i+1$, forcing
$i+h+1$ by the return triangle. The two intervals of length
$h$ from $i+1$ to $i+h+1$ and from $i+h+1$ to $i$ now cover
$S$. The full $S$ is split by $x$, as is every nonsingleton
interval of $R$. A module avoiding $x$ meeting both $S$
and a later part would have to contain $S$, by strong
connectivity of $S$. One meeting $y$ and $R$ would contain
$r_1$, also impossible. A module containing $x$ and a vertex
of $S$ must contain $r_m$. If it contains $x$ and any vertex
of $R$ or $y$, it contains $S\sm\{0\}$. These implications
give $r_m$ and $S\sm\{0\}$ in every nonsingleton module
containing $x$. The other chain vertices and $y$ beat
$r_m$ but lose to all of $S\sm\{0\}$, and $0$ beats $x$
but loses to a member of $S\sm\{0\}$. This forces the full set.

A gain has interior wholly in $S$, starting outside $0$.
By rotation in $S$ the gain count is at least
$(1-1/m)(2^m-1)$, since every nonempty subset supports
a spanning path. The latter follows by inserting a new vertex
before the first one it beats, or at the end. A loss has
interior wholly in $R$, ending at an odd position. The loss
count is $\sum_{i\ {\rm odd}}2^{i-1}=(4^{h+1}-1)/3$.
The lower bound on gains exceeds this for $m\ge5$.

To estimate the scaling put
\[
 \begin{gathered}
 u=a_x,\quad v=b_x,\quad c=a_y,\quad z=b_y,\\
 A=\sum_{s\in S} a_s,\qquad B=\sum_{s\in S} b_s,\qquad
 Z=\sum_{i=1}^m b_{r_i},\qquad U=A+c .
 \end{gathered}
\]
The flow into any set in the scaled matrix equals the flow
out. In particular the flow into any suffix of $R$ is at
most one, since it can leave only through column $x$. With
$A_i=U+\sum_{j<i}a_{r_j}$ we obtain
\begin{equation}\label{eq:tailscale}
 2A_i\sum_{j\ge i}b_{r_j}\le1,\qquad
 a_{r_i}^{-1}=b_{r_i}+2\sum_{j>i} b_{r_j}
                         +2v\mathbf1_{\{i\ {\rm odd}\}} .
\end{equation}
In particular $a_{r_i}\ge A_i$ at even indices. Moreover
$2v a_{r_i}>1/2$ at every odd index with $vA_i>1/2$.
There can be at most one such index, by column $x$.
Consequently
\[
 vU\,2^{h-1}\le vA_{m-2}\le 1/2 .
\]
For an upper bound at the last positions,
$v a_{r_i}\le1/2$ for odd $i$, so $vA_{m-1}\le1$.
Also $u\le A/(m-2)$, since $b_s\ge1/(2(A+u))$
for every $s\in S$ and row $x$ sends $2u b_s$ to $m-1$
such columns. If $v a_{r_{m-1}}$ were unbounded, pass to
a subsequence where it tends to infinity. The column
identities
\[
 b_{r_i}^{-1}=a_{r_i}+2A_i+2u\mathbf1_{\{i\ {\rm even}\}}
\]
would give $a_{r_{m-1}}b_{r_{m-1}}\to1$ and
$2a_{r_{m-1}}b_{r_m}\to1$, contradicting row $r_{m-1}$.
This proves $A_m=O(1/v)$. In particular
$a_{r_i}=O(1/v)$ and $b_{r_i}=\Omega(v)$ uniformly.

The identities at $y$ give $z^{-1}=c+2(A+u)$ and
$c^{-1}=z+2Z$. Thus $z\le1/(2A)$, $Z\le1/(2U)$ and
$c\ge 2A/3$. For $s\in S$ we have
\[
 a_s\le 2(A+u)/m
\]
from the lower bound on $b_s$ and regularity.
Column $x$ now receives $1-uv-2a_0v=1-o(1)$ from $R$.
Comparing with the flow into $R$, and using $c Z=(A+u)z$,
\[
 1-o(1)\le 2(U+u) Z
    =\frac{2(A+u+c)(A+u)}{c(c+2(A+u))}.
\]
It follows that $c=\Theta(A)$ and $z=\Theta(1/A)$.

We give the details ensuring no uncontrolled factors inside
$S$. We claim $B=O(m/A)$. It suffices to consider $B\ge m/A$.
Every $a_s$ is at least $1/(2(B+z+Z+v))$, so regularity
gives $b_s\le2(B+z+Z+v)/m$. The probability vectors
$(a_s/A)$ and $(b_s/B)$ thus both have maximum at most
$(2+o(1))/m$. For each take the set of indices with mass
at least $1/(10m)$, obtaining sets $I,J$ of sizes at least
$0.44m$ for large $m$. There are $\Omega(m^2)$ arcs from $I$
to $J$. Indeed a linear intersection suffices, and if the
intersection is $o(m)$ pass to disjoint sets by deleting it.
For disjoint sets the lower bound is
$|I|(|J|-(m-|I|)/2)$ by the regular cut formula.
The sum of $2a_i b_j$ on these arcs is $\Omega(AB)$
and at most $m$, proving the claim. Applying both line
equations and the bound $u^{-1}\le2(B+z+Z+v)$ gives
\[
 a_s=\Theta(A/m),\qquad b_s=\Theta(1/A),\qquad u=\Theta(A/m).
\]

It follows that $t_x/t_y=\Theta(1/(mAv))$ has logarithm
$\Omega(m)$. On $S$ the ratios $t_s$ have order $A^2/m$.
On $R$ we have $t_{r_i}=\Omega(A^2)$ and $t_{r_i}=O(1/v^2)$
by \eqref{eq:tailscale} and the upper bounds above.
For $i<j$ the quotient $t_{r_i}/t_{r_j}$ is bounded,
since $1/b_{r_i}\le 1/b_{r_j}+2u$ and
$1/a_{r_j}\le1/a_{r_i}+2v$. Thus every quotient on
an arc avoiding $x$ is bounded. Arcs leaving $x$ have
quotient $O(1/(Av))$, and those entering $x$ have quotient
$O(m/(Av))$. For the matching lower bound let
$w=v a_{r_m}$ and $D_*=v A_m$. The equations at $r_m$ give
\[
 w(w+2D_*)=D_*,\qquad t_{r_m}=A_m/v .
\]
The flow from $R$ into $x$ is at most $2(D_*+w)$ and
equals $1-o(1)$. As $w\le\sqrt{D_*}$ we have $D_*=\Omega(1)$.
Thus $t_{r_m}=\Theta(v^{-2})$ and the arc $r_m\to x$ has
quotient $\Theta(m/(Av))$. Consequently
$Q(T)/(t_x/t_y)=\Theta(m^2)$, proving the claim.
\end{proof}

For example, at $m=7$ the tested reversal increases the
total from $138061$ to $138786$. The integer parts of the
tested quotient and the maximum are $17$ and $6339$.
The ancillary file \texttt{near-maximum.py} verifies the
quotient bounds by the rational error test and recounts
cycles with distinguished least label.

\section{Scope and remaining case}

A smallest counterexample would have order at least thirteen
by Theorem~\ref{th:twelve}. It would be strong and have minimum
semidegree at least four. By the separator and small-module
results of \cite{Repo} it would stay strong after deletion of
any two vertices and contain no nontransitive module of size at
most nine. Theorem~\ref{th:near} excludes sufficiently large
modules with small relative degree variation. By Theorem~\ref{th:spread},
if $q>0$ arcs cross a cut in a specified direction then some
vertex is incident with more than $\sqrt q/18$ of them.
Even after any deletion of $r$ vertices, any such cut of
the remaining tournament has $d+r>\sqrt{q/5120}$, with
$d$ its maximum degree in the specified direction.

Together Theorems~\ref{th:oneside} and~\ref{th:feedback} force
any sequence of strong counterexamples of increasing order
to have feedback arc number between $n/20$ and $o(n^2)$,
and feedback vertex number at least of order $\sqrt n$.
For prime tournaments the stronger elementary lower bound
above applies. These results give no explicit upper bound
on the first possible exceptional order. In the proof, if the limiting prefix cut function
vanishes identically, there is no positive interval from which
to extract a part of linear size. A tournament with subquadratic
feedback arc number may still have unboundedly many backward
arcs on every cut. We have no general argument forcing descent
in this regime.

The accompanying verification record distinguishes finite replays and formal lemmas from the analytic argument.

\end{document}